\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,calc}
\definecolor{linkblue}{RGB}{0,103,148}
\definecolor{mA}{RGB}{176,112,32}
\definecolor{mB}{RGB}{38,120,112}
\definecolor{mC}{RGB}{44,84,138}
\definecolor{mD}{RGB}{146,58,68}
\definecolor{pale}{RGB}{214,226,238}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Superspace Vandermondes, the Rhoades-Wilson conjecture and the two Delta modules},pdfauthor={Eren Ercan}}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}

\newcommand{\OO}{\mathcal O}
\newcommand{\cG}{\mathcal G}

\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}

\newcommand{\Ht}{\widetilde H}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathfrak d}
\newcommand{\Bp}{B'}
\newcommand{\Np}{N^+}
\newcommand{\Vp}{V^+}
\newcommand{\SF}{\mathbb S}
\newcommand{\bw}{\mathop{\textstyle\bigwedge}\nolimits}
\newcommand{\dx}[1]{\partial_{x_{#1}}}
\newcommand{\dy}[1]{\partial_{y_{#1}}}

\newcommand{\RG}{\mathrm R\Gamma}
\newcommand{\RHom}{\mathrm R\!\operatorname{Hom}}
\newcommand{\Lt}{\otimes^{\mathrm L}}
\DeclareMathOperator{\Frob}{Frob}

\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\im}{im}

\title[Superspace Vandermondes and the Delta operators]{Superspace Vandermondes, the Rhoades--Wilson conjecture and the two Delta modules}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{26 December 2026}
\subjclass[2020]{Primary 05E10, 14C05; Secondary 05E05, 13D02, 14F17, 20C30}
\keywords{Superspace, Vandermonde determinant, diagonal harmonics, Delta conjecture, Macdonald polynomials, Hilbert scheme of points, vanishing theorems}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\usepackage{tabularx}
\begin{document}
\begin{abstract}
We prove the Rhoades--Wilson conjecture for all $1\le k\le n$. The module generated by their superspace Vandermonde has Frobenius series $\Delta'_{e_{k-1}}e_n$. It consists of the forms of exterior degree $n-k$ killed by $\sum_i\partial_{\theta_i}$ whose coefficients are diagonally harmonic in the complementary labels. A second family with character $\Delta_{e_k}e_n$ and dimension $\binom nk(k+1)^{n-1}$ forms an exact complex with these kernels.

We give a common deformation of the two families. At one endpoint the kernels are the duals of the superspace coinvariants of Zabrocki. We determine all exceptional parameters and prove that every finite fibre has the predicted bigraded character. At each nonzero parameter every finite fibre is generated by one form in the first row and the exterior variables under differentiation and polarization. At zero, with polarization only from the first row to the second, the minimum numbers of such generators are $\binom{n-1}b$ and $\binom nb$ in exterior degree $b$. Allowing polarization in both directions, one product of exterior derivatives of the Vandermonde generates the kernel. In any number of commuting alphabets at least two, this form realizes the exterior skew of the Vandermonde character. The complex stays exact wherever all terms are finite. We also construct generators with independent label weights.

The method proves Haiman's vanishing conjecture and determines the largest sets of indices needed for each syzygy of the primed modules. In arbitrary commuting alphabets we identify this skew with the Rhoades--Wilson character for $k\le3$ and prove a uniform hook product formula for growing $k$. The two generated characters agree on every row hook in all degrees, and on all shapes in commuting degree $d<k/2$. At a label $\mu$ they agree for $d<\max(\mu_1,k-\mu_2)$.
\end{abstract}

\maketitle
\begingroup
\setcounter{tocdepth}{1}\small
\tableofcontents
\endgroup
\clearpage
\begin{table}[!htbp]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.55cm}>{\raggedright\arraybackslash}p{11.3cm}@{}}
\toprule
\textbf{Subject}&\textbf{Result}\\
\midrule
Rhoades--Wilson conjecture&$\Frob(V_{n,k};q,t)=\Delta'_{e_{k-1}}e_n$ for all $1\le k\le n$ (Theorem~\ref{thm:A}).\\
Differential equations&$V_{n,k}=\{f:\ Df=0,\ f_T\text{ is diagonally harmonic in }T\text{ for all }T\}$ (Theorem~\ref{thm:B}).\\
Second family&$V_n(k^{n-k})$ has Frobenius series $\Delta_{e_k}e_n$ and dimension $\binom nk(k+1)^{n-1}$ (Theorem~\ref{thm:C}).\\
Exact complex&$0\to U_{n,0}\to U_{n,1}\to\dots\to U_{n,n}\to0$ with $U_{n,k}=V_n(k^{n-k})$ and kernels $V_{n,k}$ (Theorem~\ref{thm:C}, Figure~\ref{fig:complex}).\\
Vanishing theorem&$H^i(\Hilb^k(\C^2),P^*\otimes B^{\otimes n})=0$ for $i>0$, conjectured by Haiman (Theorem~\ref{thm:D}), and an exact complex for the global sections (Theorem~\ref{thm:sections}).\\
Generators and relations&The sign-twisted dual of $V_{n,k}$ is generated by the determinants $D_T$ with relations that involve $k$ or $k+1$ indices; the bound of $k+i$ indices for the $i$-th syzygies is sharp in every degree (Theorems~\ref{thm:syz} and~\ref{thm:pres}).\\
Deformation&Every finite fibre has the Delta character. The complex remains exact on the common finite locus (Theorem~\ref{thm:deform} and Corollary~\ref{cor:allcomplex}).\\
Generators&One form for either family on each finite fibre with $s\ne0$, and one form for the exterior skew in every $m\ge2$ (Theorems~\ref{thm:cyclic} and~\ref{thm:oneskew}).\\
Independent weights&Corollary~\ref{cor:bothweights} gives both characters under explicit weight conditions. Theorem~\ref{thm:unprimedfamily} constructs a generator on \eqref{eq:safe}. Proposition~\ref{prop:finiteU} detects every infinite fibre.\\
Row hooks and degree $d$&The generated characters agree on all row hooks (Theorem~\ref{thm:rowhooks}) and in the ranges of \eqref{eq:threshold}, including $d<k/2$.\\
Several alphabets&Theorem~\ref{thm:skewregion} gives a hook product for the generated module and the skew with growing tails. The full skewing formula holds for $k\le3$ in any number of commuting alphabets. This holds for every finite member of the common deformation, with independent weights treated for $k=2$ (Theorems~\ref{thm:many} and~\ref{thm:alltwo}).\\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Principal results.}
\label{tab:results}
\end{table}

\section{Introduction}\label{sec:intro}

Let $X=(x_1,\dots,x_n)$ and $Y=(y_1,\dots,y_n)$ be commuting variables and let $\Theta=(\theta_1,\dots,\theta_n)$ be anticommuting variables. The symmetric group $S_n$ acts on $\Omega_n=\C[X,Y,\Theta]$ by permuting the indices. For $n=k+r$ and $a\ge0$ put
\begin{equation}\label{eq:Vand}
\Delta_n(a^r)=\sum_{w\in S_n}\sgn(w)\;w\bigl(x_1^a\cdots x_r^a\cdot x_{r+1}^{k-1}x_{r+2}^{k-2}\cdots x_n^{0}\cdot\theta_1\cdots\theta_r\bigr).
\end{equation}
For $r=0$ this is the Vandermonde determinant. Let $V_n(a^r)$ be the smallest subspace of $\Omega_n$ that contains $\Delta_n(a^r)$ and is closed under all derivatives $\dx i,\dy i$ and under the polarization operators
\begin{equation}\label{eq:pol}
E_j=\sum_{i=1}^ny_i\,\dx i^{\,j}\qquad(j\ge1).
\end{equation}
For $r=0$ it is the space $\mathrm{DH}_n$ of diagonal harmonics, and Haiman proved that its bigraded Frobenius series is $\nabla e_n$ \cite{Hai02}.

Rhoades and Wilson proposed the spaces $V_n(a^r)$ as modules for the Delta conjecture. Let $\Ht_\mu(Z;q,t)$ be the modified Macdonald polynomials, let $B_\mu=\sum_{(c,d)\in\mu}q^ct^d$ be the sum over the cells of $\mu$, and let
\[
\Delta_f\Ht_\mu=f[B_\mu]\,\Ht_\mu,\qquad\Delta'_f\Ht_\mu=f[B_\mu-1]\,\Ht_\mu
\]
be the Delta operators \cite{BGHT99,HRW18}. In degree $n$ one has $\nabla=\Delta_{e_n}=\Delta'_{e_{n-1}}$. The variables $q$ and $t$ record the degrees in $X$ and $Y$.

\begin{maintheorem}[Rhoades--Wilson conjecture]\label{thm:A}
For $1\le k\le n$ the space $V_{n,k}=V_n\bigl((k-1)^{n-k}\bigr)$ has the bigraded Frobenius series
\[
\Frob(V_{n,k};q,t)=\Delta'_{e_{k-1}}e_n .
\]
\end{maintheorem}

This is \cite[Conjecture~6.3]{RW20}. The case $t=0$ was proved there. The Delta conjecture of Haglund, Remmel and Wilson \cite{HRW18} expresses $\Delta'_{e_{k-1}}e_n$ as a sum over labelled Dyck paths with $n-k$ decorated double rises, and this rise version is a theorem \cite{DM22,BHMPS23}. With Theorem~\ref{thm:A} it becomes a combinatorial formula for the bigraded character of $V_{n,k}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={inner sep=0pt}]
\fill[mA] (0.000,0.000) rectangle (0.470,0.470);
\draw[white,line width=0.7pt] (0.000,0.000) rectangle (0.470,0.470);
\node[white] at (0.235,0.235) {\scriptsize\sffamily\bfseries 1};
\node[anchor=north] at (0.235,-0.18) {\small $U_{4,0}$};
\node[anchor=north] at (0.235,-0.62) {\footnotesize\sffamily \textcolor{mA}{\bfseries 1}};
\fill[mA] (1.350,0.000) rectangle (1.468,0.470);
\fill[mB] (1.468,0.000) rectangle (1.820,0.470);
\draw[white,line width=0.7pt] (1.350,0.000) rectangle (1.820,0.470);
\node[white] at (1.585,0.235) {\scriptsize\sffamily\bfseries 4};
\fill[mB] (1.350,0.470) rectangle (1.820,0.940);
\draw[white,line width=0.7pt] (1.350,0.470) rectangle (1.820,0.940);
\node[white] at (1.585,0.705) {\scriptsize\sffamily\bfseries 6};
\fill[mB] (1.350,0.940) rectangle (1.820,1.410);
\draw[white,line width=0.7pt] (1.350,0.940) rectangle (1.820,1.410);
\node[white] at (1.585,1.175) {\scriptsize\sffamily\bfseries 4};
\fill[mB] (1.350,1.410) rectangle (1.820,1.880);
\draw[white,line width=0.7pt] (1.350,1.410) rectangle (1.820,1.880);
\node[white] at (1.585,1.645) {\scriptsize\sffamily\bfseries 1};
\fill[mB] (1.820,0.000) rectangle (2.290,0.470);
\draw[white,line width=0.7pt] (1.820,0.000) rectangle (2.290,0.470);
\node[white] at (2.055,0.235) {\scriptsize\sffamily\bfseries 6};
\fill[mB] (1.820,0.470) rectangle (2.290,0.940);
\draw[white,line width=0.7pt] (1.820,0.470) rectangle (2.290,0.940);
\node[white] at (2.055,0.705) {\scriptsize\sffamily\bfseries 4};
\fill[mB] (1.820,0.940) rectangle (2.290,1.410);
\draw[white,line width=0.7pt] (1.820,0.940) rectangle (2.290,1.410);
\node[white] at (2.055,1.175) {\scriptsize\sffamily\bfseries 1};
\fill[mB] (2.290,0.000) rectangle (2.760,0.470);
\draw[white,line width=0.7pt] (2.290,0.000) rectangle (2.760,0.470);
\node[white] at (2.525,0.235) {\scriptsize\sffamily\bfseries 4};
\fill[mB] (2.290,0.470) rectangle (2.760,0.940);
\draw[white,line width=0.7pt] (2.290,0.470) rectangle (2.760,0.940);
\node[white] at (2.525,0.705) {\scriptsize\sffamily\bfseries 1};
\fill[mB] (2.760,0.000) rectangle (3.230,0.470);
\draw[white,line width=0.7pt] (2.760,0.000) rectangle (3.230,0.470);
\node[white] at (2.995,0.235) {\scriptsize\sffamily\bfseries 1};
\node[anchor=north] at (2.290,-0.18) {\small $U_{4,1}$};
\node[anchor=north] at (2.290,-0.62) {\footnotesize\sffamily 32 = \textcolor{mA}{\bfseries 1} + \textcolor{mB}{\bfseries 31}};
\fill[mB] (4.110,0.000) rectangle (4.345,0.470);
\fill[mC] (4.345,0.000) rectangle (4.580,0.470);
\draw[white,line width=0.7pt] (4.110,0.000) rectangle (4.580,0.470);
\node[white] at (4.345,0.235) {\scriptsize\sffamily\bfseries 6};
\fill[mB] (4.110,0.470) rectangle (4.311,0.940);
\fill[mC] (4.311,0.470) rectangle (4.580,0.940);
\draw[white,line width=0.7pt] (4.110,0.470) rectangle (4.580,0.940);
\node[white] at (4.345,0.705) {\scriptsize\sffamily\bfseries 14};
\fill[mB] (4.110,0.940) rectangle (4.235,1.410);
\fill[mC] (4.235,0.940) rectangle (4.580,1.410);
\draw[white,line width=0.7pt] (4.110,0.940) rectangle (4.580,1.410);
\node[white] at (4.345,1.175) {\scriptsize\sffamily\bfseries 15};
\fill[mB] (4.110,1.410) rectangle (4.157,1.880);
\fill[mC] (4.157,1.410) rectangle (4.580,1.880);
\draw[white,line width=0.7pt] (4.110,1.410) rectangle (4.580,1.880);
\node[white] at (4.345,1.645) {\scriptsize\sffamily\bfseries 10};
\fill[mC] (4.110,1.880) rectangle (4.580,2.350);
\draw[white,line width=0.7pt] (4.110,1.880) rectangle (4.580,2.350);
\node[white] at (4.345,2.115) {\scriptsize\sffamily\bfseries 4};
\fill[mC] (4.110,2.350) rectangle (4.580,2.820);
\draw[white,line width=0.7pt] (4.110,2.350) rectangle (4.580,2.820);
\node[white] at (4.345,2.585) {\scriptsize\sffamily\bfseries 1};
\fill[mB] (4.580,0.000) rectangle (4.781,0.470);
\fill[mC] (4.781,0.000) rectangle (5.050,0.470);
\draw[white,line width=0.7pt] (4.580,0.000) rectangle (5.050,0.470);
\node[white] at (4.815,0.235) {\scriptsize\sffamily\bfseries 14};
\fill[mB] (4.580,0.470) rectangle (4.670,0.940);
\fill[mC] (4.670,0.470) rectangle (5.050,0.940);
\draw[white,line width=0.7pt] (4.580,0.470) rectangle (5.050,0.940);
\node[white] at (4.815,0.705) {\scriptsize\sffamily\bfseries 21};
\fill[mB] (4.580,0.940) rectangle (4.614,1.410);
\fill[mC] (4.614,0.940) rectangle (5.050,1.410);
\draw[white,line width=0.7pt] (4.580,0.940) rectangle (5.050,1.410);
\node[white] at (4.815,1.175) {\scriptsize\sffamily\bfseries 14};
\fill[mC] (4.580,1.410) rectangle (5.050,1.880);
\draw[white,line width=0.7pt] (4.580,1.410) rectangle (5.050,1.880);
\node[white] at (4.815,1.645) {\scriptsize\sffamily\bfseries 5};
\fill[mC] (4.580,1.880) rectangle (5.050,2.350);
\draw[white,line width=0.7pt] (4.580,1.880) rectangle (5.050,2.350);
\node[white] at (4.815,2.115) {\scriptsize\sffamily\bfseries 1};
\fill[mB] (5.050,0.000) rectangle (5.175,0.470);
\fill[mC] (5.175,0.000) rectangle (5.520,0.470);
\draw[white,line width=0.7pt] (5.050,0.000) rectangle (5.520,0.470);
\node[white] at (5.285,0.235) {\scriptsize\sffamily\bfseries 15};
\fill[mB] (5.050,0.470) rectangle (5.084,0.940);
\fill[mC] (5.084,0.470) rectangle (5.520,0.940);
\draw[white,line width=0.7pt] (5.050,0.470) rectangle (5.520,0.940);
\node[white] at (5.285,0.705) {\scriptsize\sffamily\bfseries 14};
\fill[mC] (5.050,0.940) rectangle (5.520,1.410);
\draw[white,line width=0.7pt] (5.050,0.940) rectangle (5.520,1.410);
\node[white] at (5.285,1.175) {\scriptsize\sffamily\bfseries 5};
\fill[mC] (5.050,1.410) rectangle (5.520,1.880);
\draw[white,line width=0.7pt] (5.050,1.410) rectangle (5.520,1.880);
\node[white] at (5.285,1.645) {\scriptsize\sffamily\bfseries 1};
\fill[mB] (5.520,0.000) rectangle (5.567,0.470);
\fill[mC] (5.567,0.000) rectangle (5.990,0.470);
\draw[white,line width=0.7pt] (5.520,0.000) rectangle (5.990,0.470);
\node[white] at (5.755,0.235) {\scriptsize\sffamily\bfseries 10};
\fill[mC] (5.520,0.470) rectangle (5.990,0.940);
\draw[white,line width=0.7pt] (5.520,0.470) rectangle (5.990,0.940);
\node[white] at (5.755,0.705) {\scriptsize\sffamily\bfseries 5};
\fill[mC] (5.520,0.940) rectangle (5.990,1.410);
\draw[white,line width=0.7pt] (5.520,0.940) rectangle (5.990,1.410);
\node[white] at (5.755,1.175) {\scriptsize\sffamily\bfseries 1};
\fill[mC] (5.990,0.000) rectangle (6.460,0.470);
\draw[white,line width=0.7pt] (5.990,0.000) rectangle (6.460,0.470);
\node[white] at (6.225,0.235) {\scriptsize\sffamily\bfseries 4};
\fill[mC] (5.990,0.470) rectangle (6.460,0.940);
\draw[white,line width=0.7pt] (5.990,0.470) rectangle (6.460,0.940);
\node[white] at (6.225,0.705) {\scriptsize\sffamily\bfseries 1};
\fill[mC] (6.460,0.000) rectangle (6.930,0.470);
\draw[white,line width=0.7pt] (6.460,0.000) rectangle (6.930,0.470);
\node[white] at (6.695,0.235) {\scriptsize\sffamily\bfseries 1};
\node[anchor=north] at (5.520,-0.18) {\small $U_{4,2}$};
\node[anchor=north] at (5.520,-0.62) {\footnotesize\sffamily 162 = \textcolor{mB}{\bfseries 31} + \textcolor{mC}{\bfseries 131}};
\fill[mC] (7.810,0.000) rectangle (8.162,0.470);
\fill[mD] (8.162,0.000) rectangle (8.280,0.470);
\draw[white,line width=0.7pt] (7.810,0.000) rectangle (8.280,0.470);
\node[white] at (8.045,0.235) {\scriptsize\sffamily\bfseries 4};
\fill[mC] (7.810,0.470) rectangle (8.152,0.940);
\fill[mD] (8.152,0.470) rectangle (8.280,0.940);
\draw[white,line width=0.7pt] (7.810,0.470) rectangle (8.280,0.940);
\node[white] at (8.045,0.705) {\scriptsize\sffamily\bfseries 11};
\fill[mC] (7.810,0.940) rectangle (8.133,1.410);
\fill[mD] (8.133,0.940) rectangle (8.280,1.410);
\draw[white,line width=0.7pt] (7.810,0.940) rectangle (8.280,1.410);
\node[white] at (8.045,1.175) {\scriptsize\sffamily\bfseries 16};
\fill[mC] (7.810,1.410) rectangle (8.092,1.880);
\fill[mD] (8.092,1.410) rectangle (8.280,1.880);
\draw[white,line width=0.7pt] (7.810,1.410) rectangle (8.280,1.880);
\node[white] at (8.045,1.645) {\scriptsize\sffamily\bfseries 15};
\fill[mC] (7.810,1.880) rectangle (8.019,2.350);
\fill[mD] (8.019,1.880) rectangle (8.280,2.350);
\draw[white,line width=0.7pt] (7.810,1.880) rectangle (8.280,2.350);
\node[white] at (8.045,2.115) {\scriptsize\sffamily\bfseries 9};
\fill[mC] (7.810,2.350) rectangle (7.927,2.820);
\fill[mD] (7.927,2.350) rectangle (8.280,2.820);
\draw[white,line width=0.7pt] (7.810,2.350) rectangle (8.280,2.820);
\node[white] at (8.045,2.585) {\scriptsize\sffamily\bfseries 4};
\fill[mD] (7.810,2.820) rectangle (8.280,3.290);
\draw[white,line width=0.7pt] (7.810,2.820) rectangle (8.280,3.290);
\node[white] at (8.045,3.055) {\scriptsize\sffamily\bfseries 1};
\fill[mC] (8.280,0.000) rectangle (8.622,0.470);
\fill[mD] (8.622,0.000) rectangle (8.750,0.470);
\draw[white,line width=0.7pt] (8.280,0.000) rectangle (8.750,0.470);
\node[white] at (8.515,0.235) {\scriptsize\sffamily\bfseries 11};
\fill[mC] (8.280,0.470) rectangle (8.600,0.940);
\fill[mD] (8.600,0.470) rectangle (8.750,0.940);
\draw[white,line width=0.7pt] (8.280,0.470) rectangle (8.750,0.940);
\node[white] at (8.515,0.705) {\scriptsize\sffamily\bfseries 25};
\fill[mC] (8.280,0.940) rectangle (8.535,1.410);
\fill[mD] (8.535,0.940) rectangle (8.750,1.410);
\draw[white,line width=0.7pt] (8.280,0.940) rectangle (8.750,1.410);
\node[white] at (8.515,1.175) {\scriptsize\sffamily\bfseries 24};
\fill[mC] (8.280,1.410) rectangle (8.448,1.880);
\fill[mD] (8.448,1.410) rectangle (8.750,1.880);
\draw[white,line width=0.7pt] (8.280,1.410) rectangle (8.750,1.880);
\node[white] at (8.515,1.645) {\scriptsize\sffamily\bfseries 14};
\fill[mC] (8.280,1.880) rectangle (8.374,2.350);
\fill[mD] (8.374,1.880) rectangle (8.750,2.350);
\draw[white,line width=0.7pt] (8.280,1.880) rectangle (8.750,2.350);
\node[white] at (8.515,2.115) {\scriptsize\sffamily\bfseries 5};
\fill[mD] (8.280,2.350) rectangle (8.750,2.820);
\draw[white,line width=0.7pt] (8.280,2.350) rectangle (8.750,2.820);
\node[white] at (8.515,2.585) {\scriptsize\sffamily\bfseries 1};
\fill[mC] (8.750,0.000) rectangle (9.073,0.470);
\fill[mD] (9.073,0.000) rectangle (9.220,0.470);
\draw[white,line width=0.7pt] (8.750,0.000) rectangle (9.220,0.470);
\node[white] at (8.985,0.235) {\scriptsize\sffamily\bfseries 16};
\fill[mC] (8.750,0.470) rectangle (9.005,0.940);
\fill[mD] (9.005,0.470) rectangle (9.220,0.940);
\draw[white,line width=0.7pt] (8.750,0.470) rectangle (9.220,0.940);
\node[white] at (8.985,0.705) {\scriptsize\sffamily\bfseries 24};
\fill[mC] (8.750,0.940) rectangle (8.918,1.410);
\fill[mD] (8.918,0.940) rectangle (9.220,1.410);
\draw[white,line width=0.7pt] (8.750,0.940) rectangle (9.220,1.410);
\node[white] at (8.985,1.175) {\scriptsize\sffamily\bfseries 14};
\fill[mC] (8.750,1.410) rectangle (8.844,1.880);
\fill[mD] (8.844,1.410) rectangle (9.220,1.880);
\draw[white,line width=0.7pt] (8.750,1.410) rectangle (9.220,1.880);
\node[white] at (8.985,1.645) {\scriptsize\sffamily\bfseries 5};
\fill[mD] (8.750,1.880) rectangle (9.220,2.350);
\draw[white,line width=0.7pt] (8.750,1.880) rectangle (9.220,2.350);
\node[white] at (8.985,2.115) {\scriptsize\sffamily\bfseries 1};
\fill[mC] (9.220,0.000) rectangle (9.502,0.470);
\fill[mD] (9.502,0.000) rectangle (9.690,0.470);
\draw[white,line width=0.7pt] (9.220,0.000) rectangle (9.690,0.470);
\node[white] at (9.455,0.235) {\scriptsize\sffamily\bfseries 15};
\fill[mC] (9.220,0.470) rectangle (9.388,0.940);
\fill[mD] (9.388,0.470) rectangle (9.690,0.940);
\draw[white,line width=0.7pt] (9.220,0.470) rectangle (9.690,0.940);
\node[white] at (9.455,0.705) {\scriptsize\sffamily\bfseries 14};
\fill[mC] (9.220,0.940) rectangle (9.314,1.410);
\fill[mD] (9.314,0.940) rectangle (9.690,1.410);
\draw[white,line width=0.7pt] (9.220,0.940) rectangle (9.690,1.410);
\node[white] at (9.455,1.175) {\scriptsize\sffamily\bfseries 5};
\fill[mD] (9.220,1.410) rectangle (9.690,1.880);
\draw[white,line width=0.7pt] (9.220,1.410) rectangle (9.690,1.880);
\node[white] at (9.455,1.645) {\scriptsize\sffamily\bfseries 1};
\fill[mC] (9.690,0.000) rectangle (9.899,0.470);
\fill[mD] (9.899,0.000) rectangle (10.160,0.470);
\draw[white,line width=0.7pt] (9.690,0.000) rectangle (10.160,0.470);
\node[white] at (9.925,0.235) {\scriptsize\sffamily\bfseries 9};
\fill[mC] (9.690,0.470) rectangle (9.784,0.940);
\fill[mD] (9.784,0.470) rectangle (10.160,0.940);
\draw[white,line width=0.7pt] (9.690,0.470) rectangle (10.160,0.940);
\node[white] at (9.925,0.705) {\scriptsize\sffamily\bfseries 5};
\fill[mD] (9.690,0.940) rectangle (10.160,1.410);
\draw[white,line width=0.7pt] (9.690,0.940) rectangle (10.160,1.410);
\node[white] at (9.925,1.175) {\scriptsize\sffamily\bfseries 1};
\fill[mC] (10.160,0.000) rectangle (10.277,0.470);
\fill[mD] (10.277,0.000) rectangle (10.630,0.470);
\draw[white,line width=0.7pt] (10.160,0.000) rectangle (10.630,0.470);
\node[white] at (10.395,0.235) {\scriptsize\sffamily\bfseries 4};
\fill[mD] (10.160,0.470) rectangle (10.630,0.940);
\draw[white,line width=0.7pt] (10.160,0.470) rectangle (10.630,0.940);
\node[white] at (10.395,0.705) {\scriptsize\sffamily\bfseries 1};
\fill[mD] (10.630,0.000) rectangle (11.100,0.470);
\draw[white,line width=0.7pt] (10.630,0.000) rectangle (11.100,0.470);
\node[white] at (10.865,0.235) {\scriptsize\sffamily\bfseries 1};
\node[anchor=north] at (9.455,-0.18) {\small $U_{4,3}$};
\node[anchor=north] at (9.455,-0.62) {\footnotesize\sffamily 256 = \textcolor{mC}{\bfseries 131} + \textcolor{mD}{\bfseries 125}};
\fill[mD] (11.980,0.000) rectangle (12.450,0.470);
\draw[white,line width=0.7pt] (11.980,0.000) rectangle (12.450,0.470);
\node[white] at (12.215,0.235) {\scriptsize\sffamily\bfseries 1};
\fill[mD] (11.980,0.470) rectangle (12.450,0.940);
\draw[white,line width=0.7pt] (11.980,0.470) rectangle (12.450,0.940);
\node[white] at (12.215,0.705) {\scriptsize\sffamily\bfseries 3};
\fill[mD] (11.980,0.940) rectangle (12.450,1.410);
\draw[white,line width=0.7pt] (11.980,0.940) rectangle (12.450,1.410);
\node[white] at (12.215,1.175) {\scriptsize\sffamily\bfseries 5};
\fill[mD] (11.980,1.410) rectangle (12.450,1.880);
\draw[white,line width=0.7pt] (11.980,1.410) rectangle (12.450,1.880);
\node[white] at (12.215,1.645) {\scriptsize\sffamily\bfseries 6};
\fill[mD] (11.980,1.880) rectangle (12.450,2.350);
\draw[white,line width=0.7pt] (11.980,1.880) rectangle (12.450,2.350);
\node[white] at (12.215,2.115) {\scriptsize\sffamily\bfseries 5};
\fill[mD] (11.980,2.350) rectangle (12.450,2.820);
\draw[white,line width=0.7pt] (11.980,2.350) rectangle (12.450,2.820);
\node[white] at (12.215,2.585) {\scriptsize\sffamily\bfseries 3};
\fill[mD] (11.980,2.820) rectangle (12.450,3.290);
\draw[white,line width=0.7pt] (11.980,2.820) rectangle (12.450,3.290);
\node[white] at (12.215,3.055) {\scriptsize\sffamily\bfseries 1};
\fill[mD] (12.450,0.000) rectangle (12.920,0.470);
\draw[white,line width=0.7pt] (12.450,0.000) rectangle (12.920,0.470);
\node[white] at (12.685,0.235) {\scriptsize\sffamily\bfseries 3};
\fill[mD] (12.450,0.470) rectangle (12.920,0.940);
\draw[white,line width=0.7pt] (12.450,0.470) rectangle (12.920,0.940);
\node[white] at (12.685,0.705) {\scriptsize\sffamily\bfseries 8};
\fill[mD] (12.450,0.940) rectangle (12.920,1.410);
\draw[white,line width=0.7pt] (12.450,0.940) rectangle (12.920,1.410);
\node[white] at (12.685,1.175) {\scriptsize\sffamily\bfseries 11};
\fill[mD] (12.450,1.410) rectangle (12.920,1.880);
\draw[white,line width=0.7pt] (12.450,1.410) rectangle (12.920,1.880);
\node[white] at (12.685,1.645) {\scriptsize\sffamily\bfseries 9};
\fill[mD] (12.450,1.880) rectangle (12.920,2.350);
\draw[white,line width=0.7pt] (12.450,1.880) rectangle (12.920,2.350);
\node[white] at (12.685,2.115) {\scriptsize\sffamily\bfseries 4};
\fill[mD] (12.450,2.350) rectangle (12.920,2.820);
\draw[white,line width=0.7pt] (12.450,2.350) rectangle (12.920,2.820);
\node[white] at (12.685,2.585) {\scriptsize\sffamily\bfseries 1};
\fill[mD] (12.920,0.000) rectangle (13.390,0.470);
\draw[white,line width=0.7pt] (12.920,0.000) rectangle (13.390,0.470);
\node[white] at (13.155,0.235) {\scriptsize\sffamily\bfseries 5};
\fill[mD] (12.920,0.470) rectangle (13.390,0.940);
\draw[white,line width=0.7pt] (12.920,0.470) rectangle (13.390,0.940);
\node[white] at (13.155,0.705) {\scriptsize\sffamily\bfseries 11};
\fill[mD] (12.920,0.940) rectangle (13.390,1.410);
\draw[white,line width=0.7pt] (12.920,0.940) rectangle (13.390,1.410);
\node[white] at (13.155,1.175) {\scriptsize\sffamily\bfseries 9};
\fill[mD] (12.920,1.410) rectangle (13.390,1.880);
\draw[white,line width=0.7pt] (12.920,1.410) rectangle (13.390,1.880);
\node[white] at (13.155,1.645) {\scriptsize\sffamily\bfseries 4};
\fill[mD] (12.920,1.880) rectangle (13.390,2.350);
\draw[white,line width=0.7pt] (12.920,1.880) rectangle (13.390,2.350);
\node[white] at (13.155,2.115) {\scriptsize\sffamily\bfseries 1};
\fill[mD] (13.390,0.000) rectangle (13.860,0.470);
\draw[white,line width=0.7pt] (13.390,0.000) rectangle (13.860,0.470);
\node[white] at (13.625,0.235) {\scriptsize\sffamily\bfseries 6};
\fill[mD] (13.390,0.470) rectangle (13.860,0.940);
\draw[white,line width=0.7pt] (13.390,0.470) rectangle (13.860,0.940);
\node[white] at (13.625,0.705) {\scriptsize\sffamily\bfseries 9};
\fill[mD] (13.390,0.940) rectangle (13.860,1.410);
\draw[white,line width=0.7pt] (13.390,0.940) rectangle (13.860,1.410);
\node[white] at (13.625,1.175) {\scriptsize\sffamily\bfseries 4};
\fill[mD] (13.390,1.410) rectangle (13.860,1.880);
\draw[white,line width=0.7pt] (13.390,1.410) rectangle (13.860,1.880);
\node[white] at (13.625,1.645) {\scriptsize\sffamily\bfseries 1};
\fill[mD] (13.860,0.000) rectangle (14.330,0.470);
\draw[white,line width=0.7pt] (13.860,0.000) rectangle (14.330,0.470);
\node[white] at (14.095,0.235) {\scriptsize\sffamily\bfseries 5};
\fill[mD] (13.860,0.470) rectangle (14.330,0.940);
\draw[white,line width=0.7pt] (13.860,0.470) rectangle (14.330,0.940);
\node[white] at (14.095,0.705) {\scriptsize\sffamily\bfseries 4};
\fill[mD] (13.860,0.940) rectangle (14.330,1.410);
\draw[white,line width=0.7pt] (13.860,0.940) rectangle (14.330,1.410);
\node[white] at (14.095,1.175) {\scriptsize\sffamily\bfseries 1};
\fill[mD] (14.330,0.000) rectangle (14.800,0.470);
\draw[white,line width=0.7pt] (14.330,0.000) rectangle (14.800,0.470);
\node[white] at (14.565,0.235) {\scriptsize\sffamily\bfseries 3};
\fill[mD] (14.330,0.470) rectangle (14.800,0.940);
\draw[white,line width=0.7pt] (14.330,0.470) rectangle (14.800,0.940);
\node[white] at (14.565,0.705) {\scriptsize\sffamily\bfseries 1};
\fill[mD] (14.800,0.000) rectangle (15.270,0.470);
\draw[white,line width=0.7pt] (14.800,0.000) rectangle (15.270,0.470);
\node[white] at (15.035,0.235) {\scriptsize\sffamily\bfseries 1};
\node[anchor=north] at (13.625,-0.18) {\small $U_{4,4}$};
\node[anchor=north] at (13.625,-0.62) {\footnotesize\sffamily \textcolor{mD}{\bfseries 125}};
\draw[-{Stealth[length=5pt]},line width=0.8pt,black!75] (0.590,0.235)--(1.230,0.235) node[midway,above=3pt] {\small $D$};
\draw[-{Stealth[length=5pt]},line width=0.8pt,black!75] (3.350,0.235)--(3.990,0.235) node[midway,above=3pt] {\small $D$};
\draw[-{Stealth[length=5pt]},line width=0.8pt,black!75] (7.050,0.235)--(7.690,0.235) node[midway,above=3pt] {\small $D$};
\draw[-{Stealth[length=5pt]},line width=0.8pt,black!75] (11.220,0.235)--(11.860,0.235) node[midway,above=3pt] {\small $D$};
\fill[mA] (2.635,-1.590) rectangle (2.915,-1.310);
\node[anchor=west] at (3.035,-1.450) {\small $V_{4,1}$,\ \textsf{dim}\,\textsf{1}};
\fill[mB] (5.235,-1.590) rectangle (5.515,-1.310);
\node[anchor=west] at (5.635,-1.450) {\small $V_{4,2}$,\ \textsf{dim}\,\textsf{31}};
\fill[mC] (7.835,-1.590) rectangle (8.115,-1.310);
\node[anchor=west] at (8.235,-1.450) {\small $V_{4,3}$,\ \textsf{dim}\,\textsf{131}};
\fill[mD] (10.435,-1.590) rectangle (10.715,-1.310);
\node[anchor=west] at (10.835,-1.450) {\small $V_{4,4}$,\ \textsf{dim}\,\textsf{125}};
\end{tikzpicture}

\caption{The complex of Theorem~\ref{thm:C} for $n=4$. A cell shows the dimension of one bidegree, with the degree in $X$ to the right and the degree in $Y$ upwards, and is coloured in the proportion of the two parts. The kernel of $D=\sum_i\partial/\partial\theta_i$ on each module is the part of the first colour, and $D$ maps the quotient, the second colour, isomorphically to the part of the same colour in the next module. The four colours are the modules $V_{4,1},\dots,V_{4,4}$ of Rhoades and Wilson.}
\label{fig:complex}
\end{figure}

\subsection{Differential equations}
For $A=\{a_1<\dots<a_r\}$ put $\theta_A=\theta_{a_1}\cdots\theta_{a_r}$. An element of degree $n-k$ in $\Theta$ has the form
\begin{equation}\label{eq:coeff}
f=\sum_{T\subseteq[n],\ |T|=k}f_T\;\theta_{[n]\setminus T},\qquad f_T\in\C[X,Y].
\end{equation}
Put $D=\sum_i\partial/\partial\theta_i$. We call $g\in\C[X,Y]$ \emph{diagonally harmonic in $T$} if
\begin{equation}\label{eq:harm}
\sum_{i\in T}\dx i^{\,a}\dy i^{\,b}\,g=0\qquad\text{for all }(a,b)\ne(0,0).
\end{equation}

\begin{maintheorem}[Differential equations]\label{thm:B}
$V_{n,k}$ is the set of all $f\in\Omega_n$ of degree $n-k$ in $\Theta$ such that $Df=0$ and $f_T$ is diagonally harmonic in $T$ for every $T\subseteq[n]$ with $|T|=k$.
\end{maintheorem}

For $k=n$ there is a single coefficient, and this is Haiman's theorem that all diagonal harmonics are obtained from the Vandermonde determinant by derivatives and polarizations. The condition on $f_T$ leaves the dependence on the variables with indices outside $T$ free, and the equation $Df=0$ makes the solution space finite-dimensional.

\begin{example}\label{ex:32}
Let $n=3$ and $k=2$, and let $\{i,j,l\}=\{1,2,3\}$ with $i<j$. The first condition says that $f_{ij}=\alpha+\beta\,(x_i-x_j)+\gamma\,(y_i-y_j)$ with $\alpha,\beta,\gamma\in\C[x_l,y_l]$. The second is $Df=f_{23}+f_{13}+f_{12}=0$. The solutions $f=f_{23}\,\theta_1+f_{13}\,\theta_2+f_{12}\,\theta_3$ form a space of dimension $11$ with the Frobenius series
\[
\Delta'_{e_1}e_3=(1+q+t)\,s_{21}+(q+t+q^2+qt+t^2)\,s_{111}.
\]
The solutions of degree two in $X$ are the multiples of $\Delta_3(1)=x_1(x_2-x_3)\,\theta_1-x_2(x_1-x_3)\,\theta_2+x_3(x_1-x_2)\,\theta_3$.
\end{example}

\subsection{An exact complex}
\begin{maintheorem}[The second family]\label{thm:C}
For $0\le k\le n$ put $U_{n,k}=V_n(k^{n-k})$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item\label{C1} $\Frob(U_{n,k};q,t)=\Delta_{e_k}e_n$ and $\dim U_{n,k}=\binom nk(k+1)^{n-1}$.
\item\label{C2} The sequence
\[
0\to U_{n,0}\xrightarrow{\,D\,}U_{n,1}\xrightarrow{\,D\,}\cdots\xrightarrow{\,D\,}U_{n,n}\to0
\]
is exact, and $V_{n,k}=D(U_{n,k-1})=\ker\bigl(D|_{U_{n,k}}\bigr)$ for $1\le k\le n$.
\item\label{C3} $U_{n,k}$ is the set of all $f\in\Omega_n$ of degree $n-k$ in $\Theta$ such that $f_T$ is diagonally harmonic in $T$ for $|T|=k$ and $(Df)_U$ is diagonally harmonic in $U$ for $|U|=k+1$.
\end{enumerate}
\end{maintheorem}

It follows that $\dim V_{n,k}=\sum_{j=0}^{k-1}(-1)^j\binom n{k-1-j}(k-j)^{n-1}$. Figure~\ref{fig:complex} shows the case $n=4$.

\subsection{The vanishing theorem}
Let $H_k=\Hilb^k(\C^2)$, let $B$ be its tautological bundle of rank $k$ and $P$ its Procesi bundle of rank $k!$.

\begin{maintheorem}[Haiman's vanishing conjecture]\label{thm:D}
$H^i(H_k,P^*\otimes B^{\otimes n})=0$ for all $i>0$, $k\ge1$ and $n\ge0$.
\end{maintheorem}

Haiman proved the vanishing for $P\otimes B^{\otimes n}$ and conjectured it for the dual bundle $P^*$ \cite[Conjecture~3.22]{Hai02}. The proof of Theorem~\ref{thm:D} in Section~\ref{sec:vanishing} also determines the global sections through an exact complex, on which Theorems~\ref{thm:A}--\ref{thm:C} depend.

\subsection{A generator for the exterior skew}
Write $\cP_n$ for the character of the ordinary Vandermonde module in arbitrarily many commuting alphabets. Let $e_b^\perp$ act on the row alphabet as the Hall adjoint of multiplication by $e_b$, and put $\partial^\Theta_j=\sum_i\theta_i\partial_{x_i}^j$. In two rows the equations at zero are
\[
   \sum_i g(\partial_{x_i},\partial_{y_i})f=
   \sum_i g(\partial_{x_i},\partial_{y_i})\partial_{\theta_i}f=0
       \qquad(g\in\C[x,y],\ g(0)=0).
\]
These are the unprimed equations. The primed equations include $Df=0$.

\begin{maintheorem}\label{thm:oneskew}
For $0\le b<n$ let
\[
                    F_b=\partial^\Theta_1\partial^\Theta_2
                                   \cdots\partial^\Theta_b\Delta_n(X).
\]
In any $m\ge2$ commuting alphabets close $F_b$ under commuting derivatives and the polarizations $\sum_i x_i^{(a)}\partial_{x_i^{(c)}}^j$ for $a\ne c$ and $j\ge1$. The resulting module has character $e_b^\perp\cP_n$ evaluated in $m$ row variables. In two alphabets it is the whole harmonic space dual to Zabrocki's coinvariants in exterior degree $b$ and has character $\Delta'_{e_{n-1-b}}e_n$.

For the unprimed equations at zero in two rows, the minimum number of generators homogeneous in commuting degree is two when $0<b<n$. One can take $F_b$ and $(\sum_i\theta_i)F_{b-1}$. At $b=0,n$ only the defined term is needed.
\end{maintheorem}

Rhoades and Wilson proved that the products of the $\partial^\Theta_j$ on the Vandermonde generate the harmonics with one commuting alphabet under ordinary derivatives \cite[Theorem~5.1]{RWop}. Here the second commuting alphabet allows us to obtain all products of a given length from the first $b$ operators alone. The distinction between $F_b$ and the superspace Vandermonde of Theorem~\ref{thm:A} matters even in exterior degree one. For two commuting alphabets we connect the two modules by varying the coefficients in their differential equations.

\subsection{Method}\label{ss:method}
Let $Z_k\subset H_k$ be the zero fibre, which parametrizes the subschemes of length $k$ supported at the origin, and put $\OO(1)=\det B$. Up to the sign twist, the graded dual of $V_{n,k}$ is the $\C[X,Y]$-submodule of
\[
W_{n,k}=H^0\bigl(Z_k,\,B^{\otimes n}\otimes\OO(-1)\bigr)
\]
generated by the determinants $D_T=\det(x_i^{\,j})_{i\in T,\,0\le j<k}$ with $|T|=k$ (Proposition~\ref{prop:dual}). So $k$ is a number of points and $n$ is a number of tensor factors. We fix $k$ and let $n$ vary. The function $1$ in a new factor gives a map $W_{n,k}\to W_{n+1,k}$. The generators, relations and higher syzygies of all $W_{n,k}$ together are the cohomology groups on $Z_k$ of the $n$-th tensor power of the complex
\[
\cT=\bigl[\;\OO\longrightarrow B\Lt_{\C[x,y]}\C\;\bigr].
\]
At a point of $Z_k$ every function on the subscheme is the sum of a constant and an element of the ideal $(x,y)$. Therefore $\cT$ has no homology in degree $0$, and $\cT^{\otimes n}$ has none in degrees below $n$. Cohomology on $Z_k$ lowers the degree by at most $\dim Z_k=k-1$. Hence new generators exist only for $n\le k-1$ and new relations only for $n\le k$. Figure~\ref{fig:count} shows this count. On $H_k$ in place of $Z_k$ it proves Theorem~\ref{thm:D} for $n\ge k$, and local cohomology along the small diagonal gives the case $n<k$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={inner sep=0pt}]
\fill[mA!16] (0,-3.148) rectangle (0.520,0.0);
\fill[mB!14] (0.520,-3.148) rectangle (1.040,0.0);
\fill[mC!28] (0.030,-0.514) rectangle (0.490,-0.054);
\fill[mC] (0.550,-0.514) rectangle (1.010,-0.054);
\fill[mC] (1.070,-0.514) rectangle (1.530,-0.054);
\draw[black!14,line width=0.4pt] (1.590,-0.514) rectangle (2.050,-0.054);
\draw[black!14,line width=0.4pt] (2.110,-0.514) rectangle (2.570,-0.054);
\draw[black!14,line width=0.4pt] (2.630,-0.514) rectangle (3.090,-0.054);
\draw[black!14,line width=0.4pt] (3.150,-0.514) rectangle (3.610,-0.054);
\draw[black!14,line width=0.4pt] (3.670,-0.514) rectangle (4.130,-0.054);
\draw[black!14,line width=0.4pt] (4.190,-0.514) rectangle (4.650,-0.054);
\draw[black!14,line width=0.4pt] (4.710,-0.514) rectangle (5.170,-0.054);
\draw[black!14,line width=0.4pt] (5.230,-0.514) rectangle (5.690,-0.054);
\node[anchor=east] at (-0.22,-0.284) {\small $n=1$};
\fill[mC!28] (0.030,-1.127) rectangle (0.490,-0.667);
\fill[mC!28] (0.550,-1.127) rectangle (1.010,-0.667);
\fill[mC] (1.070,-1.127) rectangle (1.530,-0.667);
\fill[mC] (1.590,-1.127) rectangle (2.050,-0.667);
\fill[mC] (2.110,-1.127) rectangle (2.570,-0.667);
\draw[black!14,line width=0.4pt] (2.630,-1.127) rectangle (3.090,-0.667);
\draw[black!14,line width=0.4pt] (3.150,-1.127) rectangle (3.610,-0.667);
\draw[black!14,line width=0.4pt] (3.670,-1.127) rectangle (4.130,-0.667);
\draw[black!14,line width=0.4pt] (4.190,-1.127) rectangle (4.650,-0.667);
\draw[black!14,line width=0.4pt] (4.710,-1.127) rectangle (5.170,-0.667);
\draw[black!14,line width=0.4pt] (5.230,-1.127) rectangle (5.690,-0.667);
\node[anchor=east] at (-0.22,-0.897) {\small $n=2$};
\draw[black!14,line width=0.4pt] (0.030,-1.741) rectangle (0.490,-1.281);
\fill[mC!28] (0.550,-1.741) rectangle (1.010,-1.281);
\fill[mC!28] (1.070,-1.741) rectangle (1.530,-1.281);
\fill[mC] (1.590,-1.741) rectangle (2.050,-1.281);
\fill[mC] (2.110,-1.741) rectangle (2.570,-1.281);
\fill[mC] (2.630,-1.741) rectangle (3.090,-1.281);
\fill[mC] (3.150,-1.741) rectangle (3.610,-1.281);
\draw[black!14,line width=0.4pt] (3.670,-1.741) rectangle (4.130,-1.281);
\draw[black!14,line width=0.4pt] (4.190,-1.741) rectangle (4.650,-1.281);
\draw[black!14,line width=0.4pt] (4.710,-1.741) rectangle (5.170,-1.281);
\draw[black!14,line width=0.4pt] (5.230,-1.741) rectangle (5.690,-1.281);
\node[anchor=east] at (-0.22,-1.511) {\small $n=3$};
\draw[black!14,line width=0.4pt] (0.030,-2.354) rectangle (0.490,-1.894);
\draw[black!14,line width=0.4pt] (0.550,-2.354) rectangle (1.010,-1.894);
\fill[mC!28] (1.070,-2.354) rectangle (1.530,-1.894);
\fill[mC!28] (1.590,-2.354) rectangle (2.050,-1.894);
\fill[mC] (2.110,-2.354) rectangle (2.570,-1.894);
\fill[mC] (2.630,-2.354) rectangle (3.090,-1.894);
\fill[mC] (3.150,-2.354) rectangle (3.610,-1.894);
\fill[mC] (3.670,-2.354) rectangle (4.130,-1.894);
\fill[mC] (4.190,-2.354) rectangle (4.650,-1.894);
\draw[black!14,line width=0.4pt] (4.710,-2.354) rectangle (5.170,-1.894);
\draw[black!14,line width=0.4pt] (5.230,-2.354) rectangle (5.690,-1.894);
\node[anchor=east] at (-0.22,-2.124) {\small $n=4$};
\draw[black!14,line width=0.4pt] (0.030,-2.968) rectangle (0.490,-2.508);
\draw[black!14,line width=0.4pt] (0.550,-2.968) rectangle (1.010,-2.508);
\draw[black!14,line width=0.4pt] (1.070,-2.968) rectangle (1.530,-2.508);
\fill[mC!28] (1.590,-2.968) rectangle (2.050,-2.508);
\fill[mC!28] (2.110,-2.968) rectangle (2.570,-2.508);
\fill[mC] (2.630,-2.968) rectangle (3.090,-2.508);
\fill[mC] (3.150,-2.968) rectangle (3.610,-2.508);
\fill[mC] (3.670,-2.968) rectangle (4.130,-2.508);
\fill[mC] (4.190,-2.968) rectangle (4.650,-2.508);
\fill[mC] (4.710,-2.968) rectangle (5.170,-2.508);
\fill[mC] (5.230,-2.968) rectangle (5.690,-2.508);
\node[anchor=east] at (-0.22,-2.738) {\small $n=5$};
\node at (0.260,0.20) {\footnotesize $0$};
\node at (0.780,0.20) {\footnotesize $1$};
\node at (1.300,0.20) {\footnotesize $2$};
\node at (1.820,0.20) {\footnotesize $3$};
\node at (2.340,0.20) {\footnotesize $4$};
\node at (2.860,0.20) {\footnotesize $5$};
\node at (3.380,0.20) {\footnotesize $6$};
\node at (3.900,0.20) {\footnotesize $7$};
\node at (4.420,0.20) {\footnotesize $8$};
\node at (4.940,0.20) {\footnotesize $9$};
\node at (5.460,0.20) {\footnotesize $10$};
\node[anchor=west] at (5.870,0.20) {\footnotesize homological degree};
\node[mA,anchor=base east] at (0.540,0.52) {\footnotesize\bfseries generators};
\node[mB,anchor=base west] at (0.600,0.52) {\footnotesize\bfseries relations};
\fill[mC] (5.870,-1.000) rectangle (6.170,-0.700);
\node[anchor=west] at (6.290,-0.850) {\footnotesize $\cT^{\otimes n}$};
\fill[mC!28] (5.870,-1.550) rectangle (6.170,-1.250);
\node[anchor=west] at (6.290,-1.400) {\footnotesize cohomology on $Z_3$};
\end{tikzpicture}

\caption{Generators, relations and syzygies of the modules $W_{n,k}$ for $k=3$. In the row $n$, the dark cells are the homological degrees of the complex $\cT^{\otimes n}$ of vector bundles on $Z_3$, and the pale cells are the degrees that can be reached by cohomology on $Z_3$, which has dimension $k-1=2$. Column $0$ contains the new generators and column $1$ the new relations. So the generators are found for $n\le2$ and the relations for $n\le3$.}
\label{fig:count}
\end{figure}

Section~\ref{sec:hilb} describes the sections of $P^*\otimes B^{\otimes n}$, and Section~\ref{sec:vanishing} proves Theorem~\ref{thm:D}. Section~\ref{sec:zero} passes to the zero fibre and obtains exact sequences that relate $W_{n,k}$ and $W_{n,k-1}$. Section~\ref{sec:syz} carries out the count, and Section~\ref{sec:super} proves Theorems~\ref{thm:A}--\ref{thm:C}. Section~\ref{sec:more} concerns more than two sets of commuting variables.

\section{Sections on the Hilbert scheme}\label{sec:hilb}

\subsection{Notation and known results}\label{ss:known}
Let $K$ be a finite set with $k\ge1$ elements and let $H_K=\Hilb^k(\C^2)$, with tautological bundle $B$ whose fibre at an ideal $I$ is $\C[x,y]/I$. Let $\Tr:B\to\OO$ be the trace and $\Bp=\ker\Tr$, so that $B=\OO\oplus\Bp$, and put $\OO(1)=\bw^kB=\bw^{k-1}\Bp$. The points of $(\C^2)^K$ are written $(Q_a)_{a\in K}$ with $Q_a=(u_a,v_a)$, and $\C[Q_K]=\C[u_a,v_a:a\in K]$. The isospectral Hilbert scheme $X_K$ is the reduced fibre product of $H_K$ and $(\C^2)^K$ over $S^k\C^2$. Its points are the pairs of an ideal $I$ and an ordering $(Q_a)$ of the support of $I$ with multiplicities. Let $\rho:X_K\to H_K$ and $\pi:X_K\to(\C^2)^K$ be the projections. The Procesi bundle is $P=\rho_*\OO_{X_K}$. The group $S_K$ acts on $X_K$, on $P$ and on $\C[Q_K]$, and the torus $(\C^*)^2$ acts on all spaces and bundles. For $K=[k]$ we write $H_k$, $X_k$ and $\C[Q_k]$. We use the following results.

\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3.1em,itemsep=3pt]
\item\label{H1} $X_K$ is normal and Cohen--Macaulay, $\rho$ is finite and flat of degree $k!$, and the multiplication of $P$ followed by the projection to the sign component $P^{\sgn}=\OO(1)$ is a perfect pairing. Hence $P^*\cong P\otimes\OO(-1)\otimes\sgn$ \cite[Theorem~1, (44), (45)]{Hai01}.
\item\label{H2} $\pi$ is the blowup of $(\C^2)^K$ along the ideal $J$ generated by the alternating polynomials, and $J\OO_{X_K}\cong\rho^*\OO(1)$, where $\beta_1\wedge\dots\wedge\beta_k$ corresponds to $\det(\beta_i(Q_a))$ \cite[Propositions~3.4.2 and~3.4.3]{Hai01}.
\item\label{H3} Let $K=S\sqcup S'$ and let $U\subset(\C^2)^K$ be an open set on which $Q_a\ne Q_b$ for all $a\in S$, $b\in S'$. Over $U$ there is an isomorphism $X_K\cong X_S\times X_{S'}$ under which $\rho^*B$ is the direct sum of the pullbacks of the tautological bundles \cite[Lemma~3.3.1]{Hai01}.
\item\label{H4} $H^i(H_K,P)=0$ for $i>0$ and $H^0(H_K,P)=\C[Q_K]$ \cite[Theorem~2.1]{Hai02}. The functor $F\mapsto\RG(H_K,P\otimes F)$ is an equivalence from the bounded derived category of coherent sheaves on $H_K$ to that of finitely generated $S_K$-equivariant $\C[Q_K]$-modules \cite{BKR01,Hai02}.
\item\label{H5} The zero fibre $Z_K\subset H_K$, the scheme-theoretic fibre of $H_K\to S^k\C^2$ over $0$, is reduced and has the resolution
\begin{equation}\label{eq:koszul}
\cdots\to B\otimes\bw^2(\Bp\oplus\OO^2)\to B\otimes(\Bp\oplus\OO^2)\to B\to\OO_{Z_K}\to0,
\end{equation}
the Koszul complex over the algebra $B$ of the map $\Bp\oplus\OO^2\to B$ given by the inclusion of $\Bp$ and the sections $x,y$ \cite[Propositions~2.3 and~2.4]{Hai02}.
\item\label{H6} The fibre of $P$ at the torus-fixed point $I_\mu$ has the Frobenius series $\Ht_\mu$. If $F$ is a torus-equivariant bundle on $H_k$ with fibre characters $F_\mu(q,t)$, then
\begin{equation}\label{eq:local}
\sum_i(-1)^i\Frob\bigl(H^i(H_k,P^*\otimes F)\bigr)=\omega\sum_{|\mu|=k}\frac{F_\mu\,\Ht_\mu}{w_\mu},
\end{equation}
where $w_\mu=\prod_{c\in\mu}(q^{a(c)}-t^{l(c)+1})(t^{l(c)}-q^{a(c)+1})$ with the arm $a(c)$ and the leg $l(c)$ of the cell $c$ \cite[Proposition~3.4 and (68)]{Hai02}.
\end{enumerate}

The zero fibre is irreducible of dimension $k-1$ \cite{Bri77}. By \eqref{eq:koszul} it is Cohen--Macaulay, since its codimension $k+1$ is the length of the resolution. The fibres of $H_K\to S^k\C^2$ have dimension at most $k-1$ and $S^k\C^2$ is affine, so
\begin{equation}\label{eq:cohdim}
H^i(H_K,\cG)=0\qquad\text{for }i\ge k\text{ and every quasicoherent sheaf }\cG .
\end{equation}
The map $\pi$ is projective, and $X_K$ and $(\C^2)^K$ have dimension $2k$ and the dualizing sheaves $\rho^*\OO(-1)$ and $\OO$. Grothendieck duality and \ref{H4} give
\begin{equation}\label{eq:Pdual}
\RG(H_K,P^*)\cong\RHom_{\C[Q_K]}\bigl(\RG(H_K,P),\C[Q_K]\bigr)=\C[Q_K].
\end{equation}
The bundle $B^{\otimes n}$ is a quotient of $\OO^m$ for some $m$, because $B$ is generated by the monomials in $x$ and $y$. By \eqref{eq:cohdim} the functor $H^{k-1}(H_K,-)$ is right exact, and \eqref{eq:Pdual} yields
\begin{equation}\label{eq:top}
H^{k-1}(H_K,P^*\otimes B^{\otimes n})=0\qquad(k\ge2,\ n\ge0).
\end{equation}

\subsection{Sections}\label{ss:sections}
Let $A$ be a finite set, the set of tensor factors, and let
\[
S_A=\C[x_i,y_i:i\in A].
\]
The algebra $S_A$ acts on $B^{\otimes A}$, where $x_i$ and $y_i$ are multiplication by $x$ and $y$ in the factor $i$. Where the points $Q_a$ are distinct, $\rho^*B$ has the basis of idempotents $\eps_a$, $a\in K$, with $\eps_a(Q_b)=\delta_{ab}$. A section of $\rho^*B^{\otimes A}$ is a sum $g=\sum_\varphi g_\varphi\,\eps_\varphi$ over the maps $\varphi:A\to K$, with $\eps_\varphi=\bigotimes_{i\in A}\eps_{\varphi(i)}$, and $x_i,y_i$ multiply the component $g_\varphi$ by $u_{\varphi(i)},v_{\varphi(i)}$.

Fix $a\ne b$ in $K$, a subset $A_1\subseteq A$ and a map $h:A\setminus A_1\to K\setminus\{a,b\}$. The terms of $g$ with $\varphi^{-1}(\{a,b\})=A_1$ and $\varphi=h$ outside $A_1$ have a unique expansion
\begin{equation}\label{eq:expand}
\sum_{E\subseteq A_1}g_E\;(\eps_a-\eps_b)^{\otimes E}\otimes(\eps_a+\eps_b)^{\otimes A_1\setminus E}\otimes\eps_h .
\end{equation}
Let $I_{ab}=(u_a-u_b,\,v_a-v_b)\subset\C[Q_K]$, and let $N(K,A)$ be the set of all $g=\sum_\varphi g_\varphi\eps_\varphi$ with $g_\varphi\in\C[Q_K]$ such that
\begin{equation}\label{eq:N}
g_E\in I_{ab}^{\,|E|-1}\qquad\text{whenever }|E|\ge2,
\end{equation}
for all $a\ne b$, all $A_1$ and all $h$. For $K=\varnothing$ put $N(\varnothing,\varnothing)=\C$ and $N(\varnothing,A)=0$ if $A\ne\varnothing$.

\begin{lemma}\label{lem:sections}
$H^0(H_K,P^*\otimes B^{\otimes A})=N(K,A)$ as $S_K$-equivariant modules over $\C[Q_K]\otimes S_A$.
\end{lemma}

\begin{proof}
For $k=1$ both sides are $\C[Q_K]$. Let $k\ge2$. By \ref{H1} and \ref{H2} the space on the left consists of the sections of $(J\OO_{X_K})^{-1}\otimes\rho^*B^{\otimes A}$ on $X_K$; the function $\det(\beta_i(Q_a))$ is alternating, which accounts for the factor $\sgn$ in \ref{H1}. Let $U_{ab}\subset X_K$ be the open set where $Q_c\ne Q_d$ for all $\{c,d\}\ne\{a,b\}$. The points of $(\C^2)^K$ with $m$ distinct entries form a set of dimension $2m$, and the fibres of $\pi$ over them have dimension $k-m$. So the complement of the union of the $U_{ab}$ has codimension at least two in the normal variety $X_K$, and a section is determined by its restrictions to the $U_{ab}$.

By \ref{H2} and \ref{H3}, $U_{ab}$ is the blowup of an open subset of $(\C^2)^K$ along $\{Q_a=Q_b\}$. Let $D_{ab}$ be the exceptional divisor. Then $J\OO_{U_{ab}}=\OO(-D_{ab})$. Near $D_{ab}$ the sections $1$ and $x$ of the tautological bundle of the two points $Q_a,Q_b$ are $\eps_a+\eps_b$ and $\frac{u_a+u_b}2(\eps_a+\eps_b)+\frac{u_a-u_b}2(\eps_a-\eps_b)$, and similarly for $y$. Since $I_{ab}\OO_{U_{ab}}=\OO(-D_{ab})$,
\[
\rho^*B|_{U_{ab}}=\OO\,(\eps_a+\eps_b)\ \oplus\ \OO(-D_{ab})\,(\eps_a-\eps_b)\ \oplus\ \textstyle\bigoplus_{c\ne a,b}\OO\,\eps_c ,
\]
and $g$ is a section over $U_{ab}$ if and only if each $g_E$ is a section of $\OO(D_{ab}-|E|D_{ab})$. A function that is regular outside $D_{ab}$ is regular, since the centre of the blowup has codimension two. So the condition is empty for $|E|\le1$, and for $|E|\ge2$ it says that $g_E$ vanishes to order $|E|-1$ along $D_{ab}$. The images of the $U_{ab}$ cover $(\C^2)^K$ outside a set of codimension four. Hence all $g_\varphi$ are polynomials, and \eqref{eq:N} follows.
\end{proof}

The condition \eqref{eq:N} for $a$, $b$ and $h$ involves only maps $\varphi$ with values in $\{a,b\}\cup h(A\setminus A_1)$. This has two consequences. For $J\subseteq K$ the components $g_\varphi$ with $\varphi(A)\subseteq K\setminus J$ define a restriction map
\begin{equation}\label{eq:restrict}
N(K,A)\longrightarrow N_J:=N(K\setminus J,A)\otimes\C[Q_J],\qquad g\mapsto g|_J ,
\end{equation}
which is linear over $\C[Q_K]\otimes S_A$. For $A\subseteq A'$ the product with $1=\sum_a\eps_a$ in the new factors is the map
\begin{equation}\label{eq:unit}
N(K,A)\longrightarrow N(K,A'),\qquad g\mapsto g\otimes1,\qquad(g\otimes1)_\varphi=g_{\varphi|_A},
\end{equation}
and it commutes with the restriction maps.

\section{The vanishing theorem}\label{sec:vanishing}

\subsection{Statement}\label{ss:statement}
Let $K$ and $A$ be finite sets, $|K|=k$. For $E\subseteq K$ let $K_E^\bullet(K,A)$ be the complex with the terms
\begin{equation}\label{eq:complex}
K^j_E(K,A)=\bigoplus_{J\subseteq E,\ |J|=j}N_J\otimes\bw^j\C^J,\qquad g\otimes\omega\ \mapsto\sum_{a\in E\setminus J}g|_{J\cup a}\otimes e_a\wedge\omega ,
\end{equation}
where $N_J=N(K\setminus J,A)\otimes\C[Q_J]$ as in \eqref{eq:restrict}. We write $K^\bullet(K,A)$ for $E=K$. It begins with $N(K,A)$ in degree $0$, and
\[
\Np(K,A):=H^0\bigl(K^\bullet(K,A)\bigr)=\{g\in N(K,A):\ g_\varphi=0\text{ unless }\varphi:A\to K\text{ is surjective}\}.
\]
In particular $\Np(K,A)=0$ if $|A|<|K|$.

\begin{theorem}\label{thm:sections}
Let $K\ne\varnothing$ and $A$ be finite sets.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{van-a} $H^i(H_K,P^*\otimes B^{\otimes A})=0$ for all $i>0$.
\item\label{van-b} $H^i(K_E^\bullet(K,A))=0$ for all $i>0$ and all $E\subseteq K$. In particular
\begin{equation}\label{eq:exact}
0\to\Np(K,A)\to N(K,A)\to K^1(K,A)\to\dots\to K^k(K,A)\to0
\end{equation}
is an exact sequence of $S_K$-equivariant modules over $\C[Q_K]\otimes S_A$.
\end{enumerate}
\end{theorem}

Part (a) is Theorem~\ref{thm:D}. We prove both parts by induction on $k=|K|$, for all $A$ at once. For $k\ge2$ we assume the theorem for all nonempty proper subsets of $K$.

\subsection{Reductions}\label{ss:reductions}
\emph{Reduction of \textup{(b)} to $H^1(K^\bullet(K,A))=0$.} Let $c\in E$. The summands with $c\in J$ form a subcomplex, and there is an exact sequence of complexes
\begin{equation}\label{eq:cone}
0\to K^\bullet_{E\setminus c}(K\setminus c,A)\otimes\C[Q_c]\,[-1]\to K^\bullet_E(K,A)\to K^\bullet_{E\setminus c}(K,A)\to0 .
\end{equation}
By induction the first complex has cohomology only in degree $1$; for $K=\{c\}$ this is clear. So
\[
H^i(K_E^\bullet)\cong H^i(K_{E\setminus c}^\bullet)\quad(i\ge2),\qquad H^1(K_E^\bullet)\to H^1(K_{E\setminus c}^\bullet)\ \text{ is surjective.}
\]
Since $K_\varnothing^\bullet(K,A)=N(K,A)$ is concentrated in degree $0$, the groups $H^i(K_E^\bullet)$ vanish for $i\ge2$, and they vanish for $i=1$ and all $E$ if $H^1(K^\bullet(K,A))=0$.

\smallskip
\emph{The case $k=1$.} Here $H_K=\C^2$ and $P^*\otimes B^{\otimes A}=\OO$, and $N(K,A)=\C[Q_K]\to N(\varnothing,A)\otimes\C[Q_K]$ is surjective.

\smallskip
\emph{The case $k=2$, $|A|\le1$.} Part (a) holds for $k=2$ and all $A$ by \eqref{eq:cohdim} and \eqref{eq:top}. For $A=\varnothing$ the complex $K^\bullet(K,A)$ is $\C[Q_K]\otimes\bw^\bullet\C^K$ with the exterior multiplication by $\sum_ae_a$, which is exact. For $|A|=1$ it is the isomorphism $\bigoplus_a\C[Q_K]\,\eps_a\to\bigoplus_{|J|=1}N_J$.

\smallskip
\emph{Support.} Let $k\ge2$, let $K=S\sqcup S'$ with $S,S'\ne\varnothing$, let $\ell$ be a linear form on $\C^2$, and invert $\prod_{a\in S,\,b\in S'}\ell(Q_a-Q_b)$. Then $I_{ab}$ becomes the unit ideal for $a\in S$, $b\in S'$, and the conditions \eqref{eq:N} for such pairs become empty. By \ref{H3},
\[
\begin{aligned}
\RG(H_K,P^*\otimes B^{\otimes A})_{\mathrm{loc}}&=\bigoplus_{A=L\sqcup L'}\bigl(\RG(H_S,P^*\otimes B^{\otimes L})\otimes\RG(H_{S'},P^*\otimes B^{\otimes L'})\bigr)_{\mathrm{loc}},\\
K^\bullet(K,A)_{\mathrm{loc}}&=\bigoplus_{A=L\sqcup L'}\bigl(K^\bullet(S,L)\otimes K^\bullet(S',L')\bigr)_{\mathrm{loc}} .
\end{aligned}
\]
By induction and the K\"unneth formula both sides have no cohomology in positive degrees. Every point $(Q_a)$ whose entries are not all equal is covered by such a localization. So for $i>0$ the modules $H^i(H_K,P^*\otimes B^{\otimes A})$ and $H^i(K^\bullet(K,A))$ are supported on the small diagonal, the set where all $Q_a$ are equal.

\subsection{Fewer factors than points}\label{ss:few}
Let $k\ge3$ and $|A|<k$. Let $\dd\subset\C[Q_K]$ be the ideal of the small diagonal, generated by all $u_a-u_b$ and $v_a-v_b$. We compare local cohomology along $\dd$. Put $\mathsf R=\RG(H_K,P^*\otimes B^{\otimes A})$ and $N=H^0(\mathsf R)=N(K,A)$.

\smallskip
\emph{Depth of $\mathsf R$.} One has
\begin{equation}\label{eq:depthR}
H^i_\dd(\mathsf R)=0\qquad(i\le k-2).
\end{equation}
Indeed, $\mathsf R$ is the cohomology of a vector bundle on the Cohen--Macaulay scheme $X_K$ of dimension $2k$. So $\RG_\dd(\mathsf R)$ is its local cohomology along the preimage of the small diagonal, which has dimension $(k-1)+2$ and codimension $k-1$. The same statement for the nonempty proper subsets $K'$ of $K$, together with (a) for $K'$, shows that $H^i_{\dd'}(N(K',A))=0$ for $i\le|K'|-2$, where $\dd'$ is the ideal of the small diagonal for $K'$.

\smallskip
\emph{Depth of $K^{\ge1}$.} Let $|J|=j$ with $1\le j<k$ and choose $a\in K\setminus J$. Then $\C[Q_K]=\C[Q_{K\setminus J}][z]$, where $z$ consists of the $2j$ coordinates of the $Q_c-Q_a$, $c\in J$, and $\dd$ is generated by $z$ and the ideal $\dd'$ for $K'=K\setminus J$. Therefore
\[
\RG_\dd(N_J)=\RG_{\dd'}\bigl(N(K\setminus J,A)\bigr)\otimes\RG_{(z)}(\C[z])
\]
is zero in degrees below $(k-j-1)+2j=k+j-1$. For $J=K$ the module $N_K$ is $\C[Q_K]$ or $0$, and $\RG_\dd(N_K)$ is zero in degrees below $2k-2$. The module $K^j(K,A)$ stands in degree $j$ of the complex. So the part $K^{\ge1}$ of $K^\bullet(K,A)$ satisfies
\begin{equation}\label{eq:depthK}
H^i_\dd(K^{\ge1})=0\qquad(i\le k).
\end{equation}

\smallskip
\emph{Conclusion.} The complex $\tau^{\ge1}\mathsf R$ has cohomology supported on the small diagonal, so $H^i_\dd(\tau^{\ge1}\mathsf R)=H^i(\mathsf R)$ for $i\ge1$ and it is zero for $i\le0$. From the triangle $N\to\mathsf R\to\tau^{\ge1}\mathsf R$ and \eqref{eq:depthR}, with $k-2\ge1$, we get $H^0_\dd(N)=H^1_\dd(N)=0$. With \eqref{eq:depthK} it follows that
\[
H^i_\dd\bigl(K^\bullet(K,A)\bigr)=0\qquad(i\le1).
\]
Since $|A|<k$, we have $H^0(K^\bullet(K,A))=\Np(K,A)=0$, and by Section~\ref{ss:reductions} the only cohomology of $K^\bullet(K,A)$ is $H^1$, supported on the small diagonal. Hence $H^1(K^\bullet(K,A))=H^1_\dd(K^\bullet(K,A))=0$. This proves (b), and $K^\bullet(K,A)$ is exact. So $N$ is quasi-isomorphic to $K^{\ge1}[1]$, and \eqref{eq:depthK} gives
\[
H^i_\dd(N)=0\qquad(i\le k-1).
\]
In the exact sequence $H^i_\dd(\mathsf R)\to H^i(\mathsf R)\to H^{i+1}_\dd(N)$ with $1\le i\le k-2$ both outer terms are zero, so $H^i(\mathsf R)=0$. For $i\ge k-1$ use \eqref{eq:top} and \eqref{eq:cohdim}. This proves (a).

\subsection{At least as many factors as points}\label{ss:many}
On $H_K$ consider the complex of vector bundles
\begin{equation}\label{eq:T}
\cT=\bigl[\;B\longrightarrow(B\otimes\C^2)\oplus\OO\longrightarrow B\;\bigr],\qquad
\beta\mapsto(-y\beta,x\beta;0),\quad(\beta_1,\beta_2;c)\mapsto x\beta_1+y\beta_2+c ,
\end{equation}
in the cohomological degrees $-2,-1,0$. Without the summand $\OO$ it is the Koszul complex that computes $B\Lt_{\C[x,y]}\C$. So $\cT$ is the cone of the map $\OO\to B\Lt_{\C[x,y]}\C$ given by $1\in B$. At a point of $Z_K$ the algebra $\C[x,y]/I$ is local with maximal ideal $(x,y)$. Its elements are the sums of a constant and an element of $(x,y)$, and the last map of $\cT$ is surjective at this point. So in a neighbourhood of $Z_K$ the complex $\cT$ is quasi-isomorphic to a complex of vector bundles in the degrees $-2,-1$, and $\cT^{\otimes m}$ to a complex of vector bundles in degrees $\le-m$.

The complex $\cP=P^*\Lt_{\C[Q_K]}\C$ on $H_K$, where $\C=\C[Q_K]/(Q_K)$, has cohomology in degrees $\le0$ and supported on $Z_K$. Since $\dim Z_K=k-1$,
\begin{equation}\label{eq:bound}
H^i(H_K,\cP\otimes\cT^{\otimes m})=0\qquad\text{for }i>k-1-m .
\end{equation}

Let $|A|=m\ge k$. We use induction on $m$ and assume the theorem for $K$ and all proper subsets of $A$; for subsets with fewer than $k$ elements it has been proved. Expand the tensor power of the cone,
\begin{equation}\label{eq:expandT}
\RG(H_K,\cP\otimes\cT^{\otimes A})\ =\ \Bigl[\ \bigoplus_{A'\subseteq A}\RG(H_K,P^*\otimes B^{\otimes A'})\Lt_{\C[Q_K]\otimes S_{A'}}\C\;\bigl[\,|A\setminus A'|\,\bigr]\ \Bigr],
\end{equation}
where the brackets stand for the total complex whose differential contains the maps $A'\to A'\cup i$ induced by $1\in B$. The summand $A'=A$ is a subcomplex. By induction the summands with $A'\ne A$ have cohomology only in degrees $\le-|A\setminus A'|\le-1$. The left side has cohomology only in degrees $\le k-1-m<0$ by \eqref{eq:bound}. Therefore
\[
H^i\bigl(\mathsf R\Lt_{\C[Q_K]\otimes S_A}\C\bigr)=0\quad(i\ge1),\qquad\mathsf R=\RG(H_K,P^*\otimes B^{\otimes A}).
\]
The modules $H^i(\mathsf R)$ are finitely generated over $\C[Q_K]$ and graded with degrees bounded below. If $i$ is the largest index with $H^i(\mathsf R)\ne0$, then $H^i(\mathsf R\Lt\C)=H^i(\mathsf R)\otimes\C\ne0$ by Nakayama's lemma. So $i=0$, which proves (a).

For (b) replace $\RG(H_K,P^*\otimes B^{\otimes A'})$ in \eqref{eq:expandT} by the complex $K^\bullet(K,A')$. By (a) its terms are $N_J=\RG(H_{K\setminus J},P^*\otimes B^{\otimes A'})\otimes\C[Q_J]$, and the maps \eqref{eq:unit} are those given by $1\in B$. For $|J|=j<k$ the summands $N_J$ add up to the complex $\RG(H_{K\setminus J},\cP\otimes\cT^{\otimes A})[-j]$ for the set $K\setminus J$. By \eqref{eq:bound} its cohomology lies in degrees
\[
\le(k-j)-1-m+j=k-1-m .
\]
For $J=K$ only $A'=\varnothing$ contributes, and the contribution is $\C$ in degree $k-m$. All these degrees are $\le0$. By induction $K^\bullet(K,A')$ has cohomology only in degree $0$ if $A'\ne A$, so these summands contribute degrees $\le-1$. As before, $K^\bullet(K,A)\Lt_{\C[Q_K]\otimes S_A}\C$ has no cohomology in positive degrees, and Nakayama's lemma gives $H^i(K^\bullet(K,A))=0$ for $i\ge1$. This completes the proof of Theorem~\ref{thm:sections}.\qed

\subsection{Determinants with marked points}\label{ss:marks}

Two consequences of the proof on $H_k$ will be useful. Allow rows from ordered points as well as rows from marks. Given $I\subseteq K$ and $T\subseteq A$ of the same size, let
\[
 (D_{I,T})_\varphi=\det({\bf1}_{\varphi(j)=a})_{j\in T,\,a\in I}.
\]
These are sections by \eqref{eq:N}, since the selected slots alternate and the others contain the unit.

\begin{lemma}\label{lem:allmarks}
Over $\C[Q_K]\otimes S_A$, $N(K,A)$ is generated by the $D_{I,T}$. The filtration by vanishing on assignments of image size less than $d$ has factors
\[
 \bigoplus_{|I|=d}\Np(I,A)\otimes\C[Q_{K\setminus I}].
\]
On the summand $\Np(I,A)$ the generators $D_{I,T}$ have the relations
\[
 \left(\bigcap_{\sigma:T\xrightarrow{\sim} I}
             (p_i-Q_{\sigma(i)}:i\in T)\right)D_{I,T}=0,\qquad
 \sum_{j=0}^d(-1)^j D_{I,U\setminus u_j}=0\quad (|U|=d+1).
\]
\end{lemma}
\begin{proof}
First take $I=K$. Apply the complex \eqref{eq:CM}, including also the Koszul differential on all ordered coordinates, to $\Np(K,\cdot)$. Resolve it by \eqref{eq:exact}. The computation after \eqref{eq:expandT} puts the columns $J\ne K$ in cohomological degrees at most $k-1-|A|$, and the column $J=K$ gives a single scalar in degree $k-|A|$. Consequently the homology in degree $i$ vanishes for $|A|>k+i$ and has dimension at most one at equality. Lemma~\ref{lem:systems} applies unchanged since the extra coordinate complex resolves the residue field of a polynomial ring on the free systems. At $|A|=k$ the determinant is nonzero of degree zero, and there are no surjections from fewer slots. Its annihilator is the indicated graph ideal by evaluating on bijections. At $k+1$ the alternating relation follows by adjoining a repeated unit column. Its degree is zero, so it cannot come from the graph ideals or positive-degree multiples. This proves the presentation, including the empty image by the conventions of Section~\ref{sec:hilb}.

Restriction to assignments with image $I$ embeds each filtration quotient in the indicated sum by \eqref{eq:restrict}. The determinant $D_{I,T}$ lifts its namesake on $I$ and vanishes on all other images of size at most $|I|$. Thus every summand lifts, proving both assertions.
\end{proof}

Let $F_k$ be the universal family on $H_k$. On $X_k$ write $\theta_i=\ev_{Q_i}\in B^*$ and on $F_k$ write $\theta(p)=\ev_p$. We use these symbols in the exterior algebra. For $S=\{i_1<\cdots<i_b\}$ put $\theta_S=\theta_{i_1}\cdots\theta_{i_b}$.

\begin{lemma}\label{lem:oddmarks}
In exterior degree $b$ the sections of $P\otimes\bw^b B^*\otimes B^{\otimes d}$ are sums of
\[
                a\prod_{j=1}^d h_j(p_j,\theta(p_j)),
\]
where $a$ is a polynomial in $Q_i,\theta_i$ and each $h_j$ is a polynomial in two even variables and one odd variable.
\end{lemma}
\begin{proof}
By \ref{H1} we may use $P^*\otimes\bw^{k-b} B$ with a sign twist. Apply Lemma~\ref{lem:allmarks} and alternate the first $k-b$ slots. Split multipliers into products in the individual slots. In those first slots selected by the minor take the same multiplier $f$ by polarization, since the two alternations make their dependence symmetric. Write $I$ for the selected labels, $E$ for the coordinate rows at the selected extra marks, and $U$ for the columns of values of the unselected multipliers in the first block followed by $b$ copies of the odd column $(\theta_i)_i$. With products in column order the complementary minor is, up to a nonzero constant and the extra multipliers,
\[
 \det\begin{pmatrix}\operatorname{diag}(f(Q_i))|_I&U\\ E|_I&0\end{pmatrix}.
\]
Here $|_I$ keeps columns in $I$. Expanding in those columns assigns each selected label once, and the odd columns produce $b!$ times the exterior monomial on the remaining rows. Replace $f$ by $1+vf$ and extract the coefficient of $v$ to the power of the number of selected first slots at the end. The diagonal is now invertible over formal series. Subtract the corresponding scaled top rows from each bottom row. Its new right part is the negative of the row of $U$ evaluated at that mark divided by $1+vf(p)$. Expansion in the first columns gives the assertion coefficient by coefficient. All identities can be tested on distinct ordered points since the sections are locally free over $H_k$.
\end{proof}

\section{The zero fibre}\label{sec:zero}

For $F\in D^b(H_K)$ put $\Phi_K(F)=\RG(H_K,P^*\otimes F)$, a complex of $S_K$-equivariant $\C[Q_K]$-modules. By \ref{H1} and \ref{H4} the functor $\Phi_K$ is an equivalence. For an $S_K$-equivariant module $M$ let $M^{\sgn}$ be its $\sgn$-isotypic part. Since $(P^*)^{\sgn}=\OO(-1)$ by \ref{H1},
\begin{equation}\label{eq:signpart}
\Phi_K(F)^{\sgn}=\RG\bigl(H_K,F(-1)\bigr).
\end{equation}

\begin{proposition}\label{prop:zero}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{zf-a} $H^i(Z_k,P^*\otimes B^{\otimes n})=0$ for $i>0$. For every partition $\lambda$ the bigraded Frobenius series of $\sgn\otimes H^0(Z_k,P^*\otimes\SF_\lambda B)$ is $\Delta_{s_\lambda}e_k$, where $\SF_\lambda$ is the Schur functor.
\item\label{zf-b} There are torus-equivariant isomorphisms, natural in $F\in D^b(H_K)$,
\begin{equation}\label{eq:key}
\RG\bigl(Z_K,F(-1)\bigr)\ \cong\ \bigl(\Phi_K(F)\Lt_{\C[Q_K]}\C\bigr)^{\sgn}.
\end{equation}
Up to a nonzero constant they identify the restriction $\RG(H_K,F(-1))\to\RG(Z_K,F(-1))$ with the map $M^{\sgn}\to(M\Lt_{\C[Q_K]}\C)^{\sgn}$ for $M=\Phi_K(F)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Tensor \eqref{eq:koszul} with $P^*\otimes B^{\otimes n}$. The terms are direct summands of sums of bundles $P^*\otimes B^{\otimes m}$ and have no higher cohomology by Theorem~\ref{thm:sections}. A sheaf with a finite left resolution by such sheaves has no higher cohomology. The alternating sum of the terms of \eqref{eq:koszul} has at $I_\mu$ the character $\Pi_\mu B_\mu$ with $\Pi_\mu=(1-q)(1-t)\prod_{(c,d)\in\mu,\,(c,d)\ne(0,0)}(1-q^ct^d)$. By \eqref{eq:local} the Frobenius series of $\sgn\otimes H^0(Z_k,P^*\otimes\SF_\lambda B)$ is
\[
\sum_{|\mu|=k}\frac{\Pi_\mu B_\mu\;s_\lambda[B_\mu]\,\Ht_\mu}{w_\mu}=\Delta_{s_\lambda}\sum_{|\mu|=k}\frac{\Pi_\mu B_\mu\,\Ht_\mu}{w_\mu}=\Delta_{s_\lambda}e_k ,
\]
where the last step is the expansion of $e_k$ in modified Macdonald polynomials \cite{GHT99}, \cite[Proposition~3.11]{Hai02}.

(b) By (a) with $\lambda=\varnothing$, $H^0(Z_K,P^*)=\C$ with trivial action of $S_K$, and there is no other cohomology. Serre duality on the Cohen--Macaulay scheme $Z_K$ of dimension $k-1$ gives
\[
\RG(Z_K,P\otimes\omega_{Z_K})=\C[-(k-1)] .
\]
Since $Z_K$ has codimension $k+1$ in $H_K$ and $\omega_{H_K}\cong\OO$, the derived dual of $\OO_{Z_K}(-1)$ is $\cG=\omega_{Z_K}(1)[-(k+1)]$. As $P^*(1)=P\otimes\sgn$, we obtain
\[
\Phi_K(\cG)=\sgn\otimes\RG(Z_K,P\otimes\omega_{Z_K})[-(k+1)]=\sgn\otimes\C[-2k].
\]
Let $M=\Phi_K(F)$. Then
\[
\RG(Z_K,F(-1))=\RHom(\cG,F)=\RHom_{\C[Q_K]}(\C[-2k],M)^{\sgn}.
\]
The Koszul complex of the $2k$ variables of $\C[Q_K]$ is self-dual, so $\RHom_{\C[Q_K]}(\C[-2k],M)$ is the tensor product of $M\Lt\C$ and a determinant of $\C^2\otimes\C^K$. The latter is $\sgn^2=1$ as a representation of $S_K$. This is \eqref{eq:key} up to a character of the torus.

The restriction map is induced by the dual $\cG\to\OO(1)$ of $\OO(-1)\to\OO_{Z_K}(-1)$. Under $\Phi_K$ it becomes a nonzero map $\sgn\otimes\C[-2k]\to\Phi_K(\OO(1))=\sgn\otimes\C[Q_K]$, an element of $\Ext^{2k}_{\C[Q_K]}(\C,\C[Q_K])$. This space is one-dimensional and spanned by the class that induces the natural map $M\to M\Lt\C$. For $F=\OO(1)$ both sides of \eqref{eq:key} contain the image of $1$ in degree zero. So the torus character is trivial.
\end{proof}

For $k\ge1$ and a finite set $A$ put
\begin{equation}\label{eq:W}
W_{A,k}=H^0\bigl(Z_k,B^{\otimes A}(-1)\bigr),
\end{equation}
and let $W_{\varnothing,0}=\C$ and $W_{A,0}=0$ for $A\ne\varnothing$. For $A=[n]$ we write $W_{n,k}$. By Theorem~\ref{thm:sections}, $\Phi_K(B^{\otimes A})=N(K,A)$. By Proposition~\ref{prop:zero} the bundle $B^{\otimes A}(-1)$ has no higher cohomology on $Z_k$, and
\begin{equation}\label{eq:WN}
W_{A,k}=\bigl(N(K,A)\otimes_{\C[Q_K]}\C\bigr)^{\sgn},\qquad\Tor_i^{\C[Q_K]}\bigl(N(K,A),\C\bigr)^{\sgn}=0\quad(i>0)
\end{equation}
for $|K|=k$. This is also true for $K=\varnothing$. The maps \eqref{eq:unit} induce the maps $W_{A,k}\to W_{A',k}$, $s\mapsto s\otimes1$, for $A\subseteq A'$.

\begin{proposition}\label{prop:W}
For $n,k\ge1$ the bigraded Frobenius series of $\sgn\otimes W_{n,k}$ is $\Delta_{e_{k-1}}e_n$.
\end{proposition}

\begin{proof}
One has $B^{\otimes n}=\bigoplus_{|\lambda|=n}\SF_\lambda B\otimes S^\lambda$ with the irreducible representations $S^\lambda$ of $S_n$. By \eqref{eq:signpart} and Proposition~\ref{prop:zero}(a) the bigraded Hilbert series of $H^0(Z_k,\SF_\lambda B(-1))$ is $\langle\Delta_{s_\lambda}e_k,h_k\rangle$. Haglund's identity \cite{Hag04}
\begin{equation}\label{eq:Haglund}
\langle\Delta_{\omega f}\,e_k,h_k\rangle=\langle\Delta_{e_{k-1}}e_n,f\rangle\qquad(f\text{ homogeneous of degree }n)
\end{equation}
turns it into $\langle\Delta_{e_{k-1}}e_n,s_{\lambda'}\rangle$. The representation $\sgn\otimes S^\lambda$ has the Frobenius characteristic $s_{\lambda'}$.
\end{proof}

\begin{theorem}\label{thm:ses}
For $k\ge0$ and $|K|=k$ put $\Vp_{A,k}=\bigl(\Np(K,A)\otimes_{\C[Q_K]}\C\bigr)^{\sgn}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{ses-a} $\Vp_{A,0}=W_{A,0}$, and for $k\ge1$ there are exact sequences of bigraded $S_A$-modules
\begin{equation}\label{eq:ses}
0\to\Vp_{A,k}\to W_{A,k}\to\Vp_{A,k-1}\to0
\end{equation}
that commute with the maps induced by inclusions $A\subseteq A'$.
\item\label{ses-b} $\Vp_{A,k}=0$ if $|A|<k$.
\item\label{ses-c} For $n,k\ge1$ the bigraded Frobenius series of $\sgn\otimes\Vp_{n,k}$ is $\Delta'_{e_{k-1}}e_n$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part (b) and the case $k=0$ follow from the definitions. Let $k\ge1$ and apply the functor $M\mapsto(M\Lt_{\C[Q_K]}\C)^{\sgn}$ to the exact sequence \eqref{eq:exact}. The term $K^j(K,A)$ is the sum of the $N_J\otimes\bw^j\C^J$ with $|J|=j$. The group $S_J$ acts on $N_J=N(K\setminus J,A)\otimes\C[Q_J]$ through the second factor, and on $\bw^j\C^J$ by $\sgn$. So the projection to the summand of one set $J$ gives
\[
\bigl(K^j(K,A)\Lt_{\C[Q_K]}\C\bigr)^{\sgn}\cong\bigl(N(K\setminus J,A)\Lt_{\C[Q_{K\setminus J}]}\C\bigr)^{\sgn}=W_{A,k-j}
\]
in degree $0$, by \eqref{eq:WN}. Therefore $(\Np(K,A)\Lt\C)^{\sgn}$ is represented by a complex
\begin{equation}\label{eq:Wcomplex}
W_{A,k}\to W_{A,k-1}\to\dots\to W_{A,1}\to W_{A,0}
\end{equation}
in the degrees $0,\dots,k$. Its cohomology in degree $-i$ is $\Tor_i(\Np(K,A),\C)^{\sgn}$, which vanishes for $i<0$ by definition and for $i>0$ by the degrees of this complex. So \eqref{eq:Wcomplex} is exact except at $W_{A,k}$, where the kernel is $\Vp_{A,k}$.

It remains to compare the maps for different $k$. For $m\ge1$ let $\rho_m:W_{A,m}\to W_{A,m-1}$ be induced by the restriction $N(K',A)\to N(K'\setminus c,A)\otimes\C[Q_c]$, where $|K'|=m$ and $c\in K'$ is fixed. We claim that the map $W_{A,k-j}\to W_{A,k-j-1}$ in \eqref{eq:Wcomplex} is $\pm(j+1)\rho_{k-j}$. Let $g$ be a $\sgn$-isotypic element of $K^j(K,A)\otimes\C$ and let $|J|=j+1$. By \eqref{eq:complex} the component at $J$ of the image of $g$ is a sum $\sum_{a\in J}\tau_a$, where $\tau_a$ comes from the component of $g$ at $J\setminus a$ by the restriction to $K\setminus J$. For $\sigma\in S_J$ one has
\[
\sigma\tau_a=\sgn(\sigma)\,\tau_{\sigma(a)},\qquad\sigma\tau_a=\sgn(\sigma)\,\tau_a ,
\]
the first because $g$ is $\sgn$-isotypic, and the second because $S_J$ acts trivially on $N_J\otimes\C=N(K\setminus J,A)\otimes\C$ and by $\sgn$ on $\bw^{j+1}\C^J$. So all $\tau_a$ are equal, and the claim follows. Hence $\Vp_{A,k}=\ker\rho_k$ for every $k\ge1$, and the exactness of \eqref{eq:Wcomplex} at $W_{A,k-1}$ gives $\im\rho_k=\ker\rho_{k-1}=\Vp_{A,k-1}$ for $k\ge2$ and $\im\rho_1=W_{A,0}$. This proves (a).

By (a), Proposition~\ref{prop:W} and $e_m[B_\mu]=e_m[B_\mu-1]+e_{m-1}[B_\mu-1]$, the Frobenius series of $\sgn\otimes\Vp_{n,k}$ is
\[
\sum_{j=0}^{k-1}(-1)^j\Delta_{e_{k-1-j}}e_n=\sum_{j=0}^{k-1}(-1)^j\bigl(\Delta'_{e_{k-1-j}}+\Delta'_{e_{k-2-j}}\bigr)e_n=\Delta'_{e_{k-1}}e_n .\qedhere
\]
\end{proof}

\subsection*{The determinants}
Let $T=\{t_1<\dots<t_k\}$ be a subset of an ordered set $A$. The inclusion of $\OO=\det B\otimes\OO(-1)$ in $B^{\otimes T}(-1)$ given by
\[
b_1\wedge\dots\wedge b_k\ \mapsto\ \sum_{w\in S_k}\sgn(w)\,b_{w(1)}\otimes\dots\otimes b_{w(k)}
\]
defines a nowhere vanishing section of $B^{\otimes T}(-1)$ on $H_k$. With the function $1$ in the factors of $A\setminus T$ it is a section $D_T$ of $B^{\otimes A}(-1)$ of bidegree $(0,0)$.

\begin{lemma}\label{lem:DT}
The restriction of $D_T$ to $Z_k$ is a nonzero element of $\Vp_{A,k}$. For $p\in\C[x_i,y_i:i\in T]^{S_T}$ without constant term one has $p\,D_T=0$ in $\Vp_{A,k}$.
\end{lemma}

\begin{proof}
It suffices to consider $A=T$. By \ref{H2} the component of $D_T$ at $\varphi:T\to[k]$ is the sign of $\varphi$ if $\varphi$ is bijective and $0$ otherwise. So $D_T\in\Np([k],T)^{\sgn}$, and by Proposition~\ref{prop:zero}(b) its restriction to $Z_k$ lies in $\Vp_{T,k}\subseteq W_{T,k}$. By a theorem of Weyl it is enough to prove the second statement for $p=\sum_{i\in T}x_i^ay_i^b$ with $(a,b)\ne(0,0)$. The operator $p$ acts on the image of $\det B$ in $B^{\otimes T}$ by the trace of $x^ay^b$ on $B$. This is the function $\sum_{c}u_c^av_c^b$ on $H_k$, which vanishes on $Z_k$.
\end{proof}

\section{Generators, relations and syzygies}\label{sec:syz}

\subsection{Systems of modules}\label{ss:systems}
We now fix $k$ and let $A$ vary. A \emph{system} $M$ consists of a graded $S_A$-module $M_A$ for every finite ordered set $A$, with degrees bounded below, and of $S_A$-linear maps $M_A\to M_{A'}$ of degree zero for $A\subseteq A'$ that are compatible with composition. Examples are $W_{\cdot,k}$ and $\Vp_{\cdot,k}$. For a finite set $T$ the free system $F(T)$ has $F(T)_A=S_A$ if $T\subseteq A$ and $F(T)_A=0$ otherwise. For a system $M$ let $C(M)_A$ be the complex
\begin{equation}\label{eq:CM}
C(M)_A=\bigoplus_{A'\subseteq A}M_{A'}\otimes\bw^\bullet\bigl(\C^2\otimes\C^{A'}\bigr)\otimes\bw^{|A\setminus A'|}\C^{A\setminus A'} .
\end{equation}
Its homological degree is the exterior degree in the second factor plus $|A\setminus A'|$, and its differential is the sum of the Koszul differential of the variables $x_i,y_i$, $i\in A'$, and of the maps $M_{A'}\to M_{A'\cup i}$, $i\in A\setminus A'$. Let $H_i(M)_A$ be its homology. In degree zero
\begin{equation}\label{eq:H0}
H_0(M)_A=M_A\Big/\sum_{i\in A}\bigl(x_iM_A+y_iM_A+\im(M_{A\setminus i}\to M_A)\bigr)
\end{equation}
is the space of new generators in $M_A$.

\begin{lemma}\label{lem:systems}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item A short exact sequence of systems gives a long exact sequence of the groups $H_i(-)_A$.
\item Let $m_\alpha\in M_{A_\alpha}$ be homogeneous elements such that for every $A$ the classes of the $m_\alpha$ with $A_\alpha=A$ form a basis of $H_0(M)_A$. Then the map $\bigoplus_\alpha F(A_\alpha)\to M$ with $1\mapsto m_\alpha$ is surjective, and its kernel $R$ satisfies $H_0(R)\cong H_1(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The functor $M\mapsto C(M)_A$ is exact. (b) The surjectivity follows by induction on $|A|$ from \eqref{eq:H0} and Nakayama's lemma. For $T\subseteq A'$ the Koszul complex of $F(T)_{A'}=S_{A'}$ is a resolution of $\C$. So $C(F(T))_A$ is quasi-isomorphic to $\bigoplus_{T\subseteq A'\subseteq A}\bw^{|A\setminus A'|}\C^{A\setminus A'}$, which is exact if $A\ne T$ and equal to $\C$ in degree zero if $A=T$. Hence $H_1(F)=0$ and $H_0(F)\cong H_0(M)$ for $F=\bigoplus_\alpha F(A_\alpha)$, and (a) gives $H_0(R)\cong H_1(M)$.
\end{proof}

So $H_1(M)$ is the space of new relations. In the same way $H_i(M)_A$ is the space of new $i$-th syzygies in a minimal resolution of $M$ by free systems.

\subsection{The count}\label{ss:count}
\begin{proposition}\label{prop:count}
For $k\ge1$ and $i\ge0$ one has $H_i(W_{\cdot,k})_A=0$ if $|A|\ge k+i$.
\end{proposition}

\begin{proof}
Restrict the complex $\cT$ of \eqref{eq:T} to $Z_k$. The bundles $B^{\otimes A'}(-1)$ have no higher cohomology on $Z_k$, and their global sections are the $W_{A',k}$. The tensor power $\cT^{\otimes A}$ of the cone of $\OO\to B\Lt_{\C[x,y]}\C$ has the terms \eqref{eq:CM} with $B^{\otimes A'}$ in place of $M_{A'}$. Therefore
\[
C(W_{\cdot,k})_A=\Gamma\bigl(Z_k,\cT^{\otimes A}(-1)\bigr),\qquad
H_i(W_{\cdot,k})_A=H^{-i}\bigl(Z_k,\cT^{\otimes A}(-1)\bigr).
\]
On $Z_k$ the complex $\cT^{\otimes A}$ is quasi-isomorphic to a complex of vector bundles in cohomological degrees $\le-|A|$, and $\dim Z_k=k-1$. So its cohomology is zero in degrees above $k-1-|A|$, and $-i>k-1-|A|$ holds for $|A|\ge k+i$.
\end{proof}

\begin{theorem}\label{thm:syz}
Let $k,i\ge0$. Then $H_i(\Vp_{\cdot,k})_A=0$ if $|A|>k+i$. If $|A|=k+i$, then $H_i(\Vp_{\cdot,k})_A$ is a single copy of the sign representation of the permutation group of $A$, in bidegree $(0,0)$.
\end{theorem}

\begin{proof}
For $k=0$ the complex $C(\Vp_{\cdot,0})_A$ is $\bw^{|A|}\C^A$ in homological degree $|A|$, so $H_i(\Vp_{\cdot,0})_A$ is $\C$ if $|A|=i$ and zero otherwise. Let $k\ge1$ and $|A|\ge k+i$. The long exact sequence of \eqref{eq:ses} contains
\[
H_{i+1}(\Vp_{\cdot,k-1})_A\longrightarrow H_i(\Vp_{\cdot,k})_A\longrightarrow H_i(W_{\cdot,k})_A ,
\]
and the last term is zero by Proposition~\ref{prop:count}. So $H_i(\Vp_{\cdot,k})_A$ is a quotient of $H_{i+1}(\Vp_{\cdot,k-1})_A$. Since $k+i=(k-1)+(i+1)$, induction on $k$ proves the vanishing and the upper bound of one on the boundary. For equality let $|A|=k+i$ and use the oriented volume $\epsilon_B$ of each ordered subset $B$. Write $[T,A\setminus T]$ for the sign of the indicated shuffle. Then
\[
    \sum_{\substack{T\subseteq A\\|T|=k}}
     [T,A\setminus T]\,D_T\otimes\epsilon_{A\setminus T}
\]
is a degree-zero cycle in \eqref{eq:CM}. Indeed the component of its boundary at a $(k+1)$-set is the alternating sum of the $k$-minors obtained by deleting one point. This vanishes by expanding the determinant with a repeated unit column. No term of internal degree zero can map to it from degree $i+1$: a Koszul factor has positive internal degree, and $\Vp_{B,k}=0$ for $|B|<k$. Its components are nonzero by Lemma~\ref{lem:DT}, and the shuffle sign makes it alternating.
\end{proof}

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\newcommand{\diagone}{\textcolor{mC}{\textbf{1}}}
\newcommand{\z}{\textcolor{black!35}{0}}
\begin{tabular}{@{}l@{\hspace{1.6em}}rrrrrrrrr@{}}
\toprule
$i$&0&1&2&3&4&5&6&7&8\\
\midrule
$k=2,\ |A|=2$&\diagone&5&9&7&2&&&&\\
$k=2,\ |A|=3$&\z&\diagone&11&30&33&16&3&&\\
$k=2,\ |A|=4$&\z&\z&\diagone&24&80&112&80&29&4\\
\midrule
$k=3,\ |A|=3$&\diagone&9&32&57&54&26&5&&\\
$k=3,\ |A|=4$&\z&\diagone&23&112&250&304&202&67&9\\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{The dimensions of $H_i(\Vp_{\cdot,k})_A$: the number of generators ($i=0$), relations ($i=1$) and higher syzygies of the modules $\Vp_{\cdot,k}$ that appear for the first time with $|A|$ indices. The entries on the line $|A|=k+i$ are $1$, and the entries before them are $0$.}
\label{tab:syz}
\end{table}

Table~\ref{tab:syz} shows the first cases. For $i=0$ the theorem says that $\Vp_{A,k}$ has no new generators for $|A|>k$, and for $i=1$ that it has no new relations for $|A|>k+1$.

\begin{theorem}\label{thm:pres}
Let $A$ be a finite ordered set and $k\ge1$. The $S_A$-module $\Vp_{A,k}$ is generated by the elements $D_T$ with $T\subseteq A$, $|T|=k$. Its relations are generated by
\begin{align}
p\;D_T&=0\qquad\text{for }p\in\C[x_i,y_i:i\in T]^{S_T}\text{ without constant term},\label{eq:rel1}\\
\sum_{j=0}^k(-1)^jD_{U\setminus i_j}&=0\qquad\text{for }U=\{i_0<\dots<i_k\}\subseteq A .\label{eq:rel2}
\end{align}
\end{theorem}

\begin{proof}
\emph{Generators.} By Theorem~\ref{thm:ses}(b) and Theorem~\ref{thm:syz} the space $H_0(\Vp_{\cdot,k})_A$ vanishes for $|A|\ne k$, and for $|A|=k$ it has dimension at most one and degree zero. In the latter case $\Vp_{A,k}$ is generated by one element of degree zero, and by Lemma~\ref{lem:DT} it is generated by $D_A$. Lemma~\ref{lem:systems}(b) gives the first statement.

\emph{Relations.} The relation \eqref{eq:rel1} is Lemma~\ref{lem:DT}. The left side of \eqref{eq:rel2} is the expansion of a determinant with $k+1$ rows, indexed by $U$, whose columns are $1,b_1,\dots,b_k$ for a local basis $b_1,\dots,b_k$ of $B$. It is zero since $1$ is a linear combination of the $b_j$. Let $R$ be the kernel of $\bigoplus_{|T|=k}F(T)\to\Vp_{\cdot,k}$. By Lemma~\ref{lem:systems}(b) and Theorem~\ref{thm:syz}, $H_0(R)_A\cong H_1(\Vp_{\cdot,k})_A$ is zero for $|A|>k+1$, and it is zero for $|A|<k$ since $R_A=0$. So $R$ is generated by $R_A$ with $|A|=k$ and by representatives of $H_0(R)_A$ with $|A|=k+1$.

Let $|A|=k$. By Lemma~\ref{lem:DT} the module $\Vp_{A,k}=S_AD_A$ is a quotient of the ring of diagonal coinvariants $S_A/(S_A^{S_k})_+S_A$. The Frobenius series of $\sgn\otimes\Vp_{A,k}$ is $\Delta'_{e_{k-1}}e_k=\nabla e_k$ by Theorem~\ref{thm:ses}(c), and this is also the Frobenius series of the diagonal coinvariants \cite{Hai02}. So the two modules are isomorphic, and $R_A$ is generated by the relations \eqref{eq:rel1}.

Let $|A|=k+1$. The element $\sum_j(-1)^je_{A\setminus i_j}$ of $R_A$, where $e_T$ is the generator of $F(T)$, is nonzero and of degree zero. The modules $R_{A\setminus i}$ have no elements of degree zero, since $D_{A\setminus i}\ne0$. So this element has a nonzero class in $H_0(R)_A$. By Theorem~\ref{thm:syz} it spans $H_0(R)_A$.
\end{proof}

\section{Superspace Vandermondes}\label{sec:super}

\subsection{Duality}\label{ss:dual}
Put $S=\C[X,Y]$ and $r=n-k$. For $s\in S$ let $s(\partial)$ be the operator obtained by $x_i\mapsto\dx i$, $y_i\mapsto\dy i$. The pairing $\langle s,g\rangle=(s(\partial)g)(0)$ between $S$ and $\C[X,Y]$ is perfect in each bidegree. Let $L\subset\Omega_n$ be a bigraded subspace of degree $r$ in $\Theta$ that is closed under all $\dx i,\dy i$. Its graded dual $L^\vee$, with the dual of $L_{(a,b)}$ in bidegree $(a,b)$, is an $S$-module by $(s\lambda)(f)=\lambda(s(\partial)f)$. For $|T|=k$ let $\lambda_T\in L^\vee$ be given by $\lambda_T(f)=f_T(0)$. Since the pairing is perfect, the $\lambda_T$ generate $L^\vee$, and $L$ is the set of all $f\in\Omega_n$ of degree $r$ in $\Theta$ with
\begin{equation}\label{eq:dualrel}
\sum_Ts_T(\partial)f_T=0\qquad\text{for every relation }\ \sum_Ts_T\lambda_T=0\ \text{ in }L^\vee .
\end{equation}
Generators of the module of relations are sufficient here.

\begin{proposition}\label{prop:dual}
The map $\lambda_T\mapsto(-1)^{\sum_{i\in T}i}\,D_T$ extends to an isomorphism of bigraded $S$-modules
\[
V_{n,k}^\vee\ \cong\ \Vp_{n,k},
\]
which is $S_n$-equivariant after the tensor product of the right side with $\sgn$.
\end{proposition}

\begin{proof}
\emph{The coefficients of $\Delta_n(a^r)$.} The coefficient of $\theta_{[n]\setminus T}$ in \eqref{eq:Vand} comes from the permutations $w$ with $w(\{1,\dots,r\})=[n]\setminus T$. Such a $w$ is the product of permutations of the two blocks and the permutation $w_T$ that is increasing on both blocks, with $\sgn(w_T)=c\,(-1)^{\sum_{i\in T}i}$ for a sign $c$ independent of $T$. The permutations of $[n]\setminus T$ contribute $r!$, since the signs of $w$ and of the reordered $\theta_i$ cancel. So there is a constant $c'\ne0$ with
\begin{equation}\label{eq:coeffV}
\Delta_n(a^r)_T=c'\,(-1)^{\sum_{i\in T}i}\ \prod_{i\notin T}x_i^a\ \det\bigl(x_i^{\,j}\bigr)_{i\in T,\,0\le j<k}.
\end{equation}

\emph{Relations.} The operators $E_j$ commute with each other and with the $\dx i$, and $[\dy i,E_j]=\dx i^{\,j}$. So $V_n(a^r)$ is spanned by the derivatives of the coefficients in $c_1,c_2,\dots$ of $\exp(\sum_jc_jE_j)\Delta_n(a^r)$. Put $c(z)=\sum_{j\ge1}c_jz^j$. For $h\in S$ and a polynomial $F$ in $X$ alone one has $\exp(\sum_jc_jE_j)F=\prod_i\exp(y_i\,c(\dx i))F$, and hence
\[
\bigl\langle h,\exp\bigl(\textstyle\sum_jc_jE_j\bigr)F\bigr\rangle=\bigl(\,\widehat h(\dx1,\dots,\dx n)\,F\bigr)(0),\qquad\widehat h(z)=h\bigl(z_1,\dots,z_n,c(z_1),\dots,c(z_n)\bigr).
\]
Therefore $\sum_Ts_T\lambda_T=0$ in $V_n(a^r)^\vee$ if and only if $\sum_T\bigl(\widehat g\,\widehat s_T(\partial_X)\Delta_n(a^r)_T\bigr)(0)=0$ for all $g\in S$.

Let $a=k-1$ and $\mathcal A=\C[z_1,\dots,z_n]/(z_1^k,\dots,z_n^k)$. All exponents of the monomials in \eqref{eq:coeffV} are at most $k-1$, and the product of their factorials is the same for all monomials and all $T$. So $(h(\partial_X)\Delta_n(a^r)_T)(0)$ is a constant multiple of $(-1)^{\sum_{i\in T}i}$ times the coefficient of $\prod_iz_i^{k-1}$ in
\[
h\cdot\det\bigl(z_i^{\,k-1-j}\bigr)_{i\in T,\,0\le j<k}=\pm h\cdot\det\bigl(z_i^{\,j}\bigr)_{i\in T,\,0\le j<k},
\]
with the same constant and the same sign for all $T$. The coefficient of $\prod_iz_i^{k-1}$ is a perfect pairing $\mathcal A\times\mathcal A\to\C$. Taking all $g\in\C[X]$ we see that
\begin{equation}\label{eq:relchart}
\sum_Ts_T\lambda_T=0\iff\sum_T(-1)^{\sum_{i\in T}i}\,\widehat s_T(z)\,\det\bigl(z_i^{\,j}\bigr)_{i\in T,\,0\le j<k}=0\ \text{ in }\mathcal A[c_1,\dots,c_{k-1}] .
\end{equation}

\emph{The chart.} The points of $Z_k$ at which $1,x,\dots,x^{k-1}$ is a basis of $B$ are the ideals $(x^k,\,y-c(x))$ with $c(x)=c_1x+\dots+c_{k-1}x^{k-1}$. They form an open subset $\C^{k-1}$ of $Z_k$. There $B=\C[c_1,\dots,c_{k-1}][z]/(z^k)$ with $x=z$ and $y=c(z)$, and $\OO(-1)$ is trivialized by $(1\wedge x\wedge\dots\wedge x^{k-1})^{-1}$. So the sections of $B^{\otimes n}(-1)$ on the chart form $\mathcal A[c_1,\dots,c_{k-1}]$ with $x_i=z_i$ and $y_i=c(z_i)$, and $D_T$ is the determinant in \eqref{eq:relchart}. Since $Z_k$ is reduced and irreducible, the restriction of $W_{n,k}$ to the chart is injective. By \eqref{eq:relchart} the $\lambda_T$ and the $(-1)^{\sum_{i\in T}i}D_T$ satisfy the same relations. The $D_T$ generate $\Vp_{n,k}$ by Theorem~\ref{thm:pres}.

\emph{Equivariance.} For $w\in S_n$ one has $w\lambda_T=\sgn(w|_{[n]\setminus T})\,\lambda_{w(T)}$ and $wD_T=\sgn(w|_T)\,D_{w(T)}$, where $\sgn(w|_T)$ is $-1$ to the number of inversions of $w$ on $T$. The formula for $\sgn(w_T)$ gives $\sgn(w)=\sgn(w|_T)\,\sgn(w|_{[n]\setminus T})\,(-1)^{\sum_{i\in T}i+\sum_{i\in w(T)}i}$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}]
A finite-dimensional representation of $S_n$ is isomorphic to its dual. By Proposition~\ref{prop:dual} the bigraded Frobenius series of $V_{n,k}$ is that of $\sgn\otimes\Vp_{n,k}$, which is $\Delta'_{e_{k-1}}e_n$ by Theorem~\ref{thm:ses}(c).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:B}}]
By Theorem~\ref{thm:pres} and Proposition~\ref{prop:dual} the relations between the $\lambda_T$ in $V_{n,k}^\vee$ are generated by $p\,\lambda_T=0$ for the symmetric polynomials $p$ in the pairs $(x_i,y_i)$, $i\in T$, without constant term, and by
\begin{equation}\label{eq:rel3}
\sum_{j=0}^k(-1)^{j+i_j}\,\lambda_{U\setminus i_j}=0,\qquad U=\{i_0<\dots<i_k\}.
\end{equation}
By \eqref{eq:dualrel} an element $f$ of degree $n-k$ in $\Theta$ lies in $V_{n,k}$ if and only if $p(\partial)f_T=0$ for all $p$ and $T$ and $\sum_j(-1)^{j+i_j}f_{U\setminus i_j}=0$ for all $U$. By Weyl's theorem the first condition is \eqref{eq:harm}. For the second, $\partial\theta_{([n]\setminus U)\cup i}/\partial\theta_i$ is $\theta_{[n]\setminus U}$ times $-1$ to the number of elements of $[n]\setminus U$ below $i$. For $i=i_j$ this number is $i_j-1-j$. So
\[
(Df)_U=-\sum_{j=0}^k(-1)^{j+i_j}f_{U\setminus i_j},
\]
and the second condition is $Df=0$.
\end{proof}

\subsection{The second family}\label{ss:second}
\begin{lemma}\label{lem:closed}
Let $L_{n,k}$ be the space of all $f\in\Omega_n$ of degree $n-k$ in $\Theta$ such that $f_T$ is diagonally harmonic in $T$ for all $T$. Then $L_{n,k}$ is closed under $\dx i$, $\dy i$ and $E_j$, and it contains $\Delta_n(a^{n-k})$ for all $a\ge0$.
\end{lemma}

\begin{proof}
For $(a,b)\ne(0,0)$ the operator $p_{a,b}=\sum_{i\in T}\dx i^{\,a}\dy i^{\,b}$ commutes with $\dx i$ and $\dy i$, and
\[
[\,p_{a,b},E_j\,]=b\sum_{i\in T}\dx i^{\,a+j}\dy i^{\,b-1}=b\,p_{a+j,b-1},
\]
which annihilates $f_T$ since $j\ge1$. By \eqref{eq:coeffV} the coefficient of $\Delta_n(a^r)$ at $T$ is a Vandermonde determinant in the $x_i$, $i\in T$, times a monomial in the other variables.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:C}}]
Let $r=n-k$. The operator $D$ commutes with $S_n$, with all $\dx i,\dy i$ and with all $E_j$.

\emph{Step 1: $D(U_{n,k})=V_{n,k+1}$ for $k<n$.} Let $m=x_1^k\cdots x_r^k\,x_{r+1}^{k-1}\cdots x_n^0$, so that $\Delta_n(k^r)=\sum_w\sgn(w)\,w(m\,\theta_1\cdots\theta_r)$. Then
\[
D\,\Delta_n(k^r)=\sum_{i=1}^r(-1)^{i-1}\sum_{w\in S_n}\sgn(w)\,w\bigl(m\,\theta_1\cdots\widehat{\theta_i}\cdots\theta_r\bigr)=(-1)^{r-1}\,r\,\Delta_n(k^{r-1}).
\]
Here the cyclic permutation of $i,i+1,\dots,r$ of sign $(-1)^{r-i}$ fixes $m$ and moves the index without $\theta$ to $r$. The indices $r,r+1,\dots,n$ without $\theta$ then have the exponents $k,k-1,\dots,0$, as in the definition of $\Delta_n(k^{r-1})$. Since $V_{n,k+1}=V_n(k^{r-1})$, the claim follows.

\emph{Step 2: $V_{n,k}\subseteq U_{n,k}$ for $k\ge1$.} Let $e_r$ be the elementary symmetric polynomial. We claim that
\begin{equation}\label{eq:er}
e_r(\dx1,\dots,\dx n)\,\Delta_n(k^r)=k^r\,\Delta_n\bigl((k-1)^r\bigr).
\end{equation}
The operator commutes with $S_n$. Let $R\subset[n]$ with $|R|=r$ and suppose that $R$ contains an index larger than $r$. Let $s$ be the largest one. If $s=n$, then $\dx n m=0$. If $s<n$, then $x_s$ and $x_{s+1}$ have the same exponent $n-s-1$ in $\prod_{i\in R}\dx i m$, and the antisymmetrization of this monomial times $\theta_1\cdots\theta_r$ is zero. So only $R=\{1,\dots,r\}$ contributes.

\emph{Step 3: $\ker(D|_{U_{n,k}})=V_{n,k}$ for $k\ge1$.} By Theorem~\ref{thm:B} and Step~2, $V_{n,k}$ is contained in the kernel. Conversely $U_{n,k}\subseteq L_{n,k}$ by Lemma~\ref{lem:closed}, and an element of $L_{n,k}$ with $Df=0$ lies in $V_{n,k}$ by Theorem~\ref{thm:B}.

\emph{Part} \ref{C2}. By Step~1 and Step~3, $D(U_{n,k-1})=V_{n,k}=\ker(D|_{U_{n,k}})$ for $1\le k\le n$. For $k=0$ the space $U_{n,0}$ is spanned by $\theta_1\cdots\theta_n$, on which $D$ is injective. For $k=n$ one has $U_{n,n}=V_{n,n}$.

\emph{Part} \ref{C1}. By \ref{C2} and Theorem~\ref{thm:A}, with $V_{n,0}=V_{n,n+1}=0$,
\[
\Frob(U_{n,k};q,t)=\Frob(V_{n,k};q,t)+\Frob(V_{n,k+1};q,t)=\Delta'_{e_{k-1}}e_n+\Delta'_{e_k}e_n=\Delta_{e_k}e_n .
\]
By Proposition~\ref{prop:W}, $\dim U_{n,k}=\dim W_{n,k+1}$, and this is the Euler characteristic $\chi(n)$ of $B^{\otimes n}(-1)$ on $Z_{k+1}$. The scheme $Z_{k+1}$ is projective, irreducible and of dimension $k$, and $B$ has rank $k+1$. So the product with $\nu=[B]-(k+1)$ lowers the dimension of the support in the Grothendieck group of coherent sheaves, and $\nu^{k+1}=0$. Hence
\[
\chi(n)=\sum_{j=0}^k\binom nj(k+1)^{n-j}\,\chi_j,\qquad\chi_j=\chi\bigl(Z_{k+1},\nu^j(-1)\bigr).
\]
By Theorem~\ref{thm:ses}, $\chi(n)=0$ for $n<k$ and $\chi(k)=\dim\Vp_{k,k}=\dim\nabla e_k=(k+1)^{k-1}$ \cite{Hai02}. So $\chi_j=0$ for $j<k$ and $\chi_k=(k+1)^{k-1}$, which gives $\chi(n)=\binom nk(k+1)^{n-1}$.

\emph{Part} \ref{C3}. The elements of $U_{n,k}$ satisfy the conditions, because $U_{n,k}\subseteq L_{n,k}$ and $D(U_{n,k})=V_{n,k+1}\subseteq L_{n,k+1}$. Conversely let $f$ satisfy the conditions and let $1\le k<n$. Then $D(Df)=0$, so $Df\in V_{n,k+1}$ by Theorem~\ref{thm:B}, and by Step~1 there is $f'\in U_{n,k}$ with $Df=Df'$. The element $f-f'$ of $L_{n,k}$ is annihilated by $D$ and lies in $V_{n,k}\subseteq U_{n,k}$. For $k=n$ the statement is Theorem~\ref{thm:B}. For $k=0$ write $f=f_\varnothing\,\theta_1\cdots\theta_n$. The conditions for $|U|=1$ say that $f_\varnothing$ does not depend on $x_i,y_i$ for any $i$.
\end{proof}

\begin{remark}\label{rem:W}
On $Z_{k+1}$ the subbundle $(x,y)B\subset B$ has rank $k$ and determinant $\OO(1)$, and defines sections $D'_T$ of $B^{\otimes n}(-1)$ for $|T|=k$, which are the determinants $\det(z_i^{\,j})_{i\in T,\,1\le j\le k}$ on the chart. The computation in the proof of Proposition~\ref{prop:dual} for $a=k$ and $z_i^{k+1}=0$ identifies $\sgn\otimes U_{n,k}^\vee$ with the submodule of $W_{n,k+1}$ generated by the $D'_T$. By Theorem~\ref{thm:C} and Proposition~\ref{prop:W} the dimensions agree. Expanding $D_U$ along its unit column gives the alternating sum of the $D'_{U\setminus i}$, precisely the transpose of $D$ in the complementary orders, up to a common sign. Thus \eqref{eq:ses}, twisted by sign, is the dual of $0\to V_{n,k-1}\to U_{n,k-1}\to V_{n,k}\to0$.
\end{remark}

\section{More sets of variables}\label{sec:more}

\subsection{Several commuting sets}
The equations in Theorem~\ref{thm:B} are symmetric in $X$ and $Y$. So $V_{n,k}$ is invariant under the exchange of $X$ and $Y$, and it is also closed under the operators $\sum_ix_i\dy i^{\,j}$. For $m\ge1$ let $V_{n,k}^{(m)}$ be the smallest space of polynomials in $m$ sets of commuting variables $X^{(1)},\dots,X^{(m)}$ and in $\Theta$ that contains the superspace Vandermonde $\Delta_n((k-1)^{n-k})$ in the variables $X^{(1)}$ and $\Theta$ and is closed under all derivatives in the commuting variables and all operators
\[
\sum_{i=1}^nx_i^{(a)}\Bigl(\frac{\partial}{\partial x_i^{(b)}}\Bigr)^{j}\qquad(a\ne b,\ j\ge1).
\]
Then $V_{n,k}^{(2)}=V_{n,k}$. The group $\GL_m\times S_n$ acts on $V_{n,k}^{(m)}$. For $k=n$ this is the module generated by the Vandermonde determinant. Its character for all $m$ is encoded in a sum $\sum_{\lambda,\mu}c_{\lambda\mu}\,s_\lambda\otimes s_\mu$ that does not depend on $m$ \cite{Be20}, and for $m=3$ Haiman conjectured that its dimension is $2^n(n+1)^{n-2}$ \cite{Hai94}. Let $e_r^\perp$ be the adjoint of the multiplication by $e_r$.

\begin{question}\label{q:many}
Is the character of $V_{n,k}^{(m)}$ equal to $\sum_{\lambda,\mu}c_{\lambda\mu}\,(e_{n-k}^\perp s_\lambda)\otimes s_\mu$ for all $m$, $n$ and $k$?
\end{question}

Theorem~\ref{thm:skewregion} gives an all-label range for growing $k$. Theorem~\ref{thm:many} proves the full identity for $k\le3$ and every $m$. For $m=2$ the proof below gives Bergeron's Delta-by-Skewing conjecture \cite[Conjecture~1]{Be20} and the equality for all $k$. Setting the second alphabet to zero gives $m=1$ by normal ordering. For $m=3$ and $n\le4$ we computed the dimensions of $V_{n,k}^{(3)}$ for $k=1,\dots,n$. They are
\[
n=2:\ 1,\,4,\qquad n=3:\ 1,\,17,\,32,\qquad n=4:\ 1,\,55,\,329,\,400,
\]
and they agree with the formula in the question.

\subsection{The superspace coinvariants}
Zabrocki \cite{Zab19} considered the quotient $R_n$ of $\Omega_n$ by the ideal generated by the $S_n$-invariants without constant term and conjectured that the component of degree $n-k$ in $\Theta$ also has the Frobenius series $\Delta'_{e_{k-1}}e_n$. Gonz\'alez, Lentfer and Mularczyk proved the sign component \cite[Corollary~4.26]{GLM}. The dual of the whole component in exterior degree $n-k$ is the space of all $f$ of degree $n-k$ in $\Theta$ with
\[
Df=0,\qquad\sum_i\dx i^{\,a}\dy i^{\,b}\,\frac{\partial f}{\partial\theta_i}=0,\qquad\sum_i\dx i^{\,a}\dy i^{\,b}\,f=0\qquad\text{for }(a,b)\ne(0,0).
\]
In Theorem~\ref{thm:B} the last sum is restricted to the indices $i\in T$, which amounts to the factor $1-\theta_i\,\partial/\partial\theta_i$. The commutator of $D$ with $\sum_i\dx i^{\,a}\dy i^{\,b}\bigl(1-\theta_i\,\partial/\partial\theta_i\bigr)$ is $-\sum_i\dx i^{\,a}\dy i^{\,b}\,\partial/\partial\theta_i$, so the elements of $V_{n,k}$ satisfy the second equation as well. Both spaces therefore belong to the family of solution spaces of
\begin{equation}\label{eq:family}
Df=0,\qquad\sum_i\dx i^{\,a}\dy i^{\,b}\,\frac{\partial f}{\partial\theta_i}=0,\qquad\sum_i\dx i^{\,a}\dy i^{\,b}\Bigl(1-s\,\theta_i\frac{\partial}{\partial\theta_i}\Bigr)f=0,
\end{equation}
with $s=0$ for the superspace coinvariants and $s=1$ for $V_{n,k}$. For $n\le4$ and all $k$ the solution spaces for $s=-1,0,\frac12,1$ have the same bigraded dimensions.

\subsection{Varying the coefficients of the equations}\label{ss:deform}

Let $V_{n,k}(s)$ denote the solution space of \eqref{eq:family} of exterior degree $n-k$. A parameter can change the dimension drastically. For example, when $k=1<n$ the space is infinite dimensional at $s=n/(n-1)$.

\begin{theorem}\label{thm:deform}
Fix $1\le k\le n$. At every parameter where the space is finite one has
\[
   \Frob V_{n,k}(s)=\Delta'_{e_{k-1}}e_n .
\]
The spaces form a bigraded vector bundle there. At $s=0$ this proves Zabrocki's conjecture \cite{Zab19}. In each bidegree and each irreducible type this character gives a lower bound at every $s$. The space is infinite dimensional precisely for
\begin{equation}\label{eq:res}
 s=1+d/c,\qquad 1\le d\le k,\quad 1\le c\le n-k,\qquad
        d<k\ \text{or}\ c=n-k .
\end{equation}
\end{theorem}

\begin{proof}
Write $A=[n]$ and put $P_T(g)=\sum_{i\in T}g(x_i,y_i)$. Let $M_k(s)$ be the graded dual of $V_{n,k}(s)$ with a sign twist, using the same ordering signs as in Proposition~\ref{prop:dual}. This is the $S_A$-module on symbols $D_T$, $|T|=k$, subject to
\begin{align}
 &\sum_{j=0}^k(-1)^j g(x_{i_j},y_{i_j})D_{U\setminus i_j}=0
        &&(U=\{i_0<\cdots<i_k\},\ g\in\C[x,y]),\label{eq:weighted1}\\
 &\bigl(sP_T(g)+(1-s)P_A(g)\bigr)D_T=0
        &&(g(0)=0).\label{eq:weighted2}
\end{align}
Indeed the adjoint of each derivative acts by multiplication, and the factor $1-s\theta_i\partial_{\theta_i}$ acts by $1$ on $T$ and $1-s$ off $T$. Set $M_0(s)=0$ since $n>0$.

\emph{Support.} At a tuple of points group the indices into blocks of equal value. For each block $B_0$ let $v_{B_0}$ be the sum of its coordinate vectors. The dual of the fibre of the presented module consists of $k$-vectors $\xi$ with coefficients indexed by $T$. By interpolation, \eqref{eq:weighted1} is equivalent to $v_{B_0}\wedge\xi=0$ for every block. Thus each nonzero multidegree of $\xi$ uses at least one index per block, since $\xi$ is divisible in the exterior algebra by the wedge of all the $v_{B_0}$.

In a block of size $b$ at a nonzero point, a nonzero component using $d$ indices satisfies $sd+(1-s)b=0$ by \eqref{eq:weighted2}. Hence $c=b-d>0$, $s=1+d/c$, and $c\le n-k$. If $d=k$ the block is all of $A$. Conversely, for the parameters in \eqref{eq:res}, place $d+c$ indices at one nonzero point and all other indices at zero. In each nonempty block wedge its sum vector with enough coordinate vectors to give degrees $d$ and $k-d$, respectively. Their product is nonzero and satisfies both relations. The support contains a nonzero point precisely in \eqref{eq:res}. Since the module is finitely generated and graded, this proves the dimension assertion.

\emph{The character.} We prove both character identities at once. In exterior degree $b=n-k$ write $U_{n,k}(s)$ for the space given by the two positive-order equations alone, allowing $0\le k\le n$ here. The same fibre argument omits the requirement of a selected index at zero. Thus the infinite parameters for $U_{n,k}(s)$ are
\[
               s=1+d/c,\qquad 1\le d\le k,\quad 1\le c\le b .
\]
We claim that at every other parameter $\Frob U_{n,k}(s)=\Delta_{e_k}e_n$. At $s=1$ both assertions are Theorems~\ref{thm:A}--\ref{thm:C}, since the commutator with $D$ gives the positive odd equation. In what follows take $s\ne1$ and assume finiteness of the space under consideration. Then $L=n-sb$ is nonzero.

Work on $X_n\times_{H_n}F_n$ with mark $p$. For the primed character take $E=\ker(\ev_p:B\to\OO)$, and for the unprimed character take $E=B$. In the first case $E$ is an ideal isomorphic as a bundle to $B/\OO$. For $g\in B$ let $d_b(g)$ act on $\bw^b E^*$ by applying the transpose of multiplication by $g$ in one factor and summing over factors. On this bundle use the Koszul complex of $x(p),y(p)$ and the commuting endomorphisms
\begin{equation}\label{eq:momentmat}
           g\longmapsto \Tr(g)-s\,d_b(g)-L g(p),\qquad g\in B/\OO .
\end{equation}
The map kills constants since $d_b(1)=b$. In a local frame the differential is the alternating sum of the indicated maps, so the complex has length $n+1$.

We check exactness in positive homological degrees. At a closed point with $p=0$ decompose the tautological algebra into its local factors. On a factor of length $h$ away from zero, suppose that $c$ of the exterior factors are taken there. Applying \eqref{eq:momentmat} to its idempotent gives the scalar $h-sc$ on this summand. If this scalar vanishes, then $c>0$ and $d=h-c>0$ since $s\ne1$. We have $d\le k$, and $d<k$ in the primed case since the mark removes one dimension at zero. These are excluded parameters. Otherwise the Koszul complex on the summand is contractible. Thus off the punctual locus the fibre complex is exact, hence locally split exact. The ambient scheme is Cohen--Macaulay of dimension $2n$ by finite flatness, and the punctual locus has dimension $n-1$. A complex of locally free sheaves of length $n+1$ with homology supported in codimension at least $n+1$ has no positive homology here. Indeed local cohomology with this support leaves the complex unchanged, while its spectral sequence on the terms starts in total cohomological degree $(n+1)-(n+1)=0$.

After finite pushforward to $H_n$ the terms have no higher cohomology. In fact $\bw^b E^*$ is pulled back as a bundle and tensoring by $P$ turns it, up to sign, into $P^*$ times the complementary exterior power of $\Bp$ or $B$. The other factors are $B$ and exterior powers of $B/\OO$, with the coordinate shifts. Apply Theorem~\ref{thm:D}. Consequently the cokernel on sections has the Euler character of the complex, independent of $s$. At zero the complex is \eqref{eq:koszul} tensored by the corresponding bundle. By Proposition~\ref{prop:zero}(a) the character is $\Delta'_{e_{k-1}}e_n$ or $\Delta_{e_k}e_n$.

\emph{Identifying the cokernel.} Use the ordinary graded dual without a sign twist. Write $z_i=(Q_i,\theta_i)$, $z(p)=(p,\theta(p))$ and
\[
                   W_i=1-s\theta_i\partial_{\theta_i}.
\]
Its presentation in degree $b$ is the polynomial exterior space modulo the span of
\begin{equation}\label{eq:rowrelations}
                  \sum_i W_i\bigl(h(z_i)a\bigr)
\end{equation}
for monomials $h$ of positive degree and polynomial forms $a$ of complementary exterior degree. For the unprimed space omit $h=\theta$. Indeed for odd $h$ the operator acts by $1-s$, which is invertible. In even degree this is the adjoint moment equation.

Send forms to sections by evaluation and restriction to $E$. Lemma~\ref{lem:oddmarks} applies since restriction of forms splits along the unit in the primed case. In the degree-zero term $p=0$ is imposed by the first two equations. The first differential from the remaining equations has values
\begin{equation}\label{eq:slotdiff}
       \sum_j W_j\bigl(h(z_j)u(z(p))a\bigr)
                 -L h(z(p))u(z(p))a ,
\end{equation}
where $u,h$ and $a$ are as in Lemma~\ref{lem:oddmarks}, with the indicated factor order. Indeed lift the $B/\OO$ input to $B$ by the trace splitting, and apply the lemma with a second mark for that input. On distinct points $d_b$ acts diagonally by summing over the occupied indices, giving the formula. It extends as an identity of sections. With $u=1$ this proves the relations \eqref{eq:rowrelations}, since $\theta(p)$ restricts to zero in the primed case. It also eliminates the remaining $\theta(p)$ in the unprimed case by taking $h=\theta$ and dividing by $L$. Thus the map onto the cokernel is surjective.

An inverse on the degree-zero term is
\[
                  v(p)\longmapsto L^{-1}\sum_i W_i v(Q_i)
                      \pmod{\eqref{eq:rowrelations}} .
\]
Here $v$ is lifted to the exterior power of $B^*$. On the ordered cover the evaluations of a lift at $Q_i$ are intrinsic and are polynomial by Lemma~\ref{lem:oddmarks}. A change of lift in the primed case has a factor $\theta(p)$, hence maps to zero by the odd relations. The coordinate differentials vanish by the same formula with a positive even factor. For \eqref{eq:slotdiff}, take the lifts displayed there. When $u=1$ the two terms cancel since $\sum_i W_i=L$ in degree $b$. In general commuting $W_j$ past $u(z_i)$ introduces only the correction $-s\delta_{ij}u(z_i)$ if $u$ is odd. Thus for positive $u$ in the allowed list the double sum is a relation with outer factor $u$, plus a multiple of the relation with factor $uh$ coming from the diagonal. The last term of \eqref{eq:slotdiff} is also such a relation. In the unprimed case with $u=\theta$ interchange the two sums first, moving $W_i$ past $h(z_j)$ instead. This gives the relation with outer factor $h$ if $h$ has positive even-variable degree, and the diagonal terms again vanish. If both factors are $\theta$, the double sum cancels by antisymmetry and the diagonal is zero. A constant $h$ gives zero in \eqref{eq:slotdiff} identically. This proves the inverse, since the average fixes forms independent of $p$.

The equations in each bidegree are polynomial in $s$. Upper semicontinuity of the kernel multiplicities gives the lower bounds at the exceptional parameters. On the finite locus the ranks are constant in each bidegree, with only finitely many nonzero bidegrees, proving local freeness.
\end{proof}

\begin{corollary}\label{cor:allcomplex}
For $0\le k\le n$, $U_{n,k}(s)$ is infinite dimensional precisely at $s=1+d/c$ with $1\le d\le k$ and $1\le c\le n-k$. Elsewhere its character is $\Delta_{e_k}e_n$. For every $s$ at which all these spaces are finite they form an exact complex under $D$, with kernels $V_{n,k}(s)$ and $V_{n,0}(s)=0$.
\end{corollary}
\begin{proof}
The commutator of $D$ with the even equation is $-s$ times the corresponding odd equation. Thus $D$ maps each term to the next, with the stated kernel. Since $e_k[B_\mu]=e_k[B_\mu-1]+e_{k-1}[B_\mu-1]$, the two character formulas give the image the character of the next kernel. The equality follows from $D^2=0$.
\end{proof}

\begin{corollary}\label{cor:bothweights}
Replace the even equation in \eqref{eq:family} by
\[
             \sum_i g(\partial_i)(a_i-t_0\theta_i\partial_{\theta_i})f=0
                  \qquad(g(0)=0).
\]
Here $t_0$ is a scalar, $b=n-k$, and either choice concerning the constant contraction is allowed. Suppose $\sum_i a_i\ne t_0 b$ and
\[
               \sum_{i\in I}a_i\ne t_0|I|
                     \qquad(1\le |I|\le b).
\]
Then every finite fibre has the corresponding Delta character on the stabilizer of $a$. It is infinite precisely when
\[
       \sum_{i\in I}a_i=t_0 c,\qquad
               c+d=|I|,\quad 0\le c\le b,\quad 1\le d\le k,
\]
where in the primed case $d=k$ is allowed only for $I=[n]$.
\end{corollary}
\begin{proof}
The block interpolation proof works verbatim with the displayed block sum. For the finite case replace $\Tr(g)$ in \eqref{eq:momentmat} by $\sum_i a_i g(Q_i)$, and put $W_i=a_i-t_0\theta_i\partial_{\theta_i}$, $L=\sum_i a_i-t_0b$. In a block of length $h=c+d$ away from the origin the idempotent acts by $\sum_{i\in I}a_i-t_0c$. The extra hypothesis handles $d=0$. The resolution and the inverse on sections are unchanged, since the commutator correction is now $-t_0\delta_{ij}$ on an odd factor at $i$. In \eqref{eq:rowrelations} the odd equation has coefficients $a_i-t_0$. For $b>0$ all are nonzero, so rescaling each $\theta_i$ by $a_i-t_0$ identifies the presentations and respects the stabilizer. For $b=0$ there is no odd relation. The character follows from the same Euler characteristic.
\end{proof}

\subsection{Generators throughout the deformation}\label{ss:cyclic}

The character calculation also gives a way of constructing the forms. The point is that a nonzero coefficient of the exterior action allows us to replace every symmetric polynomial in the exterior slots by a polynomial in the ordered roots.

\begin{theorem}\label{thm:cyclic}
For every nonzero $s$ at which the indicated space is finite, $V_{n,k}(s)$ and $U_{n,k}(s)$ are each generated under commuting derivatives and the $E_j$ by one form in $X,\Theta$. With $b=n-k$ its commuting degree is respectively
\[
             \binom n2-\binom{b+1}2,\qquad
             \binom n2-\binom b2 .
\]
The assertion holds also for the finite fibres of Corollary~\ref{cor:bothweights} under its hypotheses with $t_0\ne0$.

At $s=0$ put $\partial^{\Theta}_j=\sum_i\theta_i\partial_{x_i}^j$. A generating set is
\[
        \partial^\Theta_{j_1}\cdots\partial^\Theta_{j_b}\Delta_n(X),
               \qquad \epsilon\le j_1<\cdots< j_b<n ,
\]
where $\epsilon=1$ for the primed family and $0$ for the unprimed family. With commuting derivatives and only the $E_j$ of \eqref{eq:pol}, the minimum number of generators in $X,\Theta$ at zero is $\binom{n-\epsilon}b$.
\end{theorem}

\begin{proof}
For $s=1$ use Theorems~\ref{thm:A}--\ref{thm:C}. Otherwise take $a_i=1$, $t_0=s$ or the weights of Corollary~\ref{cor:bothweights}. We use the sheaf cokernel of \eqref{eq:momentmat}. It is Cohen--Macaulay by the locally free resolution of length $n+1$ and the dimension of its support, by the depth lemma. The reduced support is the punctual Hilbert scheme, which is irreducible. Thus restriction to the open chart with basis $1,x,\ldots,x^{n-1}$ is injective on sections.

On this chart let $z_i=x(Q_i)$ and $C(X_0)=\prod_i(X_0-z_i)$. The ordered chart has coordinates $z_i$ and the coefficients of $y=c(x)$ of degree less than $n$. Indeed adjoining the ordered roots gives a polynomial ring, finite and birational over the reduced ordered chart. The latter is normal by Haiman's theorem. Imposing $p=0$ gives $C(0)=c(0)=0$. Set
\[
 R=\C[z_1,\ldots,z_n]/(C(0)),\quad B_R=R[x]/(C(x)),\quad
 E_R=x^\epsilon B_R,\quad M=\bw^b E_R^* .
\]
Here the dual is over $R$. The remaining equations, using $x,\ldots,x^{n-1}$ modulo constants, give the graded module
\begin{equation}\label{eq:chartC}
 H=M\bigg/\sum_{j=1}^{n-1}\left(\sum_i a_i z_i^j-t_0d_b(x^j)\right)M .
\end{equation}
The coefficients $c_1,\ldots,c_{n-1}$ are free. The module $H$ has finite length by the support calculation. Its displayed Koszul complex resolves it over $R$ by the same codimension argument, now in dimension $n-1$.

Two properties of $H$ explain the generator. First, its vector space dual is isomorphic to $H$ as an $R$-module up to a grading shift. Indeed $E_R$ is the regular module for the monic polynomial $C(x)/x^\epsilon$, shifted by $\epsilon$. Taking the coefficient of the last basis element in a product gives a perfect pairing, with multiplication self-adjoint. Its exterior pairing makes all $d_b(x^j)$ self-adjoint. Dualizing the resolution into $R$ therefore gives $\operatorname{Ext}^{n-1}_R(H,R)\cong H$ up to shift. This Ext group is the vector space dual up to shift by graded local duality, since $R$ is a hypersurface.

Second, for $t_0\ne0$ the module $H$ is cyclic over $R$. With the pairing just used, represent $M$ by alternating tensors in $b$ variables, each satisfying $C(x)/x^\epsilon=0$. Every alternating tensor lifts by alternation to a polynomial divisible by the Vandermonde. Its symmetric cofactor is a polynomial in the power sums, which act as $d_b(x^j)$. Powers $j\ge n$ reduce by the monic equation. By \eqref{eq:chartC} all these operators on $H$ act by scalars in $R$. This proves cyclicity, also for $b=0$.

Write $u$ for the grading variable. The resolution gives
\[
     \operatorname{Hilb}(H;u)
       = \prod_{j=1}^n(1+u+\cdots+u^{j-1})\,
                 e_b(u^{-\epsilon},u^{-1-\epsilon},\ldots,u^{1-n}).
\]
Hence the highest degree $D$ is as stated and has dimension one. By duality and cyclicity any nonzero functional $\ell$ on that degree extended by zero generates the dual. For $|S|=b$ let $v_S$ be the class of the wedge in increasing order of the evaluations at $z_i$ for $i\in S$, restricted to $E_R$. In the independent case multiply this class by $\prod_{i\in S}(a_i-t_0)$ as in Corollary~\ref{cor:bothweights}. A generating form is
\begin{equation}\label{eq:newseed}
                 \sum_{|S|=b}\theta_S\,
                   \ell\left(v_S\frac{(\sum_i x_i z_i)^D}{D!}\right).
\end{equation}
Indeed a polynomial tuple $(h_S)$ annihilates its derivatives and polarizations precisely when
$\sum_S h_S(z,c(z))v_S=0$ in $H[c_1,\ldots,c_{n-1}]$. This follows by the exponential substitution of \eqref{eq:relchart}, since the functionals $\ell(g(z)\,\cdot)$ separate $H$. Higher powers in the substitution reduce modulo $C$ with zero constant term. By chart injectivity and the cokernel presentation these are precisely the relations on the dual of the asserted space.

For $s=0$, \eqref{eq:chartC} is free on the dual exterior basis over the ordinary coinvariant ring in the $z_i$. Indeed the positive power sums through $n-1$ and $C(0)$ give all the elementary equations. Pair each component with the ordinary Vandermonde. The coefficient of the basis vector indexed by $j_1,\ldots,j_b$ in $v_S$ is $\det(z_i^{j_h})_{i\in S,\,h\le b}$. The same substitution now gives the displayed forms.

To prove minimality, set $Y=0$. Commuting the $Y$-derivatives to the right past the $E_j$ leaves only $X$-derivatives of the generators after specialization. In the resulting space take the quotient by the sum of the images of the $X$-derivatives. Every generating set must span this quotient. The displayed alternating forms are independent there. Indeed projecting a relation onto sign replaces each positive-order differential coefficient by its symmetric average, which kills $\Delta_n$ and commutes with the exterior derivatives. It remains to check ordinary linear independence.

For $\epsilon=1$ these are the alternating harmonics of Swanson and Wallach \cite[Theorem~5.7]{SW}. For both lists one can read independence from a single coefficient $\theta_1\cdots\theta_b$. By the ordinary Vandermonde pairing it suffices to check the independence of the minors $\det(z_i^{j_h})_{i,h\le b}$ in the coinvariant ring. The subspace alternating on the first $b$ labels and invariant on the others has dimension $\binom nb$ by regularity. It is spanned by the list for $\epsilon=0$. Indeed one can eliminate symmetric polynomials in the last $n-b$ variables in favour of symmetric polynomials in the first $b$ by the elementary equations. Now alternate the remaining monomials and use $z_i^n=0$. This list has the required size and contains the primed list.

\end{proof}

\subsection{Independent weights and the unprimed operators}\label{ss:independent}

There is a second interpolation for which the character and a single generator can be found throughout an explicit open set. Keep the two positive-order equations in \eqref{eq:family}, leaving out the constant contraction \(D\). For \(0\le r\le n\), let \(U_r(\lambda)\) consist of forms of exterior degree \(n-r\) satisfying, for every \(g\in\C[x,y]\) with \(g(0)=0\),
\begin{equation}\label{eq:twoeq}
 \sum_i g(\partial_i)\partial_{\theta_i} f=0,\qquad
 \left(\sum_{i\in T}g(\partial_i)-\sum_{i=1}^n\lambda_i g(\partial_i)\right) f_T=0
 \quad(|T|=r).
\end{equation}
Here \(\partial_i=(\partial_{x_i},\partial_{y_i})\). Common \(\lambda_i=1-1/s\) give the two equations for \(s\ne0\). Write \(G_\lambda\) for the group preserving the weights.

\begin{theorem}\label{thm:unprimedfamily}
Let \(k=r+1\). Suppose
\begin{equation}\label{eq:safe}
 \sum_{i\in B_0}\lambda_i\notin\{1,\ldots,r\}
               \qquad(\varnothing\ne B_0\subseteq[n]).
\end{equation}
The spaces \(U_r(\lambda)\) form a bigraded vector bundle of rank
\(\binom nr(r+1)^{n-1}\). Each fibre has \(G_\lambda\)-character the restriction of \(\Delta_{e_r}e_n\), and each is generated under derivatives and the \(E_j\) by a single form of commuting degree \(nr-\binom{r+1}2\). At \(\lambda=0\) the fibre is \(U_{n,r}\).

For common weights and $s\ne0$ this gives a second construction of the generator, in particular for $0<s\le1$, and more generally outside
\[
              \left\{\frac{b}{b-d}:1\le b\le n,\quad
                    1\le d\le r,\quad b\ne d\right\}.
\]
Theorem~\ref{thm:cyclic} covers all remaining finite parameters.
\end{theorem}

The two interpolations differ already for \(r=1\). In \eqref{eq:twoeq} we impose a circuit with a polynomial that vanishes at the origin. The missing constant circuit gives the quotient dual to the primed solution space. We shall keep track of the two by adjoining a marked point at zero.

\begin{lemma}\label{lem:tracepresentation}
On \(H_k\), write \(A\) for a set of marked factors with coordinates \(p_i\), and \(S_A=\C[p_i:i\in A]\). Then \(\Gamma(H_k,B^{\otimes A}(-1))\) is presented over \(S_A\) by alternating determinants of \(k\) rows chosen from
\[
          v_i=\ev_{p_i},\qquad u_h=\Tr(h\,\cdot)\quad(h\in\C[x,y]).
\]
Use linearity in \(h\). The relations are the expansions against any column \(g\in\C[x,y]\) on \(k+1\) rows \(w_j\), as follows.
\begin{equation}\label{eq:mixedcircuits}
 \sum_j(-1)^j w_j(g)[w_0,\ldots,\widehat w_j,\ldots,w_k]=0.
\end{equation}
When \(w_j=u_h\), its scalar \(\Tr(hg)\) acts on a determinant by summing over its rows, replacing \(u_f\) by \(u_{fhg}\) or multiplying a row \(v_i\) by \((hg)(p_i)\).
\end{lemma}

\begin{proof}
Each circuit expands a determinant with a dependent column. The trace rule is the infinitesimal determinant identity for multiplication by \(hg\). Filter the presentation by at least \(d\) rows of type \(v\). In its degree \(d\) the relations with \(d+1\) marked rows and \(k-d\) trace rows give all ordinary circuits on the marked rows with coefficients \(g(p_i)\). Indeed removal of a trace row retains \(d+1\) marked rows. Thus this graded piece is a quotient of the tensor product of the module on oriented \(d\)-sets with those circuits and \(\bw^{k-d}\C[x,y]\).

To see why this bound is attained, take the sign component on the ordered \(k\) points of the filtration by image size in Lemma~\ref{lem:allmarks}. Its degree \(d\) is
\[
       \Np([d],A)^{\sgn_d}\otimes
               \big(\C[Q_{d+1},\ldots,Q_k]\big)^{\sgn_{k-d}}.
\]
The second factor is \(\bw^{k-d}\C[x,y]\) by alternation. In the first factor the presentation of the same lemma has, on an oriented generator \(D_T\), the graph ideal for bijections from \(T\) to the \(d\) ordered points. After the sign projection the coefficients on this generator are invariant in the ordered points, because the generator itself is alternating. Restricting an invariant polynomial to the graphs simply replaces their unordered list by \((p_i:i\in T)\). This gives a free copy of \(S_A\) on each generator before the alternating relations. The latter become precisely the circuits with coefficients \(g(p_i)\). Indeed symmetric multipliers are polynomials in power sums. On \(T=U\setminus i\) a power sum is \(P_U(g)-g(p_i)\), so expanding their products gives circuits, and subtracting one such multiple from the constant circuit times \(P_U(g)\) gives each individual circuit. At \(d=0\) the constant circuit kills the generator for nonempty \(A\), as required.

On assignments with fewer than \(d\) distinct labels the mixed determinant vanishes. On assignments with image \([d]\) it is the signed minor on \(T\) times the determinant of the trace polynomials on the complementary labels, by expansion along the marked rows. Thus the composite from the tensor product bounding the graded piece to the geometric graded piece is the isomorphism just described. This proves the presentation in every degree of the filtration.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unprimedfamily}]
Take \(A=[n]\), add the mark \(*\), and on the product of the \(n+1\) universal families over \(H_k\) impose
\begin{equation}\label{eq:weightedstar}
 p_*=0,\qquad
 \Tr=\sum_{i\in A}\lambda_i v_i+
                 \left(k-\sum_{i\in A}\lambda_i\right)v_* .
\end{equation}
Denote the scheme by \(Y\). A nonzero support point of multiplicity \(d\) has \(1\le d\le k-1=r\) since the star is at zero. It would have total mark weight \(d\), by interpolation. Condition \eqref{eq:safe} rules this out. Thus the underlying space is the punctual fibre. The two coordinates and the \(k-1\) equations on \(B/\OO\) form a regular sequence because the ambient scheme is finite flat over the smooth \(2k\)-dimensional Hilbert scheme and the punctual fibre has dimension \(k-1\). The Koszul resolution tensored by \(\OO(-1)\) has acyclic terms by Theorem~\ref{thm:D}, taking the sign summand. Hence its sections give a presentation and the character of \(\Gamma(Y,\OO(-1))\) is the Euler characteristic, independent of the weights on \(G_\lambda\). At zero weights we obtain \(W_{n,k}\), since the equations on the star divide its tautological algebra by \(x,y,\ker\Tr\) as in Haiman's resolution of the zero fibre.

We identify the cokernel of the first differential. Besides setting the star coordinates to zero, the last relation of \eqref{eq:weightedstar} replaces
\[
 u_h\longmapsto
     \sum_{i\in A}\lambda_i h(p_i)v_i+
                  \left(k-\sum_i\lambda_i\right)h(0)v_*
\]
and replaces a trace scalar by the corresponding weighted sum. These are all the relations from that differential. In fact, lift the \(B/\OO\) input to \(B\) using the trace splitting. Apply Lemma~\ref{lem:tracepresentation} with one more mark. If this mark occurs as a row, a polynomial multiplier \(h\) at the mark gives precisely the row replacement. If it occurs only in a multiplier, the result is scalar replacement. The equations on constants vanish. All multipliers split into sums of products of single-mark polynomials.

Use \(P_T(g)=\sum_{i\in T}g(p_i)\), with \(p_*=0\). After these substitutions we obtain the presentation on ordinary \(k\)-sets in \(A\cup\{*\}\) with the usual circuits and the relations
\begin{equation}\label{eq:wtdet}
       \left(P_T(g)-\sum_{i\in A}\lambda_i g(p_i)\right)D_T=0
       \qquad(g(0)=0).
\end{equation}
For the reverse inclusion of relations, expand every replaced trace row into marks. The trace rule then holds term by term by \eqref{eq:wtdet}, including polynomials with constant term by the sum of the weights. Consequently \eqref{eq:mixedcircuits} becomes a combination of ordinary circuits. This verifies that eliminating the trace rows introduces no further relations.

It remains to eliminate the determinants avoiding \(*\). With the star last, a constant circuit writes each of them as the signed boundary of its \(k\)-set, appending \(*\) to each surviving face. The remaining generators are \(D_{T\cup *}\), \(|T|=r\). The circuits through \(*\) with \(g(0)=0\) are precisely the positive-order circuits on these generators. Those avoiding \(*\) follow by anticommutation of contraction by \(g\) and contraction by the constant \(1\). For \eqref{eq:wtdet} on a set avoiding \(*\), apply the relation on its faces. What remains is the positive-order circuit, since \(P_T(g)-P_{T\setminus i}(g)=g(p_i)\). Thus the remaining presentation is precisely the sign-twisted graded dual of \eqref{eq:twoeq}. Proposition~\ref{prop:W} gives the character. Constant ranks in each degree give the vector bundle. At \(\lambda=0\) the generators \(D_{T\cup *}\) are the determinants of the augmentation ideal on \(Z_k\), giving \(U_{n,r}\) by Remark~\ref{rem:W}.

\emph{The generator.} Use the chart with \(1,x,\ldots,x^{k-1}\) a basis. Write \(z_i=x(p_i)\), \(L_j=\sum_i\lambda_i z_i^j\), and let
\[
 C(t)=t^k+\sum_{j=1}^{k-1}(-1)^j e_j[L]\,t^{k-j},
 \qquad R_\lambda=\C[z_1,\ldots,z_n]/(C(z_i):1\le i\le n),
\]
where \(p_j[L]=L_j\) specifies the elementary functions by Newton's identities. The chart equations are \(C(x)=0\), \(y=\sum_{j=1}^{k-1}a_j x^j\). Indeed the star forces both constant terms to vanish and the trace equations on the powers of \(x\) fix the other coefficients of \(C\). The \(a_j\) are free. Hence the chart ring is \(R_\lambda[a_1,\ldots,a_{k-1}]\). The only closed solution for the \(z_i\) is the origin. The \(n\) degree-\(k\) equations form a complete intersection with socle degree \(nr\). Restriction to the chart is injective on sections since \(Y\) is Cohen--Macaulay with irreducible support and the chart is dense.

Choose a socle functional \(\ell\) extended by zero in lower degrees. In the signs of Proposition~\ref{prop:dual}, the generating form has coefficient at \(T\) given by
\[
 (-1)^{\sum_{i\in T}i}\,
 \ell\left(
  \det(z_i^j)_{i\in T,\,1\le j\le r}
    \frac{(\sum_i x_i z_i)^{D}}{D!}\right),
 \qquad D=nr-\binom{r+1}2 .
\]
The socle pairing is perfect. The exponential substitution in the proof of Proposition~\ref{prop:dual} therefore identifies all the relations on its derivatives and polarizations with vanishing on this chart. For orders \(j\ge k\), reduce \(x^j\) modulo \(C(x)\). Its remainder has zero constant term, so these substitutions follow by specializing the free coefficients \(a_j\) in \(R_\lambda\). At least one determinant survives since the section module has positive dimension. This proves generation.

Finally at \(s=0\) the positive-order invariant equations leave the free exterior factor corresponding to the sum of the odd variables. Indeed, splitting off that line changes the positive-order odd power sums only by multiples of even power sums. Thus the character in exterior degree \(n-r\) is the sum of the two adjacent primed characters by Theorem~\ref{thm:deform}, which equals \(\Delta_{e_r}e_n\). This proves the statement at the remaining endpoint.
\end{proof}

The precise obstruction to finite dimension allows a sharper test than \eqref{eq:safe}.

\begin{proposition}\label{prop:finiteU}
The space in \eqref{eq:twoeq} is infinite dimensional if and only if some nonempty \(B_0\subseteq[n]\) has integer weight sum \(d\) with
\[
        \max(1,r-n+|B_0|)\le d\le \min(r,|B_0|).
\]
For a common parameter \(s\), this gives precisely \(s=1+d/c\), \(1\le d\le r\), \(1\le c\le n-r\).
\end{proposition}
\begin{proof}
In the fibre calculation for \eqref{eq:weighted1} we now have only polynomials vanishing at zero. Interpolation requires divisibility by the sum vector of each nonzero block, and imposes no condition at the zero block. In a nonzero block \(B_0\) the number of selected indices has to be its weight sum by the second relation of \eqref{eq:twoeq}. It must be positive and leave enough indices outside \(B_0\). Conversely, put precisely this block at one nonzero point. Wedge its sum vector with \(d-1\) independent coordinate vectors in the block and \(r-d\) outside it. The resulting nonzero fibre proves the assertion. At a common weight \(1-1/s\) put \(c=|B_0|-d\). The endpoint \(s=0\) is finite by the splitting above.
\end{proof}

\subsection{The number of commuting alphabets}\label{ss:manybound}

Use \eqref{eq:family} with $m$ commuting alphabets, allowing every monomial of positive degree in their derivatives. Denote the solution space by $W^{(m)}_{n,k}(s)$. The two endpoints have different equations, but the same bound on the number of rows.

\begin{theorem}\label{thm:many}
If $sk+(1-s)n\ne0$, every $\GL_m$-type of $W^{(m)}_{n,k}(s)$ has at most $k-1$ rows. For $1\le k\le\min(3,n)$, Question~\ref{q:many} has an affirmative answer for all $m$. More precisely,
\begin{equation}\label{eq:allm}
 \Frob V_{n,k}^{(m)}
   =\sum_{\ell(\lambda)\le2}s_\lambda[X]\,
          [s_\lambda(q,t)]\Delta'_{e_{k-1}}e_n
   =\Frob W^{(m)}_{n,k}(0)=\Frob W^{(m)}_{n,k}(1)
\end{equation}
for these $k$, where $X$ consists of $m$ variables. The same character holds for every finite $W^{(m)}_{n,k}(s)$. The inclusion $V_{n,k}^{(m)}\subseteq W^{(m)}_{n,k}(1)$ is an equality. For general $k\ge2$, it suffices to decide Question~\ref{q:many} in $k-1$ commuting alphabets.
\end{theorem}

\begin{proof}
Write $p_i$ for the $m$ coordinates at index $i$. Use the dual presentation \eqref{eq:weighted1}--\eqref{eq:weighted2} with these variables. Put $\xi=\sum_T e_T\otimes D_T$ where $e_T$ is the ordered wedge of the coordinate vectors indexed by $T$. The first relations give
\[
 v(g)\wedge\xi=0,\qquad v(g)=\sum_i g(p_i)e_i
\]
for every polynomial $g$. If $v_0,\ldots,v_k$ all annihilate $\xi$ by exterior multiplication, each $(k+1)$-minor of their matrix kills every $D_T$. Indeed for coordinate covectors $\phi_0,\ldots,\phi_k$,
\[
 \det(\phi_i(v_j))\,\xi
 =v_0\wedge\cdots\wedge v_k\wedge
       \iota_{\phi_k}\cdots\iota_{\phi_0}\xi=0 .
\]
Moving the last wedge through the contractions gives the determinant expansion, and $k+1$ contractions kill a $k$-vector.

Use $1$ and any $k$ coordinate functions for the columns. Fix $T$ and form a last row by summing all rows with coefficients $s\mathbf1_{i\in T}+1-s$. Modulo the annihilator of $D_T$ this row is $(sk+(1-s)n,0,\ldots,0)$ by \eqref{eq:weighted2}. Therefore every $k$-minor of the coordinate matrix kills every generator. By the Cauchy decomposition, the ideal of these minors contains every summand indexed by a partition with at least $k$ rows. Indeed its highest weight vector is a product of minors, one per column, and any minor of size at least $k$ belongs to this ideal. This proves the row bound after returning to the graded dual.

The generated module lies in $W^{(m)}_{n,k}(1)$. The seed satisfies the equations by Theorem~\ref{thm:B}. The condition $Df=0$ and the harmonic conditions on the coefficients indexed by $T$ are preserved by the polarizations. For the latter, commuting an invariant differential operator on $T$ through a polarization gives another invariant differential operator on $T$. The other equations follow by the commutator used before \eqref{eq:family}.

For the other side use the ordinary coinvariant algebra $C_n$ on $\zeta_1,\ldots,\zeta_n$. Make the substitution
\begin{equation}\label{eq:univsub}
           x_i^{(a)}\longmapsto\sum_{j=1}^{n-1} A_{aj}\zeta_i^j
\end{equation}
in $C_n[A]$, with independent coefficients for every row. Its image is the graded dual of the module generated by the ordinary Vandermonde, using dual row variables. Here is a proof. The kernel is an ideal stable under the adjoints $\sum_i(x_i^{(b)})^j\partial_{x_i^{(a)}}$, since their action on the image is induced by sending the coefficients of row $a$ to those of the $j$-th power of row $b$ modulo $\zeta^n$. Specializing the first row to $\zeta$ and the other rows to zero shows that the kernel annihilates the seed by the perfect pairing of $C_n$ with derivatives of the Vandermonde. Conversely add a source row $x^{(0)}$ and apply
\[
      \exp\left(\sum_{a,j} A_{aj}\sum_i x_i^{(a)}
                               \partial_{x_i^{(0)}}^j\right)
\]
to its Vandermonde. Pairing a test polynomial in the other rows with this expression replaces its derivatives by \eqref{eq:univsub} with $\zeta_i=\partial_{x_i^{(0)}}$. All additional derivatives in row zero are allowed. The same perfect pairing therefore detects every nonzero image. The normal ordering below permits the auxiliary row to be removed, by exchanging it with a retained row and specializing to zero.

Extracting degree one in each of $b$ new rows and alternating them gives $e_b^\perp\cP_n$ by Pieri. In \eqref{eq:univsub} this is equivalent to adding a single odd row $\theta_i\mapsto\sum_{j=1}^{n-1}\alpha_j\zeta_i^j$ with exterior coefficients, and taking degree $b$ in that row. Indeed multilinearization followed by alternation identifies the two substitutions and is exact in characteristic zero. All positive polarized power sums vanish after substitution, so this dual image is a quotient of the dual of $W^{(m)}_{n,k}(0)$.

For $m=2$ it is the whole quotient. By the proof of Theorem~\ref{thm:deform} at $s=0$ that dual consists of the sections of $P\otimes\bw^b(\Bp)^*$ on $Z_n$. On the open chart with basis $1,x,\ldots,x^{n-1}$ the equations are $x^n=0$ and $y=\sum_{j=1}^{n-1}A_{2j}x^j$. The ordered coordinates there give $P=C_n[A_{2j}]$. This follows from \eqref{eq:chartC} with $s=0$. Evaluating on the basis $x,\ldots,x^{n-1}$ of $\Bp$ now gives precisely the odd substitution, with the first even row specialized to $\zeta$. Restriction is injective because $Z_n$ is integral and the bundle locally free. Thus even this specialization detects every section. For $n=1$ only constants occur.

We justify stability of the generated spaces as $m$ varies. Enlarge the allowed operators temporarily to all individual derivatives and all
$\sum_i x_i^{(a)}\partial_i^\alpha$ with $|\alpha|\ge1$, where $\partial_i^\alpha$ uses the alphabets at $i$. Their linear span is closed under commutators. Order their products by degree in the alphabets other than the first, with positive degree on the left and negative on the right. Interchanging neighbours introduces a shorter word. A negative degree at the right kills the seed. Degree-zero operators involving an extra alphabet also kill every polynomial in the first alphabet alone. The remaining degree-zero operators are the individual first derivatives and $\sum_i x_i\partial_{x_i}^j$. Commute the latter to the right of the derivatives. For $j=1$ the Euler operator acts by a scalar on the seed. For $j\ge2$,
\[
 \sum_i x_i\partial_{x_i}^j\Delta_n((k-1)^{n-k})
  =(k-j)\sum_i\partial_{x_i}^{j-1}\Delta_n((k-1)^{n-k}).
\]
Indeed the alternating factor on $T$ is killed by either sum on $T$, by minimal degree, and the other exponents are all $k-1$. Thus these operators give only ordinary derivatives. The positive-degree operators are precisely the polarizations out of the first alphabet. This proves the enlargement redundant, and only these last polarizations can introduce an extra alphabet. Consequently setting extra alphabets to zero gives precisely the generated space in the retained alphabets.

The solution spaces themselves have the same stability by their equations. For each of the four characters in \eqref{eq:allm}, two alphabets determine all the multiplicities when $k\le3$, since the length is then at most two. In two alphabets equality follows from Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:deform}, and the chart calculation above. The same argument proves \eqref{eq:allm} with $W^{(m)}_{n,k}(s)$ at every finite parameter, since \eqref{eq:res} is independent of the number of positive-dimensional commuting alphabets. For arbitrary $k\ge2$ use $k-1$ alphabets for the same determination.
\end{proof}

\subsection{Every parameter for two selected indices}\label{ss:twoslots}

We now determine the deformation for $k=2$. We allow different coefficients at the different labels. Let $p_i$ have $m$ coordinates, retain \eqref{eq:weighted1} with all polynomials, and replace \eqref{eq:weighted2} by
\begin{equation}\label{eq:weights}
 \left(f(p_i)+f(p_j)+\sum_{a=1}^n w_a f(p_a)\right)D_{ij}=0,\qquad f(0)=0 .
\end{equation}
Here $D_{ij}=-D_{ji}$, and $M(w)$ denotes the presented module. Equal weights $w_a=(1-s)/s$ recover the sign-twisted dual for $s\ne0$. Write $C=2+\sum w_a$. Let $U$ be the space spanned by the $m$ coordinate variables of a single point, and $\mathfrak h$ the standard representation of $S_n$ of dimension $n-1$.

\begin{theorem}\label{thm:alltwo}
For $n\ge2$, $M(w)$ is finite dimensional precisely when
\begin{equation}\label{eq:nonres}
 C\ne0,\qquad \sum_{a\in B}w_a\ne-1
           \quad(\varnothing\ne B\subsetneq[n]).
\end{equation}
At all these parameters its degree-zero part is $\mathfrak h$, and its part of degree $d\ge1$ is
\[
 \operatorname{Sym}^d U\otimes\C\binom{[n]}{d+1},
\]
where the last factor is the permutation representation on subsets. For unequal weights restrict to the subgroup preserving them. In particular for $k=2$ every finite-dimensional member of \eqref{eq:family} has the same character, for any number of commuting alphabets. In the convention of \eqref{eq:allm} the character is
\[
 s_{(2,1^{n-2})}[Z]
 +\sum_{d=1}^{n-1}h_d[X]\,e_{d+1}[Z]e_{n-d-1}[Z].
\]
\end{theorem}

\begin{proof}
We give a description including the infinite-dimensional cases. Put
\[
 R=\C[z_1,\ldots,z_n]/(z_i^2-z_n^2:i<n),
 \quad I=(z_i-z_n:i<n)\subset R,\qquad \ell=\sum_i w_i z_i .
\]
For $C\ne0$ and $g=z_n^2-(\ell/C)^2$ we claim
\begin{equation}\label{eq:lines}
 M(w)_d\cong\operatorname{Sym}^d U\otimes(I/gI)_{d+1}.
\end{equation}

\emph{One coordinate.} Set $u=-\tfrac12\sum_i w_i p_i$ and $z_i=p_i-u$, so $u=-\ell/C$ in the new variables. The linear equations are $(z_i+z_j)D_{ij}=0$. The constant circuits give $D_{ij}=D_{in}-D_{jn}$. The linear circuits on $i,j,n$ are the Koszul relations for $z_i-z_n,z_j-z_n$ on these generators. These relations and the linear equations present $I$, with degrees shifted down by one, by $D_{ij}\mapsto z_i-z_j$. Indeed a relation among the $z_i-z_n$ in $R$ lifts to a combination of the products $(z_i+z_n)(z_i-z_n)$ in the polynomial ring. After subtraction only the Koszul relations of the independent linear forms remain. Conversely every displayed linear relation holds in $I$.

On $I$ all $z_i^2$ act by the same element. Translating \eqref{eq:weights} to the $z_i$ replaces the zero on the right by $C f(-u)D_{ij}$. This substitution is valid by taking linear combinations of the equations, with polynomial coefficients. For $f(z)=z^2$ the resulting equation is $CgD_{ij}=0$. Conversely, modulo $gI$ all even powers act by the corresponding powers of $u$, and all odd powers reduce to the linear equation. The same reduction gives all remaining circuits from the constant and linear ones. This proves \eqref{eq:lines} for one coordinate.

\emph{Any number of coordinates.} The minor argument of Theorem~\ref{thm:many} works with row weights $\mathbf1_{a\in\{i,j\}}+w_a$. Only one-row types remain. Their multiplicities are precisely the one-coordinate calculation, since the presentation specializes to that calculation by setting the other coordinates to zero. This proves \eqref{eq:lines}.

For $C=0$ keep $u$ as an independent point, with $\ell=0$ in every coordinate. The translated equations have no $u$, and the answer is
\begin{equation}\label{eq:center}
 M(w)\cong\operatorname{Sym}(U)\otimes
 \bigoplus_{d\ge0}\operatorname{Sym}^d U\otimes(I/\ell I)_{d+1}.
\end{equation}
In fact the linear equations still give $(z_i+z_j)D_{ij}=0$. To obtain the minor argument on the centred variables, use the circuits with $1$ and two coordinates, and combine rows $i,j$ with coefficients one, all others zero. The last row on $D_{ij}$ is now $(2,0,0)$. In one coordinate the same presentation of $I$ applies, with the additional linear condition $\ell=0$. Since all squares coincide, the translated equations for powers follow from the constant and linear equations. The free centre gives the first factor in \eqref{eq:center}.

\emph{The lines and the character.} The ring $R$ is free over $\C[z_n]$ on the squarefree monomials in the other variables. Restriction to the $2^{n-1}$ lines $z_i=\epsilon_i z_n$ with $\epsilon_i=\pm1$ and $\epsilon_n=1$ is injective, since the squarefree monomials give the distinct characters of the sign cube. The ideal $I$ vanishes on the diagonal. On each other line $g$ is identically zero precisely when the sum of the weights on one of the two sign classes is $-1$. If so the quotient maps onto the nonzero ideal of the line generated by $z_n$ and has infinite dimension. Otherwise multiplication by $g$ is injective on $I$.

In degree $j$ the character of $R$ is the sum of the permutation characters on the subsets of sizes $j,j-2,\ldots$ in $[0,n]$. A basis is given by the corresponding squarefree monomials times powers of the common square. Passing to $I$ removes one trivial representation in each degree. For \eqref{eq:lines} subtract the character two degrees lower, taking negative degrees to be zero. This gives the two assertions about the finite case. Equal weights recover \eqref{eq:res} for $k=2$, and the endpoint $s=0$ follows from Theorem~\ref{thm:many}. Undoing the sign twist gives the stated character.
\end{proof}

For $k=1$ all singleton generators coincide and the linear circuits identify all points. Thus every finite member has dimension one. For $k=n$ the equations are independent of $s$. The remaining question on the parameter is whether finite jumps occur for $3\le k<n$.

\medskip
The numerical dimensions in the preceding examples and in Table~\ref{tab:syz} were computed by linear algebra modulo the prime $2^{31}-1$.

\subsection{One generator for the skew}
\begin{proof}[Proof of Theorem~\ref{thm:oneskew}]
First allow every product $\partial^\Theta_{j_1}\cdots\partial^\Theta_{j_b}\Delta_n$ with $1\le j_1<\cdots<j_b<n$. The dual of the module so generated is the image of \eqref{eq:univsub} with the odd substitution in degree $b$. Indeed extracting $\alpha_{j_1}\cdots\alpha_{j_b}$ gives the minors of the powers $\zeta_i^{j_h}$. Pairing these minors with $\Delta_n$ gives precisely the indicated products. The exponential substitution in the proof of Theorem~\ref{thm:many} applies with these products in the source row. To remove that row, commute the operators involving it to the right in order of their degree in the retained rows, as in that proof. The only additional operators needed on the source are $\sum_i x_i\partial_{x_i}^{a+1}$. They preserve the span of the products by the commutator below. Conversely the substitution kernel is stable under the adjoints of all the retained operators and annihilates the products. This proves the identification, hence the character. In two rows the image is the entire dual by the chart calculation above.

It remains to generate all the products from $F_b$. On forms in $X,\Theta$ alone, applying $E_{a+1}$ and then $\sum_i x_i\partial_{y_i}$ gives $L_a=\sum_i x_i\partial_{x_i}^{a+1}$. For $a>0$ it kills $\Delta_n$ by alternation and
\[
                   [L_a,\partial^\Theta_j]=-j\partial^\Theta_{j+a}.
\]
Thus it suffices to generate $\bw^b\langle u_1,\ldots,u_{n-1}\rangle$ from $u_1\wedge\cdots\wedge u_b$ under the derivations $A_a u_j=j u_{j+a}$, with out-of-range indices zero.

For $a>0$ use also the lowering derivation $B_a u_j=u_{j-a}$. We claim $\sum_{a>0}A_aB_a$ is invertible in every degree above the least, giving the assertion by induction on the index sum. In a wedge with $j_1<\cdots<j_b$ its diagonal entry is
\[
           \sum_i\binom{j_i}2-\sum_{i<l} j_i .
\]
Indeed lowering and raising the same entry gives the first sum. For a pair $p<q$, lowering $q$ and raising $p$ gives coefficient $p$ on $(p+a,q-a)$. Terms strictly between $p$ and $q$ cancel in pairs after alternation. The interchange contributes $-p$, and every other surviving pair increases the sum of squares. Lowering $p$ and raising $q$ also increases that sum. This proves triangularity. Writing $r_i=j_i-i$, the diagonal is
\[
             \sum_i\binom{r_i+1}2+\sum_{i<l}(r_l-r_i),
\]
positive unless all $r_i$ vanish. This proves the claim.

Finally at zero put $\eta=\sum_i\theta_i$. The unprimed space in degree $b$ splits into the primed space in degree $b$ and $\eta$ times the primed space in degree $b-1$, omitting absent terms. Indeed the two projections are $1-\eta D/n$ and $\eta D/n$, since the anticommutator of $\eta$ with a positive odd equation is an even equation. Both projections commute with the allowed operators. For $0<b<n$ the largest commuting degrees of the two summands differ by $b$, by the degrees of $F_b$ and $F_{b-1}$. A homogeneous generator reaching the higher degree has zero projection to the other summand. This proves minimality.
\end{proof}

\section{The skew in arbitrarily many alphabets}\label{sec:skewregion}

Let $\cP_n$ be the stable character generated by the ordinary Vandermonde. Write
\[
 b=n-k,\qquad D=\binom k2+b(k-1),\qquad
 B_\gamma=2|\gamma|+b(\gamma)+\gamma_1,\quad b(\gamma)=\sum_i(i-1)\gamma_i.
\]
Use $\gamma_1=0$ for the empty tail. Let $f_\rho(z)$ be the fake degree of $\rho$ in ordinary coinvariants and put $(z;z)_b=\prod_{i=1}^b(1-z^i)$.

\begin{theorem}\label{thm:skewregion}
Let $\lambda=(D-2|\gamma|-b(\gamma)-g,\gamma)$ be a partition. Put $p=\ell(\gamma)$ and
\[
 U=\sum_{i=0}^{k-g-p-1}(i-2g-p)_+,\qquad
 V=\begin{cases}
 [b(k-3-p-g)-p(p+2)]_+ & b\ge p+1,\\
 0 & b<p+1 .
 \end{cases}
\]
Assume $g\ge0$ and either
\begin{align}
 2g+p+2&\le k,\qquad B_\gamma\le U+V,\label{eq:largearea}\\
 g+|\gamma|+\gamma_1+p+1&\le k,\qquad g\le k-2.\label{eq:disjointT}
\end{align}
Then for every $\nu\vdash n$ the multiplicity of $s_\lambda s_\nu$ in both $V_{n,k}^{(m)}$ and $e_b^\perp\cP_n$, in every $m\ge\ell(\lambda)$ alphabets, is
\begin{equation}\label{eq:region}
       \boxed{\quad [z^g]\,
        \frac{f_{\nu'}(z)}{(z;z)_b}
        \prod_{c\in\gamma}\frac1{1-z^{h(c)}} .\quad}
\end{equation}
Here $h(c)$ is hook length. Negative $g$ gives zero on both sides.

Consequently Question~\ref{q:many} has an affirmative answer on these shapes. As $k\to\infty$ the formula holds eventually whenever $p+g=o(k)$ and $\limsup B_\gamma/D<1$, with no restriction on $n/k$. Indeed $U+V=D-o(D)$ in this range. The partition inequality itself is $B_\gamma+g\le D$.
\end{theorem}

For sign the formula counts a partition with parts at most $b$ together with independent nonnegative multiples of the hook lengths. For other labels one includes the major index of a standard tableau of shape $\nu'$. For example at $\gamma=(d,d)$, $d\ge3$, $b\ge2$ and $g=2$, the sign multiplicity is $2+1+3=6$ whenever the hypotheses hold.

\subsection{Two coefficient spaces}

Write $z_i$ for the derivative in the first row, $L_r=(z_i^r)_{i=1}^n$, and $C_T$ for ordinary coinvariants on a set $T$. By the normal ordering in Theorem~\ref{thm:many}, the generated space is spanned by polynomial derivatives and factors $Y\cdot L_r$ with $Y$ a further row. Passing to row type $(x,\gamma)$ in first degree $x$ means quotienting by the images of all lowerings $Y\cdot L_1$. Indeed in an irreducible polynomial representation the quotient by those lowerings is the representation of the remaining rows indexed by the tail, in the highest possible first degree. This follows by ordering negative root vectors with those leaving the first row on the left.

The coefficient indexed by a set $C$ of $b$ odd letters in the superspace seed is, up to sign and scalar,
\[
                  \Delta_T(x)\prod_{i\in C}x_i^{k-1},\qquad T=[n]\setminus C,
\]
where $\Delta_I$ denotes the Vandermonde on $I$. Its derivative symbols form the quotient
\begin{equation}\label{eq:chartT}
                   C_T\otimes\C[z_i:i\in C]/(z_i^k:i\in C).
\end{equation}
Indeed the annihilator of the alternant is generated by the positive symmetric functions, by the socle pairing in ordinary coinvariants. The simultaneous image over all $C$ carries a sign twist when acting on the seed. Through symbol degree $g\le k-2$ its multiplicity series at label $\nu$ after twisting is
\begin{equation}\label{eq:Ulow}
                    \frac{f_{\nu'}(z)}{(z;z)_b}\pmod{z^{g+1}} .
\end{equation}
Indeed the proof of \cite[Theorem~3.6]{RW20} identifies the simultaneous symbol quotient with
$\C[z_1,\ldots,z_n]/(z_1^k,\ldots,z_n^k,e_{b+1},\ldots,e_n)$.
Below degree $k$ the powers impose no conditions. The polynomial ring is free over the elementary symmetric functions, with an equivariant basis lifting ordinary coinvariants. The surviving elementary generators have degrees $1,\ldots,b$, and the sign twist transposes the label. This proves \eqref{eq:Ulow}.

For the skew take $b$ extra rows of the ordinary Vandermonde module, extract degree one in each and alternate them. By the exterior Pieri rule this gives $e_b^\perp\cP_n$. Ordering the operators out of the first row gives the same derivatives and $Y\cdot L_r$ as before, now acting on the alternating products of $b$ different $L_r$ with $1\le r<n$. In component $C$ their coefficients in $C_{[n]}$ are
\begin{equation}\label{eq:longcol}
           D_C(z)s_\alpha(z_C),\qquad
            D_C(z)=\left(\prod_{i\in C}z_i\right)\Delta_C(z),
               \qquad \alpha\subseteq((k-1)^b).
\end{equation}
This is the alternant formula with the common minimum degree $\binom{b+1}2$ removed. Since $\binom n2-\binom{b+1}2=D$, an upper bound for the coefficient space is a sign-twisted copy of $C_{[n]}$ shifted by $|\alpha|$ for each $\alpha$. Its series through degree $g$ is again \eqref{eq:Ulow}.

For either space the remaining formal symbols have indices $r\ge2$. In the multilinear part of row type $\gamma$ we may alternate in its columns. The minimum cost is $2|\gamma|+b(\gamma)$, since the indices in a column must be different. In the Cauchy identity the generating function for the excess is the principal specialization $z^{-b(\gamma)}s_\gamma(1,z,z^2,\ldots)$. An index greater than $k-1$ costs more than $g$ above the minimum under the hypotheses. Thus \eqref{eq:region} is an upper bound by the hook formula, and $g<0$ gives zero. It remains to prove independence modulo lowerings.

\subsection{A positive pairing for the long column}

For $I\subseteq C$ set $A_I=\bigl(\prod_{i\in I}z_i\bigr)\Delta_I(z)$, where the vertices are ordered as in the minor. On the unit torus,
\begin{equation}\label{eq:squarepair}
               A_I^2=\pm\left(\prod_{i\in I}z_i^{|I|+1}\right)|\Delta_I(z)|^2.
\end{equation}
Thus two columns can share the same set of vertices and use only $|I|+1$ units of degree per vertex for the following test.

\begin{lemma}\label{lem:longcol}
Let $F(z)$ be a nonzero homogeneous polynomial. Take the term of highest total $T$-degree and, within that degree, the lexicographically highest $T$-monomial. Suppose this monomial is standard in $C_T$ and its coefficient on the unit torus in $C$ is
\[
               \pm z_C^d Q(z_C)\prod_l|\Delta_{I_l}(z_C)|^2,\qquad
          0\le d_i,\quad d_i+\deg_i Q\le k-1\quad(i\in C),
\]
with $Q$ a nonzero polynomial. Then $D_CF\ne0$ in $C_{[n]}$.
\end{lemma}
\begin{proof}
Apply $D_CF$ to $\Delta_{[n]}(x)$. The term of highest total $x_C$-degree of the alternant is, up to sign,
\[
               \Delta_T(x)\Delta_C(x)\prod_{i\in C}x_i^k .
\]
Since $F$ is homogeneous, its highest $T$-degree is its least $C$-degree. The highest possible $x_C$-degree after differentiation therefore comes only from these two terms. Reduce in $T$ by the ordinary coinvariant relations. The leading standard monomial survives and its coefficient is unchanged, since reductions decrease lexicographic order. Distinct standard monomials give independent derivatives of $\Delta_T$.

To test the indicated coefficient on the $C$-side, apply the further differential symbol $\prod_{i\in C}z_i^{k-1-d_i}\overline Q(z^{-1})$ and evaluate at zero, conjugating the coefficients of $Q$. Every monomial of $\Delta_C(x)\prod_{i\in C}x_i^k$ has the same factorial product. Extraction of the constant term gives, up to sign,
\[
    \left(\prod_{a=0}^{b-1}(k+a)!\right)
    \int_{|z_i|=1}|Q(z)\Delta_C(z)|^2\prod_l|\Delta_{I_l}(z)|^2\,d\mu(z)
\]
for normalized Haar measure. The integral is positive. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:skewregion}]
Assume a nonzero relation of type $\gamma$ among the formal symbols modulo lowerings. Polarize the remaining rows into separate slots and alternate in each column. A nonzero relation can be chosen with nonzero image under this operation, by the column antisymmetrizer of the Specht module. On a column of height $v$ use the minor on $v+1$ vertices obtained by adjoining $L_1$ to its $v$ slots. This kills all lowering terms. If the remaining indices are $r_1<\cdots<r_v$, the minor equals $A_I s_\beta(z_I)$, up to sign, with $\beta_{v+1-l}=r_l-l-1$. The cost of the common factor is
\[
                     q(v)=\binom{v+2}2 .
\]
The sum of the costs is $B_\gamma$.

For the superspace seed choose a component $C$ where a coefficient survives. Lift the coefficients in the standard basis of \eqref{eq:chartT}. The lexicographic bounds on $T$ in order are $0,\ldots,k-1$, since the complete symmetric polynomial of degree $i+1$ on the suffix starting at position $i$ vanishes and has leading term $z_i^{i+1}$ when numbering from zero. These bounds already give $k!$ monomials. For the skew untwist sign. In a nonzero label type $\nu'$ choose a nonzero relation fixed by permutations of $n-s$ letters, $s=n-\nu'_1$, by branching. Here $s\le b(\nu')\le g$. In each formal copy of $C_{[n]}$ the coefficient lifts to a polynomial in the $s$ fixed letters by averaging over the others and eliminating their elementary symmetric functions. Take $C$ disjoint from the fixed letters and put those letters last in $T$. After removing $D_C$ in \eqref{eq:longcol} there is still a nonzero formal tensor because the $s_\alpha(z_C)$ are independent over the polynomial ring on the fixed letters. In both cases the coefficient degree plus total excess is $g$.

\emph{Disjoint minors.}
First assume \eqref{eq:disjointT}. Work in a nonzero relation of type $\nu'$ after untwisting sign and put $s=n-\nu'_1$. Each nonzero ordinary coefficient before choosing a component has degree at least $b(\nu')\ge s$ by \eqref{eq:Ulow} or the fake degree formula. Thus the total excess in the minors is at most $g-s$. For the seed choose a component where the relation is formally nonzero. The surviving list is equivariant for permutations of $T$. By branching, each type upon restriction to $S_T$ has first part at least $k-s$. We can therefore choose a relation whose image in this component is nonzero and which is fixed by permutations of $k-s$ letters of $T$. Indeed take an invariant vector in the image and average a preimage. Alternation of the row slots commutes with these choices. Average the coefficient lifts and eliminate elementary symmetric functions of the moving letters in $C_T$. With the $s$ fixed letters of $T$ last, lexicographic reduction gives standard lifts using only those letters and the variables of $C$.

For the skew choose the smallest $|\alpha|$ in the nonzero formal list of coefficients in \eqref{eq:longcol}. Choose $C$ so setting its $b$ letters to zero preserves at least one such coefficient in $C_T$. This is possible since joint single-letter deletions from $l$ letters are injective below degree $l-1$ and $g\le k-2$. Indeed modulo $e_1,\ldots,e_{l-2}$ any two variables form a regular sequence, since setting them both to zero leaves the coinvariants on $l-2$ letters. Hence the intersection of the variable ideals is their product, by adjoining one variable at a time. This proves the assertion since the omitted elementary equations have degree at least $l-1$. Apply the same branching and averaging argument to this nonzero list of deleted coefficients at minimal $|\alpha|$. Lift the full coefficients in $C_{[n]}$ by eliminating elementary functions of the moving letters, now in terms of the fixed letters and $C$. Reduce with the letters of $T$ first, moving before fixed, and $C$ last. The suffix complete functions have the same leading terms as before. Thus the terms free of $C$ are standard lifts of the deleted coefficients, using the fixed letters only. In highest total $T$-degree only these terms at minimal $|\alpha|$ can occur after removing $D_C$. The distinct $s_\alpha(z_C)$ of that size are independent.

In either case choose $|\gamma|+\gamma_1$ distinct moving vertices, all at positions at least $p+1+g-s$ starting at zero. Condition \eqref{eq:disjointT} gives room. Use one vertex per occurrence in the minors, so the Schur polynomials on disjoint sets are independent over the coefficient ring. Each chosen exponent is at most $p+1+g-s$, and the exponents of fixed letters are standard. The resulting leading coefficient is nonzero. Its degree in each variable of $C$ is at most $g$. In the skew case Lemma~\ref{lem:longcol} applies with no squared factors. For the seed the polynomial survives directly in \eqref{eq:chartT}. Both contradict a relation.

\emph{Placing the columns.}
Now assume \eqref{eq:largearea}, using the choices of coefficients made before the disjoint case.

Reserve the last $g$ vertices of $T$. Place consecutive columns within $T$, using consecutive vertices in each. Their leading exponents are $v+1,\ldots,1$. Move the starting position weakly to the right until the load there, including the new column, is at most $i-2g$ at position $i$. All loads to the right are nonincreasing from this start, so the test suffices. Try starts through $k-g-p-1$. If a column cannot be placed, at least $U$ has already been used because each skipped position has load at least $(i-2g-p)_+$. The remaining cost is at most $V$.

Sort the remaining heights in decreasing order and pair neighbours $v\ge w$, appending $w=0$ for an unmatched height, with cost zero for the dummy. In $C$ choose $v+1$ vertices of least current load and use $w+1$ of them for the second column if present. Charge $v+2$ at every chosen vertex. This charge exceeds the two costs together by $q(v)-q(w)$ for $w>0$ and by $q(v)$ otherwise. The total excess telescopes to at most $q(p)\le p(p+2)$ for $p\ge1$. Each update adds the same amount to a least-loaded set, so the difference of maximum and minimum loads stays at most $p+2$. Consequently the final maximum in $C$ is at most
\[
                    (V+p(p+2))/b+p+2\le k-1-g
\]
whenever any such column was needed.

\emph{Preserving a nonzero coefficient.}
After factoring out all $A_I$, give every vertex occurrence its own variable. The remaining sum is a nonzero polynomial of degree at most $g$ in these variables over $\C(z)$ by independence of Schur functions in disjoint alphabets. Some choice changing at most $g$ occurrences to distinct reserved vertices makes it nonzero. Indeed if its degree in one variable is $d$, first make the leading coefficient nonzero by induction using at most $g-d$ replacements. The original value and $d$ remaining reserved values give $d+1$ choices for that variable. Keep it unchanged when $d=0$.

Let $F$ be the resulting homogeneous polynomial, before restoring $D_C$ in the skew case. In the order of Lemma~\ref{lem:longcol} the leading monomial on $T$ is standard. At an old vertex its exponent in the common factors increases by at most $g$, and the residual degree contributes at most $g$. At a reserved vertex the bound is $p+1+g\le k-g$. At unused vertices of $T$ only the original coefficients contribute. A mixed column has all its $T$ vertices first in this order. Its leading $T$-term takes the $T$ variable from every cross difference.

In a pair originally placed within $C$, let $I,I'$ be the two subsets left in $C$ after the replacements. Put $J=I\cap I'$, allowing an empty set for the dummy column. The leading coefficient contains $A_I A_{I'}$. Extract $A_J^2$ and apply \eqref{eq:squarepair}. At a shared vertex the monomial charge and the degree in the remaining differences add to
\[
 |J|+1+|I\setminus J|+|I'\setminus J|=|I\cup I'|+1\le v+2.
\]
The inequality holds because replacements only delete vertices from the original nested pair in $C$. Every unshared vertex has degree at most $v+1$. Thus the original charge covers even a changed pair. The remaining Schur factors and coefficients together cost at most $g$. Thus the leading coefficient meets the bounds of Lemma~\ref{lem:longcol}. For the skew this contradicts the proposed relation by that lemma. In \eqref{eq:chartT} the same integral test applies directly to $\prod_{i\in C}x_i^{k-1}$, omitting $D_C$, $\Delta_C$ and replacing the factorial factor by $((k-1)!)^b$. Again the relation cannot hold. This proves \eqref{eq:region}.
\end{proof}

\section{The two generators in arbitrary alphabets}\label{sec:low}

For $k$ fixed, the hook product in Section~\ref{sec:skewregion} concerns the largest degrees. Here we start at the other end. The bound depends on the commuting degree even when the exterior degree is arbitrarily large.

For $\lambda\vdash d$ write
\begin{equation}\label{eq:budget}
 e_j(\lambda)=\sum_i(\lambda_i-2j-1)_+,\qquad
 L(\lambda)=\min_{j\ge0}\left\lceil
                 \frac{jd+e_j(\lambda)}{j+1}\right\rceil ,
 \qquad u_+=\max(u,0).
\end{equation}
In particular $L(\lambda)\le d-\ell(\lambda)$ by taking $j=0$. Adding a box increases $L$ by at most one.

\begin{maintheorem}\label{thm:bottom}
Put $b=n-k$. In any positive number of commuting alphabets, the modules in Question~\ref{q:many} have the same character at row shape $\lambda\vdash d$ and label $\mu\vdash n$ whenever
\begin{equation}\label{eq:threshold}
                    \mu_1>\min\{d,b+L(\lambda)\}\qquad\text{or}\qquad d<k-\mu_2.
\end{equation}
In this range each generated module fills its respective space of solutions of \eqref{eq:family}, at $s=1$ for the superspace Vandermonde and at $s=0$ for the exterior skew. In particular the conclusion holds at all labels if
\[
                      k>d+\min\{d,b+L(\lambda)\}.
\]
For example every degree $d<k/2$ is included for all $n\ge k$.
\end{maintheorem}

We give the character explicitly by its fixed spaces. For $m>\min\{d,b+L(\lambda)\}$, choose $m$ symmetric labels $B$ and let $A=[n]\setminus B$, $p=|A|$. In dual row variables $V$, the $S_B$-fixed space in either graded dual, in row type $\lambda$, is the corresponding part of
\begin{equation}\label{eq:freefixed}
              \bw^b\C^A\otimes\operatorname{Sym}^d(V\otimes\C^A).
\end{equation}
Thus one takes the character of $\bw^b\C^A\otimes\mathbb S_\lambda\C^A$ on $S_A$ and removes horizontal strips by Pieri in descending order of $m$. For the second bound of \eqref{eq:threshold} we take just the component of type $(\mu_2,\mu_3,\ldots)$ in this calculation at $m=\mu_1$.

\subsection{Two tests at labelled roots}

\begin{lemma}\label{lem:budget}
Choose $p$ active labels among $N=m+p$, $m\ge1$. For each row take an independent polynomial $c_a(T)$ of degree less than $N$ with zero constant term. In the ordinary coinvariant ring
$C_N=\C[z_1,\ldots,z_N]/(e_1,\ldots,e_N)$ with the coefficients of these polynomials adjoined, the substitution
\[
                 X_{ai}\longmapsto c_a(z_i),\qquad 1\le i\le p ,
\]
is injective on the row component $\lambda$ of the polynomial ring on the active labels if $m>L(\lambda)$. The bound $m>(p+1)j+e_j(\lambda)$ for any one $j$ also suffices, as does $m>d-t$ if every monomial uses at least $t$ labels.
\end{lemma}

\begin{proof}
Take a nonzero polynomial of this type and set all active labels outside a minimal support to zero. In the target, quotient by the corresponding roots. We are left with $u$ active labels, $m$ others and every word using all $u$. Constants are immediate. Multilinearize in the rows, preserving supports. Choose a word assigning the slots to labels with nonzero coefficient and lexicographically largest multiplicity vector $(r_1,\ldots,r_u)$. For each slot assigned to $i$ take
\[
                 c(T)=T\prod_{h>i}^{u}(T-z_h).
\]
Only that word survives. In fact each slot can only move to an earlier label, and the first change in the counts would increase the vector. Up to a nonzero constant the result is
\[
                   F=\prod_i z_i^{r_i}\prod_{i<h}(z_i-z_h)^{r_i}.
\]

Choose integers $v_i\ge0$ with
\begin{equation}\label{eq:paircost}
       v_i+v_h\ge r_i-1\quad(i<h),\qquad
       r_i+\sum_{h\ne i}v_h\le m\quad(1\le i\le u).
\end{equation}
Put $a_i=1+v_i$ and multiply $F$ by
\[
 G=\prod_i z_i^{m-r_i-\sum_{h\ne i}v_h}
          \prod_{i<h}(z_i-z_h)^{a_i+a_h-1-r_i}.
\]
The alternating coefficient at $m,m+1,\ldots,m+u-1$ of $FG$ is, up to sign,
\[
 \operatorname{CT}\frac{FG\prod_{i<h}(1-z_h/z_i)}
                           {\prod_i z_i^{m+i-1}}
  =\pm\operatorname{CT}\prod_{i\ne h}(1-z_i/z_h)^{a_i}
  =\pm\frac{(\sum_i a_i)!}{\prod_i a_i!}.
\]
Here $\operatorname{CT}$ takes the constant term and the last equality is Dyson's identity \cite{Good}. Indeed each pair contributes the monomial $z_i^{a_h-1}z_h^{a_i}$ on converting to the directed factors. Multiplying by powers $0,\ldots,m-1$ on the other labels gives a nonzero alternation in Vandermonde degree. Every element of the symmetric ideal in that degree alternates to zero, since there are no alternants of smaller degree.

It remains to make the choice in \eqref{eq:paircost}. Taking $v_i=r_i-1$ works if $m>d-u$. For each $j\ge0$ we can instead take
\[
                      v_i=j+(r_i-2j-1)_+ .
\]
Then $v_h\ge j$ and $r_i-v_i\le j+1$. The second bound holds for $m>(u+1)j+e_j(\lambda)$, since the decreasing rearrangement of the weight $(r_i)$ is dominated by $\lambda$ by the Cauchy decomposition. In particular the sum of the positive parts above a fixed threshold cannot increase. Finally
\[
           \min(d-u,(u+1)j+e_j(\lambda))
                  \le\left\lfloor\frac{jd+j+e_j(\lambda)}{j+1}\right\rfloor
                  =\left\lceil\frac{jd+e_j(\lambda)}{j+1}\right\rceil
\]
by taking the weighted average. This proves both assertions.
\end{proof}

We shall also use the truncated polynomial ring
\[
         T_h(U)=\C[z_i:i\in U]/(z_i^h:i\in U).
\]
For $1\le |U|=u\le h$, a polynomial $F$ on $U$ is killed by $\Delta_U$ in $T_h(U)$ precisely when it vanishes in $C_h$ on those $u$ labels. Indeed $\Delta_U(z)h_j(z_U)$ is an alternant with largest exponent $u-1+j$, hence zero in $T_h(U)$ for $j>h-u$. The complete intersection of $h_{h-u+1},\ldots,h_h$ has one-dimensional socle in degree $u(h-1)-\binom u2$. The alternating coefficient at $h-u,\ldots,h-1$ is nonzero on some monomial of that degree, so the kernel of multiplication by $\Delta_U$ cannot be larger. This complete intersection is the active subring of $C_h$ by eliminating the elementary functions on the other labels. For no active labels the test simply keeps constants. These statements apply coefficientwise with polynomial parameters.

\subsection{Separating the exterior labels}

\begin{proof}[Proof of Theorem~\ref{thm:bottom}]
A vector in \eqref{eq:freefixed} is written as $(f_C)_{C\subset A,\,|C|=b}$ with the exterior signs. First we check spanning in the two dual solution spaces. Use the odd relations $\sum_i\theta_i g(X_i)=0$ for all $g$, including $1$. They remove the exterior labels in $B$ after averaging. Indeed an orbit sum is a sum over distinct labels in $B$ of products of single-label factors, each ordinary or carrying one exterior letter. Expand it by inclusion and exclusion on coincidences. A product with two exterior letters at one index vanishes. Every odd sum on $B$ can now be replaced by its negative on $A$. In handling the even sums, first expand the odd replacements, using the relations as multiples in the original exterior space. With $C\subset A$ fixed, all remaining even sums on $B$ are eliminated by the moments on $[n]\setminus C$ at $s=1$, and on $[n]$ at $s=0$. This proves the spanning assertion, including vanishing if $p<b$.

For the skew the test is substitution \eqref{eq:univsub} with the odd row as in Theorem~\ref{thm:oneskew}. Multilinearize the odd row as $b$ fresh rows and alternate. Each word uses at least $b$ labels and has degree $d+b$. Its possible row shapes are obtained by adding a vertical $b$-strip to $\lambda$. Lemma~\ref{lem:budget} proves injectivity both for $m>d$ and for $m>b+L(\lambda)$.

For the superspace Vandermonde the test is
\begin{equation}\label{eq:cutoff}
      \sum_{|C|=b,\ C\subset A}
             \pm f_C(c(z))\,\Delta_{[n]\setminus C}(z)
                   \quad\text{in }T_k([n])[c].
\end{equation}
The signs are the exterior shuffle signs. Indeed applying each displayed alternant in the derivatives to $\prod_{i=1}^n x_i^{k-1}$ gives the corresponding seed coefficient with a common nonzero scalar. The pairing of this monomial with its derivatives is perfect on $T_k([n])$. Normal ordering as in Theorem~\ref{thm:many} gives precisely the test, with $c_a$ of orders $1,\ldots,k-1$. If $k=1$ and $b>0$, $p\ge b$ forces $m\le1$, so only $d=0$ needs to be tested. For $n=k=1$ only constants occur.

Suppose \eqref{eq:cutoff} vanishes and fix $C$ with nonzero coefficient. Write $U=A\setminus C$, $q=|U|=k-m$. Expand along $B$. The minors in those variables on distinct sets of powers from $0,\ldots,k-1$ are independent in $T_k(B)$ by their disjoint monomial supports. Consequently in the remaining $q$ rows we may use as columns any $q$ polynomials of degree less than $k$, even with coefficients in the ring on $A$. The signs depend on the row sets, but are fixed as the columns vary if the $B$ rows are put first.

If $m>b+L(\lambda)$ use $P(T)=\prod_{i\in C}(T-z_i)$ and the columns $P(T)T^j$, $0\le j<q$. Every other summand has a row at a root of $P$. Multiplying the surviving determinant by $\Delta_C$ gives
\[
                  \Delta_A(z) f_C(c(z))=0\quad\text{in }T_k(A)[c].
\]
The preceding test and Lemma~\ref{lem:budget} with $k-p=m-b$ give a contradiction.

Suppose now $m>d$. We may have more exterior letters than the degree of any available column. Choose a smallest set $I\subset C$ such that $f_C$ stays nonzero on setting the columns of $C\setminus I$ to zero. Set the corresponding roots to zero too. Put $l=|I|$. Every surviving word of $f_C$ uses each label of $I$, so $l\le d$. This time take
\[
 P(T)=T^\epsilon\prod_{i\in I}(T-z_i),\qquad
 \epsilon=\mathbf1_{C\ne I}.
\]
Its degree is at most $m$, so the same columns isolate the chosen summand. We obtain
\begin{equation}\label{eq:separateC}
         f_C(c(z))\,\Delta_U(z)\prod_{i\in U} P(z_i)=0
                  \quad\text{in }T_k(U\cup I)[c].
\end{equation}
If $l=0$ remove the factor $\prod_{i\in U}z_i^\epsilon$ by changing $k$ to $k-\epsilon$ in the truncation. We now test in $C_{k-\epsilon}$ with $m-\epsilon$ symmetric labels. For $d>0$ the support has at least one label, so $m-\epsilon>d-1$ gives injectivity by Lemma~\ref{lem:budget}. For $d=0$ the alternant survives directly, also for $q=0$.

Finally let $l>0$. Multilinearize, order the labels of $U$ first, then $I$, and isolate a lexicographically largest word as in Lemma~\ref{lem:budget}. Unused labels of $U$ are permitted. The interpolation degrees are at most $q+l\le k-1$. Consider the lexicographically least monomial of the resulting product in \eqref{eq:separateC}, before truncation. In a difference it takes the later variable. Thus the factor $F$ in the lemma contributes the cumulative sums of the multiplicities. At the $i$th label of $U$ the exponent is at most $d-l+i-1+\epsilon\le k-1$. At each label of $I$ it is at most $d+q\le k-1$, since all $q$ cross differences take that variable. The monomial has nonzero coefficient and survives. This proves \eqref{eq:freefixed}.

A deficit between a generated space and its solution space is detected on $S_B$-invariants whenever its first part is at least $m$. To compare the two characters, use $h_m^\perp$ in the label alphabet and descend in $m$. After subtracting the terms of larger first part, the operation just deletes the first row.

\smallskip\noindent\emph{The second part of the label.}
Put $m=\mu_1$, $\tau=(\mu_2,\mu_3,\ldots)$ and take the $\tau$-part on $A$. Assume $p\ge b$, as otherwise the fixed space vanishes. Each word with marked set $C$ uses at least $t=\max(0,q-\tau_1)$ labels of $U=A\setminus C$. Indeed the permutations of the unused labels in $U$ fix the word, so its orbit contains only types with first part at least the number of those labels. Since $d<k-\mu_2$, we have $m>d-t$. The skew test uses at least $b+t$ labels in degree $b+d$, which suffices by Lemma~\ref{lem:budget}. We may assume $t>0$, since $m>d$ was proved above.

For the superspace Vandermonde use the smallest $I$ as in \eqref{eq:separateC}. Every surviving word uses at least $l+t$ labels, whence $l+\epsilon\le m$. Multiply \eqref{eq:separateC} by $\Delta_I$ and remove $\prod_{i\in U}z_i^\epsilon$ by reducing the truncation on $U$. Write $g$ for the specialized $f_C$. We have
\begin{equation}\label{eq:unequal}
              \Delta_{U\cup I}\,g(c(z))=0
                  \quad\text{in }T_{k-\epsilon}(U)\otimes T_k(I)
\end{equation}
with the parameters adjoined. Reducing both truncations to $k-\epsilon$ gives an ordinary test with $m-l-\epsilon$ symmetric labels. By Lemma~\ref{lem:budget} this suffices unless $\epsilon=1$, $d=m+t-1$ and some word uses just $t$ labels of $U$. Indeed if $m-l-\epsilon=0$ those three conditions already follow from $l+t\le d$.

Keep the two different truncations in this last case. Put $a=q-t=\tau_1\ge1$. Under $S_U$ all types have first part at most $a$ by branching. Restrict $g$ to a set $U_0$ of $t$ letters of $U$ with nonzero restriction. Only types of first part $a$ survive the restriction, by averaging over the $a$ unused letters. We can take $g$ to be the image of a polytabloid with these unused letters in its first row and still have nonzero restriction $g_0$. Indeed choose an irreducible summand with nonzero restriction in the span of the translates of $g$. Its first-row fixed space is irreducible on $U_0$ by Pieri. The first-row average of the polytabloid is nonzero since the original tabloid has coefficient one. All translates satisfy \eqref{eq:unequal}.

Remove $\Delta_U$ by the ordinary test on $U$ in $C_{k-1}$. What remains is $g(c(z))$ times $\Delta_I$ and the cross differences between $U$ and $I$. The latter product is symmetric on $U$. Divide by the Vandermonde of each tableau column on $U$ before setting the first row to zero. The result still vanishes since we can alternate the coefficients of the elementary generators of the ideal and divide each coefficient separately. This argument works over $T_k(I)$ by lifting coefficients in a vector space basis. Set the first-row roots to zero and multiply back the column Vandermondes below that row. Each root in $U_0$ loses one factor. Each root in $I$ gains $a$ factors from the cross differences. Remove those factors by reducing the truncation on $I$ to $k-a=d+1$. The ordinary ring is now $C_{k-1-a}=C_d$. Restoring $\Delta_{U_0}$ by the ordinary test gives
\[
       \Delta_{U_0\cup I}\,\frac{g_0(c(z))}{\prod_{i\in U_0}z_i}=0
                    \quad\text{in }T_d(U_0)\otimes T_{d+1}(I)
\]
coefficientwise. Division was on polynomials, since each word uses all $t+l$ labels.

Isolate the largest word on these labels as in Lemma~\ref{lem:budget}. We have $t+l\le d\le k-1$. Multiply the result by $\prod_{i<j}(z_i-z_j)^{r_j-1}$ in their chosen order. In the resulting polynomial the coefficient of
\[
                 \prod_{i\in U_0}z_i^{d-1}\prod_{i\in I}z_i^d
\]
is a nonzero multiple of $d!/\prod_i r_i!$ by Dyson's identity. Indeed the exponent on each difference is $r_i+r_j$ and $\sum_i r_i=d$. This monomial survives both truncations, a contradiction.

Thus \eqref{eq:freefixed} gives the $\tau$-part. In the descent any $\nu$ with $s_\tau$ in $h_m^\perp s_\nu$ satisfies $\nu_2\le\tau_1$, so all larger first parts that enter satisfy the same degree bound.

Finally $p\le b+d$ for a label of first part $m$ that occurs, since one exterior monomial and $d$ ordinary variables use at most $b+d$ labels. This gives the uniform assertion.
\end{proof}

\section{All hooks in the row alphabet}\label{sec:allhooks}

The number of letters in the first row and in the first column can both grow. We compare the two generators without a bound on either number.

\begin{maintheorem}\label{thm:rowhooks}
For $1\le k\le n$ and every label, Question~\ref{q:many} has an affirmative answer on every row hook $(a,1^l)$, including the columns, and on the empty shape. On these shapes both generated spaces fill their respective solution spaces.

Here is the common character after specializing to $x,\theta,\phi$ in degrees $q,u,v$, respectively. Take the coefficient of $u^{n-k}$. For a Young subgroup, read one block at a time starting at height $h=0$. In a block of size $d+c+f+z$ take $d$ double marks, $c$ singles of the first colour, $f$ of the second and $z$ vacancies, in that order. A double decreases the height, a vacancy increases it, each by one. Keep the height positive after every step. Sum the products of the block weights
\[
 u^{d+c}v^{d+f}q^{\binom c2+\binom f2}
 \genfrac{[}{]}{0pt}{}{h-1}d_q\genfrac{[}{]}{0pt}{}{h-d}c_q\genfrac{[}{]}{0pt}{}{h-d}f_q
                       \genfrac{[}{]}{0pt}{}{h-d+z}z_q ,
\]
with the all-vacant first block of weight one. This gives the Hilbert series of the fixed space. The brackets are Gaussian coefficients.
\end{maintheorem}

We use one ordinary row $x$ and a second exterior row $\phi$ in addition to $\theta$. A partition occurs in this specialization of the ordinary rows precisely when it is a hook or empty. The nonconstant hook characters are $(q+v)q^{a-1}v^l$, where $q$ counts $x$ and $v$ counts $\phi$. In particular they are independent. This specialization means taking a multilinear part in fresh ordinary rows and alternating them, as in the proof of Theorem~\ref{thm:many}. It commutes with taking the graded dual, the equations and the substitution images, by exactness in characteristic zero.

At parameter zero the dual is the ring with one commuting and two anticommuting alphabets of \cite[Theorem~11.1]{Erc}. That theorem also identifies it with the ordinary Vandermonde substitution image. At parameter one the even sums and the sums with $\phi$ run only over the complement of the $\theta$ support. This changes both the equations of the coefficient rings and the polynomial whose annihilator we must compute.

\subsection{The equations on one support}
Write $\theta_C\phi_S$ for an exterior monomial, $U=[n]\setminus C$, $|U|=k$. The dual at one is the polynomial module on these symbols modulo the following relations. The sums
\[
       \sum_j\theta_j x_j^a,\qquad \sum_j\theta_j\phi_j x_j^a
           \quad(a\ge0)
\]
may be multiplied by arbitrary exterior factors of the required degrees. On the summand $\theta_C$ impose
\[
       \sum_{j\in U}x_j^{a+1},\qquad
       \sum_{j\in U}\phi_j x_j^a\quad(a\ge0)
\]
with arbitrary $\phi$ factors. These are the multilinear alternating parts of the relations dual to \eqref{eq:family}. In the substitution image of \eqref{eq:cutoff} we put $x_i=z_i$ and $\phi_i=\sum_{a=1}^{k-1}\alpha_a z_i^a$ with exterior coefficients. This is a quotient of the module above and suffices for the lower bound.

Read the support as a word with letters $0,\theta,\phi,\theta\phi$. Compare words at the last place where they differ. The more occupied place comes later, and at a tie $\theta$ comes later than $\phi$. Thus the earliest arrangement of given letters is doubles, then $\theta$, then $\phi$, then vacancies. Filter by the images of the spans of final segments. Write $h_i=|U\cap[i]|-|S\cap[i]|$ and put
\[
 F_i(w)=\frac{w^k}{\prod_{j\le i,\,j\in S}(w-x_j)
                    \prod_{j>i,\,j\in U}(w-x_j)},\qquad
 B_i(w)=\sum_{j\le i,\,j\in S}\frac1{w-x_j}.
\]
The leading term of $F_i$ at infinity is $w^{h_i}$. Use $[w^a]$ at infinity and write $\rho=[w^{-1}]$. A word is admissible if $h_i>0$ at each nonempty prefix.

\begin{lemma}\label{lem:alterrelations}
The initial coefficient ideal at a word contains
\begin{equation}\label{eq:changed}
 P_i=\begin{cases}
   \rho F_{i-1},&0,\\
   \rho\big(F_{i-1}/(w-x_i)\big),&\theta\text{ or }\phi,\\
   \rho F_iB_i,&\theta\phi .
 \end{cases}
\end{equation}
In each relation the other words can be chosen to move marks of each colour only to the right. In particular inadmissible words give zero.
\end{lemma}

\begin{proof}
Write $\gamma_j=\theta_j\phi_j$ and $H_p=\rho F_p$. Let $D$ be the set of doubles in the prefix $[p]$, let $M$ be the whole exterior monomial, and use $M/\gamma_R$ for removal of the even factors indexed by $R\subseteq D$. We first prove
\begin{equation}\label{eq:moveall}
       H_p\sum_{R\subseteq D} e_{|R|}(\gamma_j:j>p)\,M/\gamma_R=0.
\end{equation}
Remove the doubles in the prefix and keep its singles and the suffix fixed. The sum inserts the elementary function of degree $|D|$ on $D$ and the suffix. Since $\sum_j\gamma_j=0$ and $\gamma_j^2=0$, this equals $(-1)^{|D|}$ times the elementary function on the vacant prefix positions. Indeed the two generating series are inverse after multiplication by the fixed exterior factors. On each resulting word the set of unmarked positions for $\theta$ contains every original $\phi$ position of the prefix, and the suffix is unchanged. The product of $w-x_j$ over the new unmarked set is $w^k$ by the even equations. Thus all denominator factors of $F_p$ cancel and its residue is zero. This proves \eqref{eq:moveall}, including the equation for a vacancy.

For a single $\phi$ at $i$, omit it and take the residue of
$F_{i-1}\sum_{j\in U}\phi_j/(w-x_j)$ on the remaining monomial. Terms beyond $i$ are later. Each term with $j<i$ has coefficient $H_{i-1}$ for its new word, so apply \eqref{eq:moveall} there. In each correction at least one double moves to $[i,n]$. To see the assertion on individual colours, fix the removed doubles and their destinations and sum again over $j<i$. The available earlier unmarked positions are the old ones and the positions of the removed doubles. The new $\phi$ moment therefore replaces the sum on the old positions by terms on the removed doubles or at $j\ge i$. In the former case the new $\phi$ restores one of the removed marks and a moved pair takes the place of the original single. All remaining terms move right.

We give the analogous calculation for a $\theta$ single with its signs, since it gives the double equation as well. Let $M$ now have a vacancy at $i$, with prefix doubles $D$ before $i$. Put $G=\rho F_{i-1}$ for this vacant word. It is precisely the single equation for $\theta_iM$. Start with $G\sum_j\theta_j M=0$. For each $j<i$ apply \eqref{eq:moveall} at $p=i-1$ to $\theta_jM$. Its doubles are $D$ and possibly $j$ if $j$ was a $\phi$ single. Modulo terms adding a mark beyond $i$, only one double can move, to $i$. Hence
\[
 G\theta_i M=G\gamma_i\left(
 \sum_{h\in D}\sum_{j<i,\,j\notin C}\theta_j M/\gamma_h+
 \sum_{j<i\ {\rm a}\ \phi\ {\rm single}}(\theta_jM)/\gamma_j
                              \right)
              =G\gamma_i\sum_{h<i}\partial_{\phi_h}M .
\]
Here $C$ is the support in $M$. In the first sum use $\sum_j\theta_j=0$ on $M/\gamma_h$, leaving $-\theta_h M/\gamma_h$ since $\gamma_i\theta_i=0$. For moves to the suffix the same calculation on $M/\gamma_R$ leaves only restored positions in $R$ or new positions at or after $i$. If the new double at $j$ itself moves, the factor left there is $\partial_{\phi_j}M$. This gives the claimed direction of the moves in the full relation.

Equivalently the last display says that $G\sum_{h\le i}\partial_{\phi_h}(\gamma_iM)$ consists of terms adding a mark beyond $i$. Apply $\sum_j\phi_j\partial_{x_j}$, which preserves the relations by differentiation of the four kinds of sums. The denominators of $G$ on the prefix occur precisely at the $\phi$ positions of $\gamma_iM$, once each. Only the removed position can be restored on the prefix. The resulting coefficient is $\rho F_iB_i$ for the double word. This differentiation can restore a missing $\phi$ or put it at or beyond $i$, so the other terms again move right. Finally the first height zero gives a nonzero constant in \eqref{eq:changed}, equal to one at a single and $|S\cap[i]|$ at a double.
\end{proof}

\subsection{The coefficient rings}
\begin{lemma}\label{lem:newboxes}
For every admissible word \eqref{eq:changed} is a regular sequence of degrees $h_i$. The monomials $x^e$ with $0\le e_i<h_i$ give a basis.
\end{lemma}
\begin{proof}
A $\theta$ single enters only its own equation, which is monic in $x_i$ of degree $h_i$. Delete these letters for now. To pass from one end of the word to the other we need the equations read in reverse. Put
\[
 D_i(w)=\sum_{j>i,\,j\in U}\frac1{w-x_j},\qquad
 R_i^s=[w^{s-2}]\begin{cases}F_{i-1}D_{i-1},&i\in U,\\
                                    F_i,&i\notin U,\end{cases}
                          \qquad s=0,1 .
\]
Their degrees are $h_{i-1}+1-s$. We prove the basis assertion also for a prefix of $P$'s followed by a suffix of $R^s$'s whenever all the indicated degrees are positive.

We give the coefficient calculation at the cut. In a forward step one multiplies $F$ by $w-x$, $1$ or $(w-x)^{-1}$ at a vacancy, single or double, and adds $0$, $(w-x)^{-1}$ or $(w-x)^{-1}$ to $B$, respectively. The equations impose $\rho F=0$ before a vacancy and $\rho FB=0$ after the other steps. At each cut
\[
              \rho FB=0,\qquad [w^{-2}]FB=K\,\rho F,\qquad
                          0\le K\le \#\{\phi\text{ marks in the prefix}\}.
\]
For completeness let $L,N$ be the negative parts of $F,FB$ and put $v=w-x$. The transitions for $(L,N)$ are
\[
 (vL,vN),\qquad (L,N+L/v),\qquad
                 (L', (N+L')/v),\quad L'=(L+\rho F')/v
\]
where $F'=F/v$ in the last case. Match a vacancy to the last unmatched double if one exists. A complete matched interval sends $(L,N)$ to $(AL,A(N+B_*L))$, where $A$ is the product of its multipliers and $B_*$ the sum of its added fractions. Indeed the constant $\rho F'$ introduced inside the numerator at the opening persists as the coefficient of $w^{-1}$ in $L$ through the interior, since each inner interval has multiplier with constant term one at infinity. It vanishes at the closing vacancy. This proves the assertion by induction on intervals. With no unmatched double $N=BL$. Otherwise the last unmatched double starts the second coefficient at $\rho F'$ and every following single or matched interval adds the number of its fractions times this same residue. This proves the formula for $K$.

Reading backwards from $w^{1-s}F_n$ interchanges vacancies and doubles and uses $D$ instead of $B$. In particular a reverse vacancy uses the second line in $R_i^s$. At a position $i$ put $F=F_{i-1}$, $G=F_i$, $x=x_i$. Modulo all equations strictly to its left and right we have
\[
 [w^{s-2}]GD_i=0,\qquad [w^{s-3}]GD_i=J[w^{s-2}]G,\qquad
                          0\le J\le |U\cap(i,n]|.
\]
Logarithmic differentiation gives
$[w^{t-2}]F_j(B_j+D_j)=(k+1-t)[w^{t-1}]F_j$.
Writing $\doteq$ for equality up to a nonzero scalar modulo the fixed equations, we obtain
\[
\begin{array}{c|ccc}
 &0&\phi&\theta\phi\\ \hline
 s=1&P_i\doteq xR_i^1&P_i\doteq R_i^1&R_i^1\doteq xP_i\\
 s=0&P_i\doteq R_i^0&R_i^0\doteq xP_i&R_i^0\doteq x^2P_i .
\end{array}
\]
Indeed $[w^{-2}]FD_{i-1}=(k+1-K)\rho F$. At a vacancy $G=(w-x)F$ gives $xR_i^1=(k-K)\rho F$. At a single $G=F$ gives $R_i^1=P_i$ or $R_i^0=\rho F+xP_i$, using the corresponding suffix. At a double $F=(w-x)G$ and $D_{i-1}=D_i$, whence
\[
 xP_i=(k-J_*)\rho G,\qquad
 x\rho G=\frac{k+1-K-J}{k+1-K}[w^{-2}]G\quad(s=0),
\]
where $J_*=J$ for $s=1$ and zero otherwise. Here $\rho FB_i=\rho G$ at the double. The scalars are nonzero because $K+J\le k-h_{i-1}-\mathbf1_{i\in U}<k$ at the comparisons, including a double reaching height zero. The case of a one-letter word is read directly.

Induct on the word length, the empty word being immediate. Replacing a single equation $P$ by $xP$, with the other equations generating $L$, uses
\[
 \C[x_1,\ldots,x_n]/(L,P)\ \xrightarrow{\ x\ }\
 \C[x_1,\ldots,x_n]/(L,xP)\ \longrightarrow\
 \C[x_1,\ldots,x_n]/(L,x)\longrightarrow0.
\]
Once the middle term is finite its equations are a regular sequence, so multiplication on the left is injective. Finiteness follows as well if both ends are finite. Setting $x=0$ deletes position $i$, with right parameter $s-1$ at a vacancy, $s$ at a single and $s+1$ at a double. For a degree increase only the parameters zero and one occur. Indeed after $i$ the old series is $w^{h_i-h_{i-1}}$ times the shorter series, so every surviving degree stays unchanged.
A degree increase therefore adds precisely the basis monomials of exponent zero at $i$ to the old ones multiplied by $x$. For a decrease we need no deletion. Injectivity and the complete intersection series give the shorter basis directly.

Move the cut first from left to right with $s=1$. At the empty prefix the first equation is a nonzero constant, $k$ if the first letter belongs to $U$ and one otherwise. A first step giving positive degrees must be a vacancy. Each subsequent positive system follows from the preceding cut by the table. A zero degree on the shorter prefix side similarly gives a unit. Now move back with $s=0$. If extending the prefix by one position would first reach height zero, the double equation there is a nonzero constant. This starts the same increase, using the deletion twice for $x^2$. The only length-one systems of positive right degree with empty prefix and $s=0$ have equation $x_1$ up to scale, checked directly. This proves the assertion.
\end{proof}

\subsection{The opposite order in the determinant}
For an admissible word put
\begin{equation}\label{eq:BD}
 B_{C,S}(z)=\prod_{i\in S}z_i
       \prod_{i<j}(z_i-z_j)^{\mathbf1_{i\in S}+\mathbf1_{j\in U}}.
\end{equation}
In \eqref{eq:cutoff} use the columns $\prod_{a<j}(T-z_a)$ for $j\in U$ and in the odd substitution use $T\prod_{a>i}(T-z_a)$ for $i\in S$. More explicitly, replace the columns of the $k$-row alternant by the indicated polynomials and extract the exterior minor with the indicated odd columns. This is a linear combination of the original tests with coefficients in $T_k([n])$, since powers at least $k$ vanish. A surviving complementary set is componentwise at least $U$ and a surviving second exterior set is componentwise at most $S$. Hence each exterior set can only move left. At the given support the two triangular determinants multiply to \eqref{eq:BD} up to sign.

Consequently $P_i(z) B_{C,S}=0$ in $T_k([n])$ by Lemma~\ref{lem:alterrelations}. If $B_{C,S}\ne0$, the annihilator is precisely $(P_1,\ldots,P_n)$. Indeed this quotient is Gorenstein, with socle degree
\[
           \sum_i(h_i-1)=n(k-1)-\deg B_{C,S}.
\]
Every nonzero monomial coefficient of $B_{C,S}$ can be paired with its complementary monomial in the truncated ring. Thus the socle survives. In using these tests the substitution $x_i=z_i$ is enough, since the full substitution allows this choice.

\begin{lemma}\label{lem:cross}
For every admissible word $B_{C,S}$ is nonzero in $T_k([n])$.
\end{lemma}
\begin{proof}
A $\theta$ single contributes its own variable in degree at most
$|S\cap[i-1]|+|U\cap(i,n]|=k-h_i<k$. The leading coefficient in it is the polynomial for the word with this letter deleted, up to sign. Remove these singles.

First put all vacancies before all $\phi$ singles and all doubles last. On the first $k$ positions the polynomial is the Vandermonde times the product of the variables at the singles and their Vandermonde. This product of variables times the smaller Vandermonde is nonzero in $C_k$: its exponents are $1,\ldots,l$ on the $l$ singles, and one can put the complementary exponents from $0,\ldots,k-1$ on the vacancies and alternate. Use the truncated ring test of Section~\ref{sec:low}. Taking the terms of highest total degree on the doubles gives their Vandermonde times the $(l+1)$st power of their product, times the first polynomial up to sign. The maximum exponent is the total number of $\phi$ marks, less than $k$.

Produce any prescribed word from left to right, moving the next required letter left in the sorted remainder. Intermediate words stay admissible, since each interchange lowers a single height towards its final value. With variables carried by their letters, a crossing of a vacancy and a single or of a single and a double multiplies \eqref{eq:BD} by their difference up to sign. A vacancy and a double contribute the square of the difference. At each step the old annihilator is already known by the preceding argument. We show that these multipliers are nonzero modulo its equations.

For a vacancy and a single both old heights are at least two, so Lemma~\ref{lem:newboxes} applies directly. The same argument works for a single and a double when the height just before them is at least three, and for a vacancy and a double at height at least three. The two exceptional passages start at height two:
\[
 \begin{array}{c|c|c}
 \text{old letters}&\text{old heights}&\text{multiplier}\\ \hline
 \phi,\theta\phi&2,1&x-y\\
 0,\theta\phi&3,2&(x-y)^2 .
 \end{array}
\]
Here $x,y$ are the two variables. First truncate the word just after this double. Write $K$ for the number of positions in $U$ in the truncated word. In its quotient the equations before $y$ are precisely those of the word ending at $x$. The equation at $y$ is
\[
                     K h_e(S'\cup\{y\}),
\]
where $e=1,2$ respectively, $S'$ is the alphabet of $\phi$ marks through $x$, and $h_e$ here is complete homogeneous. This follows by differentiating $F$ at the last position. Thus we have a monic extension of degree $e$. In the first case the difference reduces to $x+\sum_{z\in S'}z$. In the second case the coefficient of $y$ after reduction of the square is $-2x-\sum_{z\in S'}z$.

Both linear forms are nonzero. Assign $1$ to all positions before $x$ and $-(K-1)$ to $x$. Every linear equation through $x$ vanishes: the first vacancy gives the sum on $U$, and before $x$ the two leading terms of each $F_j$ agree with those of $(w-1)^{h_j}$, since the sum on $U$ is zero. This gives the assertion at singles and doubles of height one as well. In the first case $\sum_{z\in S'}z=-2$ and in the second it is $K-3$.

It remains to check that the sorted suffix imposes no further relation in the degree $e$ under consideration. Put every later unmarked variable equal to zero. The earlier equations become precisely those of the truncated word. Each following vacancy has equation of degree greater than $e$. The same holds for the following singles if there is a vacancy. Otherwise their equations become $h_e(S'\cup\{y\})=0$. All final doubles adjoin successive variables by monic equations up to nonzero scalars. Thus the indicated class survives in degree $e$. This proves the two crossings and the lemma.
\end{proof}

The opposite orders now show equality in every coefficient space. Indeed choose homogeneous basis representatives modulo \eqref{eq:changed}. In a dependence of their images take the earliest support present. Its determinant test kills every later term and distinguishes the coefficients at that support. Lemma~\ref{lem:alterrelations} gives spanning. This proves the Hilbert series and generation in one ordinary and one additional exterior row.

\subsection{The labels}

We finish the proof of Theorem~\ref{thm:rowhooks}. The filtration uses an ordering of the indices. To recover the character we compute fixed spaces for consecutive Young subgroups.

At both parameters the coefficient algebra is a complete intersection with degrees $h_i$. At zero this is \cite[Lemma~11.2 and (11.13)]{Erc}. The equations there can be written as in \eqref{eq:changed} with
\[
 F_i=\frac{w^n}{\prod_{j\le i}(w-x_j)^{m_j}\prod_{j>i}(w-x_j)},
 \qquad B_i=\sum_{j\le i}\frac{m_j}{w-x_j},\qquad
 m_j=\mathbf1_{j\in C}+\mathbf1_{j\in S}.
\]
Indeed singles and doubles are the indicated derivative and sum of derivatives in that presentation. At a vacancy following a last single at $a$, propagate the equation of that single by multiplying its series by the intervening linear factors. Writing the new factor as $(w-x_a)+(x_a-x_i)$ gives $\rho F_{i-1}$ modulo the preceding equations. Following a last double the propagated trace gives a positive multiple of $\rho F_{i-1}$ by the negative-part calculation in Lemma~\ref{lem:newboxes}, with increments $m_j/(w-x_j)$ instead. The coefficient starts at two after an unmatched double. With no previous mark the equation already has the required form.

On a run of equal letters the minimal equations are trivial representations at vacancies and doubles, and form the permutation representation at singles. The other equations are invariant on the run. At vacancies use successive powers of $w$ instead of monic products in the residues, a unit triangular change. At singles the same numerator is divided by the individual linear factors. At doubles put $L=F_{i-1}$, $B=B_{i-1}$ and let $c=1$ at parameter one and $c=2$ at zero. Integration by parts gives
\[
 P_i=\rho\frac{LB+c\,dL/dw}{w-x_i},\qquad
 P_{i+1}=\rho\frac{LB+c\,dL/dw}{(w-x_i)(w-x_{i+1})}
\]
for consecutive doubles. Thus $(1-(i,i+1))P_i=(x_i-x_{i+1})P_{i+1}$.

For a consecutive Young subgroup $H$ take the earliest words in each block, and in each coefficient ring take invariants on the vacancy and double runs and alternants on the two kinds of single runs. Call the resulting direct sum $L(H)$. It lies in the initial space of the fixed vectors: lift a basis on the support, average first on the stabilizer, then over the orbit. The two exterior signs at a double cancel. The equivariant Koszul resolution gives the block formula of Theorem~\ref{thm:rowhooks} at either parameter. Indeed a run of $r$ vacancies or doubles contributes $\prod_i(1-q^{h_i})/\prod_{j=1}^r(1-q^j)$, with $i$ running along the run. For singles at height $a$ a cycle of length $j$ contributes $(1-q^{aj})/(1-q^j)$. Taking the sign part therefore amounts to choosing $r$ different powers from $0,\ldots,a-1$.

We show equality first for a single adjacent transposition. For $(1,2)$ a fixed class has a representative on the other labels. Indeed orbit sums on the pair are products of sums on one index, by subtracting coincidences. Eliminate the sums involving $\theta$ first. Then, for each remaining $\theta$ support, both indices lie in $U$ and the even and $\phi$ sums can be eliminated as well. This works at either parameter. Reduction preserves the absence of exterior letters on the first two labels since marks move right. On these supports the transposition acts on the polynomial coefficients and preserves the filtration. The only admissible sorted beginning is two vacancies. This proves equality for $(1,2)$.

Here is a short verification that the dimension of $L(\langle(i,i+1)\rangle)$ is independent of $i$. Use $u,v$ for the two exterior degrees and put $[a]=(1-q^a)/(1-q)$ for $a>0$, zero otherwise. On a basis $b_h$ indexed by nonnegative heights the transition for one letter is
\[
 T b_h=[h+1]b_{h+1}+(u+v)[h]b_h+uv[h-1]b_{h-1}
\]
with negative subscripts omitted. Let $T_2$ count a sorted pair with its required signs. Then
\begin{equation}\label{eq:pairtransfer}
                     [2]T_2=T^2-(u+v)T .
\end{equation}
Indeed distinct letters give the product of their two weights in sorted order. For equal vacancies and equal doubles divide the product by $[2]$ by the trivial action on the equations. Equal singles contribute $q[h][h-1]/[2]$ times the exterior weight, the exterior square of the powers $1,x,\ldots,x^{h-1}$. Substitution gives \eqref{eq:pairtransfer} using $[h+1]-q[h]=1$ for $h\ge0$. Thus $T_2$ commutes with $T$. Starting at height zero and summing over final heights gives the same dimension in every position. The transpositions are conjugate, so the inclusion for each one is an equality.

Finally the initial space of an intersection is contained in the intersection of the initial spaces. For all adjacent transpositions within the blocks this latter intersection is $L(H)$, since the adjacent order conditions sort each block and the equal letters generate the run stabilizers. This proves equality for $H$. Young subgroup fixed dimensions determine the character by Frobenius reciprocity. The hook specialization at the start of the section proves the theorem.

\subsection*{Open question}
For every $m\ge2$ and $b=n-k$, do $F_b$ and $\Delta_n((k-1)^b)$ generate modules with the same character under commuting derivatives and polarization in all directions? By Theorem~\ref{thm:oneskew} this is Question~\ref{q:many}.


\begin{thebibliography}{BHMPS23}\small\setlength{\itemsep}{1.5pt}

\bibitem[Be24]{Be20} F. Bergeron, \emph{$(\mathrm{GL}_k\times S_n)$-modules of multivariate diagonal harmonics}, in Open Problems in Algebraic Combinatorics, Proc. Sympos. Pure Math. \textbf{110}, Amer. Math. Soc., Providence, RI, 2024, 1--22. \href{https://doi.org/10.1090/pspum/110/02011}{doi:10.1090/pspum/110/02011}.

\bibitem[BGHT99]{BGHT99} F. Bergeron, A. M. Garsia, M. Haiman and G. Tesler, \emph{Identities and positivity conjectures for some remarkable operators in the theory of symmetric functions}, Methods Appl. Anal. \textbf{6} (1999), no.~3, 363--420.

\bibitem[BHMPS23]{BHMPS23} J. Blasiak, M. Haiman, J. Morse, A. Pun and G. H. Seelinger, \emph{A proof of the extended Delta conjecture}, Forum Math. Pi \textbf{11} (2023), e6.

\bibitem[BKR01]{BKR01} T. Bridgeland, A. King and M. Reid, \emph{The McKay correspondence as an equivalence of derived categories}, J. Amer. Math. Soc. \textbf{14} (2001), no.~3, 535--554.

\bibitem[Bri77]{Bri77} J. Brian\c con, \emph{Description de $\mathrm{Hilb}^n\mathbb C\{x,y\}$}, Invent. Math. \textbf{41} (1977), 45--89.

\bibitem[DM22]{DM22} M. D'Adderio and A. Mellit, \emph{A proof of the compositional Delta conjecture}, Adv. Math. \textbf{402} (2022), 108342.

\bibitem[Erc26]{Erc} E. Ercan, \emph{Multivariate diagonal harmonics: character polynomials and proofs of two conjectures of Bergeron}, \href{https://arxiv.org/abs/2611.00629v2}{arXiv:2611.00629v2} (2026).

\bibitem[GLM26]{GLM} N. Gonz\'alez, J. Lentfer and H. Mularczyk, \emph{Sign components of diagonal superspace coinvariants}, \href{https://arxiv.org/abs/2609.23297}{arXiv:2609.23297} (2026).

\bibitem[GHT99]{GHT99} A. M. Garsia, M. Haiman and G. Tesler, \emph{Explicit plethystic formulas for Macdonald $q,t$-Kostka coefficients}, S\'em. Lothar. Combin. \textbf{42} (1999), Art. B42m.

\bibitem[Good70]{Good} I.~J. Good, \emph{Short proof of a conjecture by Dyson}, J. Math. Phys. \textbf{11} (1970), 1884.

\bibitem[Hag04]{Hag04} J. Haglund, \emph{A proof of the $q,t$-Schr\"oder conjecture}, Int. Math. Res. Not. \textbf{2004}, no.~11, 525--560.

\bibitem[Hai94]{Hai94} M. Haiman, \emph{Conjectures on the quotient ring by diagonal invariants}, J. Algebraic Combin. \textbf{3} (1994), no.~1, 17--76.

\bibitem[Hai01]{Hai01} M. Haiman, \emph{Hilbert schemes, polygraphs and the Macdonald positivity conjecture}, J. Amer. Math. Soc. \textbf{14} (2001), no.~4, 941--1006. Numbering follows \href{https://arxiv.org/abs/math/0010246}{arXiv:math/0010246}.

\bibitem[Hai02]{Hai02} M. Haiman, \emph{Vanishing theorems and character formulas for the Hilbert scheme of points in the plane}, Invent. Math. \textbf{149} (2002), no.~2, 371--407. Numbering follows \href{https://arxiv.org/abs/math/0201148}{arXiv:math/0201148}.

\bibitem[HRW18]{HRW18} J. Haglund, J. B. Remmel and A. T. Wilson, \emph{The Delta conjecture}, Trans. Amer. Math. Soc. \textbf{370} (2018), no.~6, 4029--4057.

\bibitem[RW20]{RW20} B. Rhoades and A. T. Wilson, \emph{Vandermondes in superspace}, Trans. Amer. Math. Soc. \textbf{373} (2020), no.~6, 4483--4516. Numbering follows \href{https://arxiv.org/abs/1906.03315}{arXiv:1906.03315}.

\bibitem[RW23]{RWop} B. Rhoades and A. Wilson, \emph{The Hilbert series of the superspace coinvariant ring}, \href{https://arxiv.org/abs/2301.09763}{arXiv:2301.09763}.

\bibitem[SW20]{SW} J. P. Swanson and N. R. Wallach, \emph{Harmonic differential forms for pseudo-reflection groups I. Semi-invariants}, \href{https://arxiv.org/abs/2001.06076}{arXiv:2001.06076}.

\bibitem[Zab19]{Zab19} M. Zabrocki, \emph{A module for the Delta conjecture}, \href{https://arxiv.org/abs/1902.08966}{arXiv:1902.08966} (2019).

\end{thebibliography}
\end{document}